\documentclass[11pt]{article}
\usepackage{mypaper}
\RequirePackage{amsmath,amsthm,amsfonts,amssymb,mathrsfs}
\newcommand{\F}{\ensuremath{\mathbb{F}}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator*{\argmin}{arg\,min}
\renewcommand{\bar}{\overline}
\usepackage{tabularx}

\newcommand{\Fp}{\F_p}
\newcommand{\E}{\mathbb E}
\newcommand{\SO}{\widetilde O}
\newcommand{\xor}{\oplus}

\title{Beyond Meet-in-the-Middle\\
Deterministic Counting and Indexing for SUM and XOR}
\author{Karthik Gajulapalli\\{\small University of Central Florida}
        \and James Liu}
\date{Preliminary version \quad 25 December 2026}
\hypersetup{
  pdfauthor={Karthik Gajulapalli and James Liu},
  pdftitle={Beyond Meet-in-the-Middle \textemdash\ Deterministic Counting and Indexing for SUM and XOR}
}

\begin{document}
\maketitle

\begin{abstract}
How much of a pair-sum table must we build before we know which
entries will be queried? For two lists of $M$ logarithmic-bit
integers or binary words, we give a deterministic index that counts
pairs with a prescribed sum or XOR. For any fixed $0<\tau\le1$,
construction time and space are $M^{2-\Omega(\tau^2/\log(2/\tau))}$,
and each query takes $O(M^\tau)$ worst-case time. Queries may be
adaptive and may restrict each list to an interval of positions.

For 7-XOR on seven lists of $n$ logarithmic-bit words, the total
time, including construction, is $O(n^{4-\eps})$ for a fixed
$\eps>0$. This beats the $n^4$ meet-in-the-middle bound.
We index four lists once. Each subsequent batch of three lists and a target takes
$O(n^{3.607})$ time. More generally, for every fixed $h\ge2$ we
count solutions to $(2h-1)$-XOR and $(2h-1)$-SUM in
$n^{h-\Omega(1/(h\log(2h)))}$ time. This refutes the $k$-XOR
hypothesis for every fixed odd $k\ge3$ on $O(\log n)$-bit words.

When all targets are supplied in advance, we give a deterministic
count for each target with signed weights. For five lists the
time bounds round up to $O(n^{2.985})$ for 5-SUM and
$O(n^{2.992})$ for 5-XOR. The same approach takes $O(n^{1.921})$
for three lists under either operation.
For 3XOR and 5-XOR the two leading costs agree with those
of a concurrent randomized decision algorithm at the same parameters.

Both approaches bound the number of distinct sums in a bucket
without listing its pairs. The index uses fast rectangular matrix
multiplication to read individual convolution entries. For supplied
XOR targets we use parity checks and inclusion--exclusion to count
projected matches and subtract the errors.
\end{abstract}

\mytableofcontents

\section{Introduction}\label{sec:intro}

Two lists of numbers arrive today. Tomorrow someone will name a
number $z$ and ask how many ways there are to make $z$ by choosing
one number from each list. Once we have answered, they may narrow
the search to the first half of one list, change the target or ask
for the middle pair in the list of answers.

Suppose each list has $M$ entries. Sorting one list lets us look up
the complement of each entry of the other. That is $M$ lookups
per question. At the other extreme we could tabulate all $M^2$ pairs.
Even before anyone asks a question we have spent quadratic time.
Can we answer a question in time $M^{1/10}$ and still
save a fixed power of $M$ in the construction?

We can, even for exact counts. The exponent $1/10$ can be any
fixed positive constant. The same approach works when we replace
integer addition by bitwise XOR. We assume throughout the main
results that the values have logarithmic bit length.

\paragraph{Why construction time matters.}
Fast queries with little space are central to the 3SUM-Indexing
problem~\cite{gklp,kp,dg}. For some applications we also have to
charge for building the index. Take seven lists of $n$ binary words.
How many choices of one position in each list have XOR zero?
Writing one entry from each list in lower case, the equation is
\[
       \underbrace{(a\oplus b)}_{\text{first list of pairs}}
       \oplus
       \underbrace{(c\oplus d)}_{\text{second list of pairs}}
       =\underbrace{e\oplus f\oplus g}_{\text{one target}} .
\]
Index the two lists of pairs, each of size $M=n^2$, and ask $n^3$
questions. The usual meet-in-the-middle table takes $n^4$ entries
to fill. A quadratic construction in $M$ would already spend this
entire budget. If we save a fixed power in construction and use
query exponent below $1/2$ in $M$, both costs fall below $n^4$ by
a fixed power.

Our index achieves both savings. Even the first 7-XOR instance,
including construction, beats the $n^4$ meet-in-the-middle bound
by a fixed power of $n$. Once the first four lists are indexed,
each new batch of three lists and a target takes $O(n^{3.607})$
time. The same split works whenever we have one more stored list
than new lists.

\paragraph{Why XOR was a separate question.}
The $k$-XOR hypothesis predicts an $n^{\lceil k/2\rceil-o(1)}$
lower bound even for deciding whether one word from each of $k$
lists has XOR zero~\cite[Definition~2.2]{dlsw}. The words have
$O(\log n)$ bits. For $k=2h-1$ the predicted exponent is $h$.
Our construction and all $n^{h-1}$ queries together take
$n^{h-\Omega(1/(h\log(2h)))}$ time. Testing whether the unit-weight
count is positive therefore refutes this hypothesis for
\emph{every fixed odd $k\ge3$}. The same argument leaves even $k$
untouched.

Alman and Vassilevska Williams~\cite[Remark~23 and p.~12]{avw}
obtained a deterministic
truly subquadratic algorithm for 3XOR and asked about $k\ge4$.
Pairing the inputs to a five-list problem gives three lists of
lengths $n,n^2,n^2$. Even a bound of $O(m^{1.9})$ for three lists
of length $m$ would give $O(n^{3.8})$ by padding. We need to beat
$n^3$.

Chan, Itakura, Ma and Yu~\cite[Corollaries~2.4 and~3.6]{cimy}
gave a randomized integer membership index with truly subquadratic
construction and a polynomial saving for every fixed odd number of
integer lists. Their integer theorem left the corresponding XOR
question open. To see a difficulty in transferring it, try encoding
each bit of a word by a separate integer digit, with enough space
to prevent carries. Even for three words, an XOR target of zero
allows the sum in each digit to be zero or two. For example,
$00$ as an XOR permits the four digit sums $00,02,20,22$.
For $d$ bits the same conversion can turn one target into $2^d$
integer questions.

\paragraph{A target can pick the worst bucket.}
A natural first step is to keep just a few bits of every sum.
Suppose all pairs have XOR $00$ and we keep the last bit. A query
for $01$ has no false matches. A query for $10$ accepts every pair,
and all of them are false. A guarantee that counts errors on average
can therefore say very little about the next query.

But one more bit rejects all those pairs together. What matters is
how many \emph{different sums} we must distinguish. We will choose
short keys so that every bucket contains few distinct sums. To do
this we count certain tuples of sums by multiplying ordinary counts.
We never have to find a representative of each sum.

\paragraph{What if we already know the targets?}
Now we can choose a projection that makes few mistakes across the
given questions. We count all projected matches, locate the mistakes
and subtract each one once. The difficulty is finding the mistakes
without scanning all possible pairs. The same bound on distinct
sums tells us which buckets to search. This second use of the
argument gives the stronger exponents for three and five lists.
The index must return a bucket's exact contribution immediately.
The search only needs to decide whether to open it.

For integer 3SUM with all targets in hand, a preprint contributed
by Chang Xu~\cite[Theorem~W1]{xuword} gives a faster bound than
our three-list specialization for polynomially bounded weights.
It also returns witnesses. Our focus is on queries that may
arrive after construction and on counts for unequal list sizes.
Section~\ref{sec:results} compares the output guarantees.

For 3XOR and 5-XOR, concurrent work obtains randomized decision
with the same two leading costs at common parameters
(Table~\ref{tab:comparison}). The extra difficulty in counting
is that one mistake may turn up several times during the search.
We give each mistake a unique place in the subtraction. This lets
us return an exact answer for every supplied target, even with
signed weights.

\section{Our Results}\label{sec:results}

Write $+$ for integer addition or XOR as appropriate. A solution
chooses one \emph{position} in each list. Positions may have equal
values. For two lists $X,Y$ with weights $\omega_i,\omega'_j$ our answer at $z$ is
\[
                f(z)=\sum_{i,j:\,x_i+y_j=z} \omega_i \omega'_j .
\]
For example, $X=(0,0)$ and $Y=(1)$ give $f(1)=2$ with unit weights.
Changing the two left weights to $1,-1$ gives $f(1)=0$ even though
both pairs still match. Exact counting solves decision by setting
all weights to one and testing positivity. We also allow signed
weights and, for supplied targets, return a separate answer at each
position of the target list.

\paragraph{Model.}
For fixed arity we allow integers of polynomial magnitude, binary words of logarithmic length and signed integer weights of polylogarithmic bit length. Tuple weights multiply. We charge for multiword arithmetic on a deterministic RAM with logarithmic words large enough to address memory. We fix all parameters unless stated otherwise. $\SO$ hides polylogarithmic factors. Logs are base two, $\ln$ is natural and $H_2$ is binary entropy.
The length parameter in these conventions is $M$ for the balanced
index and $n$ for the other results.

\subsection{An index for future targets}

We begin with the question from the introduction. The intervals
specify positions in the original lists, so a later query can focus
on a part of either input without rebuilding the index.

\begin{maintheorem}[Indexing sums]\label{thm:range}
For every fixed $0<\tau\le1$, two lists of length at most $M$ can be preprocessed deterministically in time and space $M^{2-\Omega(\tau^2/\log(2/\tau))}$ for either operation. Given a target and a position interval in each list, we return the restricted value of $f(z)$ in $O(M^\tau)$ worst-case time. Queries may be adaptive. For unit weights the same bound holds for lexicographic rank selection and for delay in listing the pairs, including the first answer and termination.
\end{maintheorem}

Suppose we want the median pair with sum $z$ in lexicographic order.
A binary search on left prefixes finds the first row at which
the count reaches the median rank. Subtract the count in earlier
rows and search within that row for the remaining rank.
The unit-weight assumption makes the prefix counts monotone.

The construction also works with very different list sizes. When
the two lists have $n$ and $n^2$ positions, padding both to length
$n^2$ asks us to save a power relative to $n^4$. We want to save a
power relative to $n^3$. This is why the next theorem measures
the number of possible pairs directly.

\begin{maintheorem}[Unequal lists]\label{lem:index}
Let $h\ge2$ be a fixed integer, $L_h=\lceil\log(16h)\rceil$ and $\delta=1/(2^{17}hL_h)$. Suppose
\[
             |X||Y|\le n^h,\qquad \max(|X|,|Y|)\le n^{h-1}.
\]
For integer addition and XOR we can preprocess $X,Y$ deterministically in time and space $n^{h-\delta+o(1)}$. For any target, even one chosen after inspecting the index, we return $f(z)$ in worst-case time $O(n^{3/4})$ for integer sums and $O(n^{5/8})$ for XOR.
\end{maintheorem}

\paragraph{A five-list example.}
Suppose we store three lists $A,B,C$ of integers, each of length
$n$. Index $A$ against the list of all $b+c$, keeping a position
for every choice of $b,c$. The lengths $n,n^2$ meet the hypotheses
with $h=3$. When $D,E$ and a target $z$ arrive, each choice of
$d,e$ asks the index for $z-d-e$. There are $n^2$ questions at
$O(n^{3/4})$ apiece. The first batch includes the construction
cost $n^{3-\delta+o(1)}$. Each later batch takes only
$\SO(n^{11/4})$. Section~\ref{sec:apps} gives the weighted argument
for all odd arities.

\paragraph{Where do the two powers of $\tau$ come from?}
Take $h=\lceil2/\tau\rceil$ and $n=\lceil M^{2/h}\rceil$ in Theorem~\ref{lem:index}. Then $M^2\le n^h$ and $M\le n^{h-1}$. A query costs $O(M^{3/(2h)})$, leaving room for the logarithmic searches and interval queries in Section~\ref{sec:apps}. Construction takes
\[
           M^{2-2\delta/h+o(1)},\qquad
           \frac{2\delta}{h}=\frac{1}{2^{16}h^2\lceil\log(16h)\rceil}.
\]
One factor of $h$ comes from the index itself and the other from changing the input scale.

\subsection{Seven lists and the odd-arity bound}

For the seven lists in the introduction, take $h=4$ in
Theorem~\ref{lem:index}. Each indexed list has length $n^2$.
Set $\delta_4=1/3{,}145{,}728$. We obtain
\[
 \begin{array}{ll}
  \text{Four lists, once} & n^{4-\delta_4+o(1)}
                    \text{ time and space},\\
  \text{Three further lists and a target, each time}& O(n^{3.607})
                    \text{ time}.
 \end{array}
\]
The second bound uses the more precise estimate in
Corollary~\ref{cor:seven-batch}. The general query bound gives
$n^{3+5/8}$ up to logarithmic factors. Keeping the exact number
of sites in the binary key reduces the cost of one lookup to
$O(n^{.607})$. Every seven-tuple determines just one triple of
query positions. We multiply each answer by the product of the
three corresponding weights.

\paragraph{Why odd arity?}
Split the first $h$ lists into two nonempty groups and form all partial sums in each. Their lengths multiply to at most $n^h$ and neither exceeds $n^{h-1}$. Each tuple from the remaining $h-1$ lists gives one query for the missing sum. With $2h$ lists we would already have $n^h$ queries.

\begin{maincorollary}[Odd arity and future batches]\label{thm:batch}
For each fixed $h\ge2$, we can preprocess $h$ lists of length at most $n$ in deterministic time and space $n^{h-\Omega(1/(h\log(2h)))}$. Given $h-1$ further lists of length at most $n$ and a target, we count the weighted solutions across all $2h-1$ lists in $\SO(n^{h-1/4})$ time for integers and $\SO(n^{h-3/8})$ for XOR. The same preprocessing bound covers a single complete instance. In particular, for every fixed odd $k\ge3$, deciding $k$-XOR on $O(\log n)$-bit words takes $O(n^{\lceil k/2\rceil-\eps_k})$ deterministic time for some $\eps_k>0$.
\end{maincorollary}

The last assertion contradicts the $k$-XOR hypothesis in
\cite[Definition~2.2]{dlsw} at each such $k$. For odd integer SUM, Chan et al.~\cite[Corollary~3.6]{cimy} obtain randomized decision with an exponent saving of $2^{-\Theta(h)}$. Here the saving is inverse polynomial for both operations. Appendix~\ref{app:growing} treats growing arity.

\subsection{All targets supplied in advance}

In 5-XOR the first three lists give the two sources and the
last two give the questions. For a zero target we want
\[
     \underbrace{a}_{x\in X}\oplus
     \underbrace{(b\oplus c)}_{y\in Y}
       =\underbrace{d\oplus e}_{z\in Z}.
\]
The index is useful if we will see many batches of questions.
When we have just one batch, we can spend less by choosing the
projection after seeing $Z$.

\begin{maintheorem}[Supplied targets]\label{thm:count}
Given lists $X,Y,Z$ of lengths at most $n,n^2,n^2$, respectively, we can compute $f(z)$ for every entry $z$ of $Z$ deterministically in $O(n^{2.991539})$ time for XOR and $O(n^{2.9847751})$ time for integer addition. If all three lists have length at most $n$, the respective bounds are $O(n^{1.920801})$ and $O(n^{1.920280})$.
\end{maintheorem}

For the two XOR bounds, the leading costs agree at common
parameters with those in concurrent randomized decision work.
Section~\ref{sec:decision-comparison} gives the substitution.
Table~\ref{tab:credit} identifies the earlier parameters, including
Carmel's binary choices and Wang's ternary law.
Section~\ref{sec:count-proof} assembles the proof of
Theorem~\ref{thm:count}.

To count solutions across five lists, give each pair of positions
the product of its weights. For a
prescribed total $t$, use the targets $t-(d+e)$, multiply each
answer by its target weight and add. In XOR each element is its
own additive inverse. This reduction costs $\SO(n^2)$, and it
also explains why the $n,n^2,n^2$ guarantee matters.

\paragraph{Integer counts when all targets are given.}
For three lists of length at most $n$ with polynomially bounded
integer entries and weights, the preprint~\cite[Theorem~W1]{xuword}
states a deterministic $O(n^{1.8357})$ worst-case bound on the word RAM.
At every target position the output includes the number of matching
pairs, their signed sum of weight products and a witness whenever
the number of pairs is positive. This improves on our $O(n^{1.920280})$
time for that common case. We include the three-list bound to
illustrate the counting argument used for lengths $n,n^2,n^2$.
Our weight convention allows polylogarithmically many bits.
In Theorem~\ref{thm:range} the targets may be chosen adaptively
after preprocessing, and each query can specify two intervals.

Table~\ref{tab:comparison} separates counting from decision.
The entries for three lists in~\cite{thin} also give one count
per supplied target, with the integer result stated for unweighted sets. The 3SUM benchmark takes three distinct
positions in a single list. Its decision exponent serves as a
comparison with a different output guarantee.

\begin{table}[p]
\centering\small
\newcommand{\compnote}{\textsuperscript{*}}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Problem & Source & Output & Time & Type\\
\midrule
3XOR & \cite{thin} & Exact count & $n^{1.9931055}$ & D\\
     & Concurrent\compnote & Decision & $n^{1.9210}$ & R\\
     & Here & Exact count & $n^{1.920801}$ & D\\
\midrule
5-XOR & Classical & Exact count & $n^3$ & D\\
      & Concurrent\compnote & Decision & $n^{2.9917}$ & R\\
      & Here & Exact count & $n^{2.991539}$ & D\\
\midrule
7-XOR & Classical & Exact count & $n^4$ & D\\
      & Here & Exact count & $n^{4-\delta_4+o(1)}$ & D\\
\midrule
3SUM & \cite{thin} & Exact count & $n^{1.9931055}$ & D\\
     & \cite{benchmark} & Decision & $n^{1.81899}$ & D\\
     & \cite{xuword} & Counts and witness & $n^{1.8357}$ & D\\
     & Here & Exact count & $n^{1.920280}$ & D\\
\midrule
5-SUM & \cite{cimy} & Decision & $n^{3-\Omega(1)}$ & R\\
      & Here & Exact count & $n^{2.9847751}$ & D\\
\midrule
Odd SUM & \cite{cimy} & Decision & $n^{h-2^{-\Theta(h)}}$ & R\\
Odd SUM and XOR & Here & Exact count & $n^{h-\Omega(1/(h\log(2h)))}$ & D\\
\bottomrule
\end{tabular*}
\caption{Selected full-instance bounds, up to logarithmic factors.
D means deterministic and R randomized. Classical means meet-in-the-middle.
The 7-XOR row includes construction. Odd arity means $2h-1$ for
fixed $h\ge2$. Every count in a row marked Here allows signed weights.}
\label{tab:comparison}
\begin{minipage}{\linewidth}
\footnotesize
\smallskip
\noindent\textsuperscript{*}\ In concurrent work, Open Math~\cite[Theorem~1 and Corollary~2]{om} gives the randomized 3XOR and 5-XOR decision bounds. At common parameters the two leading costs agree with ours (Section~\ref{sec:decision-comparison}).
\end{minipage}
\end{table}

\begin{table}[p]
\centering\small
\begin{tabularx}{\linewidth}{@{}p{.135\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Problem & Earlier ingredients & Guarantee here\\
\midrule
3XOR & The refined binary parameters round to Carmel's $(.14271,.13384)$ for integer 3SUM~\cite[p.~14]{carmel}. Deterministic parity selection appears in~\cite[Remark~23]{avw}. &
Signed counts for every supplied target.\\
5-XOR & The two leading costs agree at common parameters with the concurrent decision bounds in Table~\ref{tab:comparison}. &
Each error is subtracted once, even if the search finds it several times.\\
3SUM & Wang's deterministic algorithm supplies the ternary law, costs, evaluation points and cutoff~\cite{wang}. &
The same parameters support signed counts for all targets within the stated bound. \\
5-SUM & Sharing low-cost subwords as in~\cite{wang}. &
A law on twelve digits and the unequal-list analysis give $O(n^{2.9847751})$ time. Section~\ref{pg:five-proof} gives all numerical inputs.\\
Indexing & Fast construction for integer membership~\cite{cimy} and randomized reporting~\cite{dgyz} give different tradeoffs. &
Deterministic exact counts for adaptive interval queries under both operations.\\
\bottomrule
\end{tabularx}
\caption{A parameter choice can serve more than one problem.
For 3SUM we use Wang's parameters for a counting problem.
For 5-XOR the leading costs agree at the same parameters.}
\label{tab:credit}
\end{table}

Table~\ref{tab:timing} compares the first and subsequent batches.

\begin{table}[htbp]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Method & Construction & Each new $D,E$\\
\midrule
Look up complements & $\SO(n^2)$ & $\SO(n^3)$\\
Store all source sums & $\SO(n^3)$ & $\SO(n^2)$\\
Theorem~\ref{thm:count} on each batch & None required & $O(n^{2.991539})$\\
Index of Theorem~\ref{lem:index} & $n^{3-\delta+o(1)}$ & $\SO(n^{2.625})$\\
\bottomrule
\end{tabular*}
\caption{For fixed $A,B,C$, each new 5-XOR batch asks $n^2$ questions. In the last row take $h=3$ in Theorem~\ref{lem:index}. We pay $O(n^{5/8})$ per question and reuse the same index for every batch.}
\label{tab:timing}
\end{table}

\paragraph{What operations do the proofs use?}
The index uses character transforms and fast rectangular matrix
multiplication. The supplied-target XOR algorithms use parity
checks, fixed-size independence tests and inclusion--exclusion
on ranked subset counts. They use cancellation. Giving each mark
weight $-2$ yields a Walsh coefficient, as Appendix~\ref{sec:walsh}
shows. The implementation keeps counts by rank and forms no
explicit Walsh transform or fast matrix product. We specify
the operations because the term \emph{combinatorial} has several
meanings~\cite[Section~2.3]{cimy}.

\paragraph{How large must the inputs be?}
The estimates are asymptotic. Even the
5-XOR allowances in Section~\ref{sec:rates} require a block length
above $6\cdot10^{20}$. For 7-XOR, Section~\ref{sec:index} uses
$K=50{,}331{,}648$ and bounds the number of distinct sums in a cell
by $2^{K-1}$ plus a positive allowance. Fitting even this estimate
into $\lceil n^{7\delta_4/4}\rceil$ requires
\[
     \log n>\frac{4(K-1)}{7\delta_4}>9\cdot10^{13}.
\]
Below this threshold the algorithm can store sorted sums instead.
The inequality tells us when the proof can start to apply.
It does not tell us when the index would run faster in practice.

\section{Proof Overview}\label{sec:overview}

Start with a bucket of pairs that pass a test for a target. There
may be too many pairs to inspect. Suppose instead that we can ask
for the number of pairs passing a second test and for the sum of
their weights. How would we know when to trust an answer?

\subsection{Choosing an exact count}

Take $X=(00,11)$ with weights $(1,-1)$ and $Y=(01,10,11)$ with
weights $(3,2,-5)$. We want XOR $01$. If the first test only checks
the last bit, three pairs survive. Table~\ref{fig:tiny} shows what
happens when the second test also checks the first bit.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}cccrcc@{}}
\toprule
$x$ & $y$ & $x\oplus y$ & Weight & Last bit & Both bits\\
\midrule
$00$ & $01$ & $01$ & $3$  & yes & yes\\
$11$ & $10$ & $01$ & $-2$ & yes & yes\\
$00$ & $11$ & $11$ & $-5$ & yes & no\\
\midrule
\multicolumn{4}{l}{Number of surviving pairs} & $3$ & $2$\\
\multicolumn{4}{l}{Sum of their weights} & $-4$ & $1$\\
\bottomrule
\end{tabular}
\caption{The false match lowers the weighted answer. Choose the
column with the fewest pairs, then read its weighted sum.}
\label{fig:tiny}
\end{table}

Each test keeps every true pair. If one test rules out all the
wrong sums, every test minimizing the number of survivors is exact.
We can therefore choose a test using ordinary counts and read the
signed answer from that test. This works even for an absent target.

Why should a short test suffice? All occurrences of $11$ disagree with
$01$ in the same bit. If we start with a bucket containing both $00$ and $11$,
each bit alone lets a wrong sum through. In general one coordinate
per distinct wrong sum suffices.
We do not know which coordinates to read. When the number of
different sums is constant, we can try every such set of coordinates.
For the index the number grows with $n$, so we will use short
remainders instead.

To count the pairs passing a linear test, fix the response of the
left input. The response needed on the right is then determined.
Thus we can restrict the two lists separately. Convolution counts
the pairs for many buckets at once.

\subsection{Bounding the number of sums in the worst bucket}

\paragraph{Can we bound the number of sums without listing them?}
Let $s$ count the distinct sums in the bucket and let $H_i(b)$ count the pairs whose sum has bit $i$ equal to $b$. Keep one representative of each sum. Two representatives disagree in at least one position. Counting the disagreements gives
\[
           \binom{s}{2}\le\sum_i H_i(0)H_i(1).
\]
In Table~\ref{fig:tiny} the two bits contribute $2\cdot1$ and $0\cdot3$. The two occurrences of $01$ overcount the disagreement with $11$, which is harmless for this upper bound. When a bucket contains a million occurrences of just one sum, the right-hand side is zero.

Suppose the average number of disagreements is at most $B$ over $F$ buckets. One bucket could account for all $FB$ disagreements. Even with $B=1$ and $F=n^3$ we would only get $s=O(n^{3/2})$. We want to replace the square root by a $K$th root for a large fixed $K$.

\paragraph{Which $K$-tuples should we count?}
Consider the three sums $01,10,11$. A parity check vanishing on the first two also vanishes on their XOR, the third. A uniform binary row gives three zeros with probability $1/4$, twice what independence would predict.

Over a prime field $\Fp$, for $K$ \emph{linearly independent} sums, a uniform row gives any prescribed $K$ answers with probability $p^{-K}$. There are many such tuples when $s$ is large. At each choice the previous vectors span at most $p^{K-1}$ possibilities. This leaves at least $(s-p^{K-1})_+^K$ ordered tuples, where $v_+=\max(v,0)$.

\paragraph{Can we count them without finding them?}
Read $K$ coordinates of a sum and apply an invertible linear transformation to the resulting $K$-vector. Write $T$ for this map and let $H_i(T)$ be the number of occurrences sent to the $i$th unit vector. Then
\[
              (s-p^{K-1})_+^K
                \ \le\ \sum_{T} H_1(T) \cdots H_K(T).
\]
Every product counts independent choices because their images are independent. Conversely, any independent $K$-tuple has a nonsingular $K$-row minor, whose inverse supplies the required change of basis. For fixed $K,p$ and dimension $O(\log n)$ there are only polylogarithmically many maps. As in the one-bit example, $Tx$ and the desired $T(x+y)$ determine $Ty$, so each factor comes from restricted counts. If the right-hand side averages at most $B$ over $F$ buckets, we get
\[
                         s\le p^{K-1}+(FB)^{1/K}
\]
in every bucket. The contribution of $F=n^3$ has fallen to $n^{3/K}$.

\paragraph{How do we choose the buckets?}
Append one linear measurement to the key. With XOR this splits each bucket in two. A fixed independent $K$-tuple reaches a prescribed child with probability $2^{-K}$ under a uniform parity check. It stays together in either child with probability $2^{1-K}$. This is the decrease we want in the sum of products. The index uses this argument directly, allowing a loss for rounding in the integer case.

We can find a row deterministically. For offline XOR, make a short list of parity checks on each piece of the word. We choose a row bit by bit, charging each test to the last bit that can affect it. Lemma~\ref{lem:parity} gives the joint guarantee, and Appendix~\ref{app:parity} gives the construction. We compute the score for each trial and take the smallest.

The same product will serve two different purposes.
Figure~\ref{fig:results} shows which parts of the proof depend
on each other. We start on the left, where repeated occurrences
of a single sum cause no difficulty.

\begin{figure}[htbp]
\[
\begin{array}{@{}c@{\qquad}c@{\qquad}c@{}}
\text{\S\ref{app:online} Convolution entries}
 &\text{\S\ref{sec:cells} Distinct sums}
 &\text{\S\ref{sec:cover} Local tables}\\
\downarrow &\swarrow\qquad\searrow &\downarrow\\
\text{\S\ref{sec:index} Pair index} &&\text{\S\ref{sec:report} Sparse reporting}\\
\downarrow &\text{\S\ref{sec:projection} Error correction}\ \searrow
 &\downarrow\\
\text{\S\ref{sec:apps} Intervals and odd arity}
 &
 &\text{\S\ref{sec:rates} Supplied targets}\\
\text{Theorems~\ref{thm:range}, \ref{lem:index}, Corollary~\ref{thm:batch}}
 &&\text{Theorem~\ref{thm:count}}
\end{array}
\]
\caption{Proof dependencies. The distinct-sum bound feeds both
branches. The index needs individual convolution entries. For
supplied targets the projection specifies which errors the
reporter must find.}
\label{fig:results}
\end{figure}

\subsection{Future targets need disjoint counts}

For an integer example, $8+7$ and $10+5$ both give $15$.
A test on the units digits alone sees sums $15$ and $5$.
Requiring $5$ loses the first pair. We can instead ask two
questions, one for each possible carry. Section~\ref{sec:carries}
follows this example through the proof with repeated values
and signed weights.

\paragraph{Give each pair a unique address.}
In Theorem~\ref{lem:index} we have at most $n^h$ pairs. Split each source into $R\asymp n^{1/4}$ groups and give each value a short key $\phi$. The cell of $(x,y)$ records its group pair $(i,j)$ and the shift $w=\phi(x)+\phi(y)$. Use $U\asymp n^{h-1/2-\delta}$ shifts. This gives
\[
     \underbrace{R^2U\asymp n^{h-\delta}}_{\text{cells to prepare}}
         \qquad\qquad
     \underbrace{R^2\asymp n^{1/2}}_{\text{group pairs to visit per query}}.
\]
For XOR a target $z$ specifies the shift $\phi(z)$. For integers, first guess the carries to recover the vector of digit sums. We also round each key coordinate. Adding two rounded numbers can lose one extra unit, so we try two shifts per coordinate. Each true pair has just one digit sum vector and one actual shift. We can add the exact counts even when two guesses visit the same cell.

\paragraph{Why does the product work here?}
A prescribed shift restricts the sum for every way of splitting it. Thus we need independence only among the sums. Starting with an average load at most $O(n^\delta)$, Section~\ref{sec:index} uses the full product to bound the number of distinct sum vectors in \emph{every} cell by $S=\lceil n^{7\delta/4}\rceil$. The extra exponent pays for rounding and for passing from the average to the largest cell.

\paragraph{Choose a test at query time.}
Regard a vector of length $D$ as the coefficients of a polynomial. Two vectors agree modulo a polynomial only if it divides their difference. Following Rabin~\cite{rabin}, Section~\ref{sec:fingerprint} gives $Q_0\ge 2DS$ remainder maps on which two different vectors agree at most $D-1$ times. Even $S$ wrong sums together spoil fewer than half the maps.

In a cell, fix the candidate sum vector $u$. For each map $g$ add the counts for \emph{all} response pairs $a+b=g(u)$, where $g(x)=a$ and $g(y)=b$. Only then minimize the multiplicity count and read the corresponding signed answer, as in Table~\ref{fig:tiny}. The winning map can depend on the cell and on $u$.

\paragraph{The cost of answering every target.} There are $Q_0$ maps and $Q_0$ possible responses on each side. A choice of $(g,a,b)$ leaves one restricted counting problem. There are $Q_0^3=n^{21\delta/4+o(1)}$ such choices. Just one table of $R^2U$ counts would already use our construction budget.

\subsection{Reading a convolution without writing the whole table}

Fix one choice of test and responses. Write $A_i$ and $B_j$ for the histograms of keys in the two restricted groups. All we need from this table at query time is an entry
\[
                     (A_i*B_j)(w)=\sum_v A_i(v)B_j(w-v).
\]
There are $2R$ input arrays and $R^2$ possible convolutions. Can we store something closer to the inputs, yet recover any one output entry quickly?

\paragraph{What is cheap after a transform?}
Take a character transform of each input array once. A transformed product at any location now costs two lookups and one multiplication. The difficulty is that a single row of the inverse transform reads all $U$ locations. Section~\ref{app:online} splits that row into a part we can read locally and two corrections we can prepare in advance.

\paragraph{Why can we read most of it locally?}
Group the coordinates into small sets called sites. After normalization the local transform squares to the identity. In a suitable basis it fixes some vectors and negates the others. A basis word with $t$ negative choices therefore gets the sign $(-1)^t$. Most words have weight $t$ near the mean.

On a short interval we can reproduce these signs with a low-degree polynomial. For example, on weights $3,4,5$ the quadratic $1-2(t-4)^2$ gives $-1,+1,-1$. The operator that counts negative choices is a sum of operators acting on one site each. Even in the original coordinates, applying it once can change only one site. Thus a quadratic asks for products within two changes of the query. The same reasoning works for every degree.

\paragraph{How do we correct the other weights exactly?}
The words outside the interval form two small tails. We use fast rectangular matrix multiplication to prepare their contributions for many group pairs at once. Even a tail is too large to scan per query. We store a single layer of each.

Here is the counting step behind that choice. For either tail we count weight from its own end. In the last pass a site can change only from weight zero to weight one. Suppose a contribution starts at weight one and must reach weight five through the stored layer of weight three. Four sites change. Any two can change first, giving $\binom42=6$ paths with the same coefficient. Divide the contribution by six before storing it. In general the divisor depends on the final weight, so we translate the inputs and query together to make that weight known in advance.

\paragraph{How much did we save?}
With the parameters of Section~\ref{sec:index}, each restricted index saves a factor of at least $n^{6.25\delta}$ over the full table, up to logarithmic factors. This pays for the factor of $n^{6\delta}$ we allow for all the tests. Reading one entry takes $\SO(n^{11/60})$ time. The total query exponent is at most
\[
 \underbrace{\tfrac12}_{\text{group pairs}}
 +\underbrace{\tfrac1{16}+\delta/8}_{\text{carries and shifts}}
 +\underbrace{6\delta}_{\text{tests}}
 +\underbrace{\tfrac{11}{60}}_{\text{one entry}}+o(1)<3/4 .
\]
For XOR there are no carries, one shift and fewer sites. This gives $O(n^{5/8})$ per target. To restrict the answer to two intervals, Section~\ref{sec:apps} partitions each into dyadic blocks and puts the two block numbers into the target. The slack in the query time pays for these extra lookups.

\subsection{Known targets let us find only the mistakes}

Take $|X|=n$ and $|Y|=|Z|=n^2$ as in 5-XOR. Keep just the last bit of each word for a moment. The triple
\[
             101\oplus011=110\ne000
\]
now looks like a solution. What should we subtract? The triple fails the original equation at two bits. We assign it to the first of them so that we subtract its weight exactly once.

\paragraph{How many mistakes can we afford?}
A false triple has a nonzero discrepancy. Under $d$ uniform independent parity checks it survives with probability $2^{-d}$. For $d=\lceil2.8\log n\rceil$ we get
\[
        \underbrace{2^d=O(n^{2.8})}_{\text{projected table}}
        \qquad\text{and}\qquad
        \underbrace{n^5/2^d\le n^{2.2}}_{\text{expected errors}}.
\]
We can fill the table in $\SO(2^d)$ time by counting marked subsets. We can also choose each row deterministically. Minimize the number of surviving triples among the listed rows. The unknown number of true triples contributes the same amount to every trial. Fewer than $2n^{2.2}$ errors survive (Section~\ref{sec:project-rows}).

For each prefix length $j$, append that prefix to each projected input. On the target side flip the last appended bit. A match must pass the projection, agree at the first $j-1$ original bits and fail at bit $j$. Each error belongs to one call. See Kirkpatrick et al.~\cite[Section~4.3]{kkmv} for projected 3XOR and Walsh convolution, and Liu~\cite[Section~4]{liufalse} for subtracting false modular matches.

\paragraph{How do we avoid scanning all $n^3$ pairs?}
Knowing the output is small is insufficient. For each of $n^2$ targets we could still spend $n$ unsuccessful dictionary lookups. We therefore count before we search.

\paragraph{Give each key several names.}
Assign each input a shorter linear key. Take $110$ and $011$. Their one bits overlap, but we can put these keys in positions 1 and 2 of a table. The disjoint names $\{1\}$ and $\{2\}$ then have union $\{1,2\}$ representing $110\oplus011=101$. Section~\ref{sec:cover} builds tables that work for every pair. A target requests only unions representing its key. Inclusion--exclusion counts all their splits. Small subsets cost us once, however many unions contain them. Each union has few large subsets, so we charge these to it.

\paragraph{What changes for known targets?}
In the index, all that mattered was the key of $x+y$. Here a
particular split of a union prescribes the keys of $x$ and $y$
separately. Consider two pairs sharing a left endpoint $x$.
Even if their sums are independent, a parity check on $x$ gives
only one bit for the two pairs together. Charging for four
independent bits would underestimate their chance of surviving.

We will bound the contribution of such a choice by erasing one
of its pairs. For this to work the shorter choice must already be
in the count. At scale $\mu$ we use
\[
                           \prod_{i=1}^{K}\left(1+\frac{H_i(T)}{\mu}\right).
\]
Each slot may be empty or hold a pair. Erasing one pair leaves another term in the same product. A term with $k$ pairs has weight $\mu^{-k}$. For a single test on $k$ independent sums, replacing $\mu$ by $\mu/p$ offsets exactly the probability $p^{-k}$ of prescribed answers. Section~\ref{sec:report} makes the corresponding calculation for all splits of a union.

\paragraph{Remove the remaining ambiguity.}
Return to $(x,y_1)$ and $(x,y_2)$ and erase the second pair.
The first pair still tells us $x$, and the common sum key fixes the key of $y_2$. There are few possibilities for $y_2$ because we also control the size of each source bucket. Section~\ref{sec:report} extends this argument to every dependence.

Finally, keep only the sums that agree with the target on a few more parity checks. We can choose the checks so that no surviving cell contains $K$ independent sums. Adjoin the target to the span. Its dimension is at most $K$, so at most $K$ coordinates separate all the values. We try all such tests and use the minimum in Table~\ref{fig:tiny}.

\paragraph{How do we open a positive request?}
Enumerate just enough of its split to identify a short list of possible left values $x$. For each one, look up $z\oplus x$ in the full right dictionary. This can find a match represented elsewhere. Sort the triples of values, remove duplicates and restore the original positions before subtracting.

\paragraph{Where is the saving in 5-XOR?}
Up to arbitrarily small slack, the three costs of the offline algorithm have exponents at most
\[
         \underbrace{2.8}_{\text{projection}},\qquad
         \underbrace{2.99153874}_{\text{locating positive requests}},\qquad
         \underbrace{2.2+0.596}_{\text{recovering errors}}.
\]
The middle term determines the running time. It pays for looking for errors even on an instance with none. Sections~\ref{sec:report}--\ref{sec:rates} bound all three costs. Listing the actual solutions has a different objective. Appendix~\ref{app:listing} gives time $O(n^{2.997}+T_v n^{0.09}+T)$ where $T_v$ counts distinct matching triples of grouped values and $T$ counts position tuples.

\paragraph{Reading the proofs.}
Section~\ref{sec:cells} uses linear independence over a prime field.
For the index, continue with Section~\ref{sec:index}. It uses
Theorem~\ref{thm:online} as a black box. Section~\ref{app:online}
proves that theorem using character transforms and rectangular
matrix multiplication. Readers interested in applications can go
directly from Section~\ref{sec:index} to Section~\ref{sec:apps}.
For the offline algorithms, go from Section~\ref{sec:cells} to
Section~\ref{sec:projection}. Section~\ref{sec:cover} uses elementary
entropy estimates. Table~\ref{tab:notation} distinguishes the objects
used in the two arguments.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Symbol or term & Meaning in the proof\\
\midrule
$h,n,M$ & There are $2h-1$ original lists of length at most $n$.
The balanced index uses two lists of length at most $M$.\\
$\omega_i,\omega'_j$ & Signed weights of source positions.
The test for equality always minimizes unweighted counts.\\
$z,u$ & The target $z$ gives a candidate sum vector $u$ for
each admissible carry pattern. For XOR, $u=z$.\\
$K,\mathcal T$ & Number of slots and family of linear maps
used to count independent choices in a cell.\\
\midrule
$\tau,\delta$ & Query exponent in $M$ and construction saving in
$n$ for the unequal-list index.\\
Index cell & One group on each side and the shift
$\phi(x)+\phi(y)$. A pair belongs to exactly one such cell.\\
Site, $\mathcal E$ & A factor of the convolution group and the set
of exceptional basis words in its transform.\\
Dyadic block & An interval in the binary tree of positions.
Its number is encoded in an interval query.\\
\midrule
Key block & A fixed number of linear measurements appended to a key
in one step of the reporting algorithm.\\
Requested cell & A target and a choice of local table and output
word for each key block. A pair can occur through several splits.\\
$\rho,\kappa$ & Density of ones for the binary law and cost cutoff
per digit for deciding which subwords to share.\\
$T_v,T$ & Matching triples of values and matching tuples of
positions, counted separately for listing.\\
\bottomrule
\end{tabularx}
\caption{A cell always holds a multiset. The index partitions the
pairs, whereas the reporter may see the same pair several times.}
\label{tab:notation}
\end{table}

\section{Indexing tradeoffs}\label{sec:comparisons}

A fast query can come with a quadratic construction cost. In the
seven-list application that cost would rule out a saving. We compare
the three resources separately and then put the tradeoffs on the
same input scale.

Table~\ref{tab:index-prior} compares indexes for two lists of
length $M$. We suppress logarithmic factors and put
$s=\Omega(\tau^2/\log(2/\tau))$. For example, the interval-count
consequence of~\cite{dgyz} can use less space for a particular
$\tau$. The cost of building it is still quadratic up to logarithms.

\begin{table}[htbp]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llllll@{}}
\toprule
Source & Build & Space & Query & Output & Type\\
\midrule
\cite{kp} & Any & $M^{2-\tau/3}$ & $M^\tau$ & Membership & D\\
\cite{dg} & $M^2$ & $M^{2.5-\tau}$ & $M^\tau$ & Witness & R\\
From \cite{dgyz} & $M^2$ & $M^{2-\tau/3}$ & $M^\tau$ & Interval count & R\\
\cite{cimy} & $M^{1.965}$ & $M^{1.965}$ & $M^{.965}$ & Membership & R\\
From \cite{carmel} & $M^{1.921}$ & $M^{1.921}$ & $M^{.921}$ & Membership & R\\
Concurrent\textsuperscript{*} & $M^{2-\eps_\tau}$ & $M^{2-\eps_\tau}$ & $M^\tau$ & Witness & R\\
\midrule
Theorem~\ref{thm:range} & $M^{2-s}$ & $M^{2-s}$ & $M^\tau$ & Interval count & D\\
\bottomrule
\end{tabular*}
\caption{A shorter construction can matter even for one batch of
queries. D means deterministic and R randomized. The rows marked
\emph{From} are derived in Appendix~\ref{app:prior}. The last row gives
interval counts for SUM and XOR.}
\label{tab:index-prior}
\begin{minipage}{\linewidth}
{\footnotesize\noindent\textsuperscript{*}\ In concurrent work on jumbled indexing, Open Math~\cite[Lemma~4 and proof of Theorem~2]{omindex} obtains some $\eps_\tau>0$ for every fixed $\tau>0$. With high probability the integer index finds a witness for every achievable sum.\par}
\end{minipage}
\end{table}

\paragraph{Space and search.}
Goldstein et al.~\cite[Conjectures~5--6]{gklp} asked how little space suffices for fast membership queries in 3SUM-Indexing. For $0<\tau<1$, compare Kopelowitz and Porat~\cite[Theorem~1.1]{kp} with the search bound of Dinur and Golovnev~\cite[Theorems~4 and~6]{dg}. The latter randomized search applies to SUM and XOR and improves the space exponent for $\tau>3/4$.

\paragraph{Reporting and batches.}
For $0\le\sigma\le1$, at space $\SO(M^{2-\sigma})$, Dinur et al.~\cite[Lemma~5.2]{dgyz} report $t$ witnesses in total time
$\SO(M^{2\sigma}t+\min\{M^{3\sigma},M^{1/2+\sigma}\})$.
Preprocessed 3SUM~\cite{kkmv,ckk} allows arbitrary source subsets and a batch of targets. Our queries specify intervals and a single target.

For a fixed query exponent, the integer membership bounds
in~\cite{cimy,carmel} can give smaller construction exponents. Our index uses fast rectangular matrix multiplication for exact interval counts at every fixed $0<\tau\le1$. A fixed power saving with polylogarithmic queries remains open~\cite[Conjecture~5]{gklp}.

\paragraph{How does the saving depend on the query exponent?}
Let $m,b$ be the two nonzero lengths and $q=\sqrt{mb}$. Consider a batch $Z$ of targets. For sufficiently small fixed $\eps>0$, compare total times of the form
\[
                       O\big(q^{2-\eps}+(m+b+|Z|)q^\alpha\big).
\]
Use integer values of magnitude $q^{O(1)}$ and binary words of $O(\log q)$ bits. Chan et al.~\cite[Corollary~3.5]{cimy} give this bound for randomized integer membership. Theorem~\ref{lem:index} gives deterministic exact counts for both operations, even if the targets arrive later. The respective guarantees are
\[
\begin{array}{rl}
  \text{Chan et al.}&\alpha=O(1/\log(1/\eps)),\\[2pt]
  \text{Theorem~\ref{lem:index}}&\alpha=O(\sqrt{\eps\log(1/\eps)}).
\end{array}
\]

To see the second bound, take $h=\lfloor c/\sqrt{\eps\log(1/\eps)}\rfloor$ for a sufficiently small absolute constant $c>0$ and put $n=\lceil q^{2/h}\rceil$. Then $h\ge2$ and $2\delta/h>\eps$ for small enough $\eps$. If one length is below $n$, sort the longer list, add weights of equal values and scan the shorter list per query. Otherwise both lengths are at most $q^2/n\le n^{h-1}$, so Theorem~\ref{lem:index} applies. Construction then costs $q^{2-2\delta/h+o(1)}$ and each lookup takes $O(q^{3/(2h)})$. In either case $\alpha=O(1/h)$ suffices.

For balanced lists, the earlier tradeoff guarantees query exponent $\tau$ by taking a construction saving of $2^{-\Theta(1/\tau)}$. Our saving is $\Omega(\tau^2/\log(2/\tau))$ in both construction time and space. This comparison concerns the dependence as $\tau$ tends to zero.

\paragraph{Scope of the comparisons.}
We cite repository manuscripts and benchmark records to identify
algorithms and parameters. The
\href{https://github.com/kolinhuang0427/open-math-results/blob/295ceba9cf40ea956b76d3969f448f16e0104a93/README.md\#L5}{repository} for~\cite{om,omindex} distinguishes its internal checks from external peer review.
Our proofs and numerical bounds can be checked independently of the comparison results.

\section{Bounding the number of distinct sums}\label{sec:cells}

The index and the search both need two guarantees. A linear key
must confine the number of distinct sums in a bucket. Once we
have this guarantee, we need to recognize which pairs have the
desired sum. We prove the counting bound first, give two ways to
choose a key and then show how to recognize equality.

A \emph{cell} is a multiset of vectors in $\Fp^D$, where $p$ is prime. Usually these vectors are sums $x+y$. Every representation of a sum adds one occurrence. We can count occurrences cheaply. How can these counts tell us how many \emph{distinct} sums a cell contains?

\subsection{Counting independent choices}

Take two sums $110$ and $011$. Reading the outside bits gives $10$ and $01$. Their two pattern counts multiply to the number of ordered choices. Reading the first two bits gives $11$ and $01$. Adding the first bit to the second gives the same patterns $10$ and $01$ as before. We can afford to count a choice several times.

Fix an integer $K\ge1$ and pad $D$ to at least $K$ with zeros. Let $\mathcal T$ contain
all maps that read $K$ coordinates in increasing order and then apply an
invertible $K\times K$ matrix over $\Fp$. Write $e_i$ for the $i$th unit
vector. For $T\in\mathcal T$ let $H_i(c,T)$ count the occurrences in
cell $c$ mapped to $e_i$. The product $\prod_i H_i(c,T)$ counts all ways to choose an occurrence for each pattern. Sum over the maps to get
\[
                W(c)=\sum_{T\in\mathcal T}\prod_{i=1}^K H_i(c,T).
\]
For the index this full product will suffice. In the offline proof
we will sometimes have to erase a pair from a choice. To keep the result of that erasure in the same count, also
allow empty slots. At scale $\mu >0$ this gives
\begin{equation}\label{eq:moment}
 \Phi(c,\mu)=\frac1{|\mathcal T|}\sum_{T\in\mathcal T}
              \prod_{i=1}^K\left(1+\frac{H_i(c,T)}{\mu}\right).
\end{equation}
Think of $K$ numbered slots. Each slot is empty or contains one
occurrence with the specified image. The occupied vectors are
independent since their images are distinct unit vectors. A choice
with $k$ occupied slots has weight $\mu^{-k}$ within the product.

\begin{lemma}[Distinct values]\label{lem:cell}
A cell with $b$ occurrences and $s$ distinct vectors satisfies
\begin{equation}\label{eq:distinct}
        (s-p^{K-1})_+^K\le W(c)\le |\mathcal T|\mu^K\Phi(c,\mu).
\end{equation}
In particular,
\[
       s\le p^{K-1}+\mu \bigl(|\mathcal T|\Phi(c,\mu)\bigr)^{1/K},
       \qquad \Phi(c,\mu)\le(1+b/\mu)^K.
\]
\end{lemma}
\begin{proof}
For counting purposes fix one representative of each distinct
vector. Consider building an independent tuple in order. At each step at most $p^{K-1}$ vectors lie in the
span so far. Each completed tuple maps to $(e_1,\ldots,e_K)$ under
some $T$, by taking $K$ independent rows of its column matrix and
inverting that square matrix. The fully occupied terms alone thus
count at least $(s-p^{K-1})_+^K$ choices before scaling and averaging,
where $v_+=\max(v,0)$. Expanding the product gives the upper bound for $W$. Each factor in the average is at most $1+b/\mu$.
\end{proof}

For fixed $p,K$ and $D=O(\log n)$ there are only
$\binom DK|\mathrm{GL}_K(\Fp)|$ maps, polylogarithmically many.
To compute $H_i$ for sums, restrict the inputs to $Tx=u$ and $Ty=e_i-u$
and add the counts over $u\in\Fp^K$. Keep the cells and representations
fixed throughout. Multiply the counts within each cell before summing
over cells.

\subsection{Parity checks for supplied XOR targets}\label{sec:parity}

A uniform parity check gives any prescribed responses on $k$
independent words with probability $2^{-k}$. Trying every check
may already cost more than the time we can afford. Following
Alman and Vassilevska Williams~\cite[Remark~23]{avw}, we use a
short list with almost the same guarantee.

\begin{lemma}[Balanced parity checks]\label{lem:parity}
On $D=O(\log n)$ bits, fix a constant $b\ge1$ and take an integer
$1\le m=O(\log n)$. In $\SO(n^{1/4})$ time we can deterministically
make a list of polylogarithmic length such that any prescribed
responses on $k\le b$ independent words occur on at most
$(1+1/m)2^{-k}$ of the list. Count repeated rows separately.
\end{lemma}

\begin{proof}
The bias of a list is the largest absolute difference between the
frequencies of the two answers on a nonzero word. We need bias at
most $2\theta$, where $\theta=1/(4m\,2^b)$. Small-bias sets are
standard~\cite{aghp}. Appendix~\ref{app:parity} constructs the list
within the claimed time using parity checks and integer arithmetic.
Here is why this one-word guarantee suffices.

For $1\le k\le b$ independent full words consider the $2^k-1$ nonempty XORs
of them with the corresponding desired parities. All these words
are nonzero. A row with the prescribed response pattern passes all
the tests. Any other row passes exactly $2^{k-1}-1$, by pairing
subsets that differ on one incorrect response and then omitting
the empty set. If a fraction $\gamma$ of the rows have the desired pattern,
\[
      (2^{k-1}-1)+2^{k-1}\gamma\le(2^k-1)(1/2+\theta).
\]
This gives $\gamma\le 2^{-k}(1+2\theta(2^k-1))\le 2^{-k}(1+1/m)$.
The only use of independence is that no nonempty XOR is zero.
\end{proof}

\subsection{Remainders for integer sums and for indexing}\label{sec:fingerprint}

For integer sums and for the data structure, including its XOR
version, it is convenient to get two tools from one construction.
For the offline XOR proof, continue with Section~\ref{sec:one-test}.

When choosing a bucket, we want a single measurement that acts almost
like a uniform row on a few independent vectors. When testing equality,
we want a longer measurement that rarely confuses two given vectors.
We first solve the second problem. The first will take one more step.

\paragraph{Why remainders?}
Two integers have the same remainder modulo a prime only if the
prime divides their difference. A small nonzero difference has few
different prime divisors. We would like exactly this argument for
vectors, with the extra condition that the remainder preserve vector
addition. Rabin's fingerprinting method~\cite{rabin} suggests the
following choice. Read a vector $v\in\Fp^D$ as the coefficients of
\[
                V(X)=v_0+v_1X+\cdots+v_{D-1}X^{D-1}.
\]
Take the remainder on division by a fixed monic polynomial. Its
coefficient vector is a linear function of $v$. Distinct irreducible
polynomials play the role of distinct primes.

\begin{lemma}[A list of remainders]\label{lem:remainders}
For any prime $p$ and integers $t,D\ge1$, put $Q=p^t$. We can list
$Q$ linear maps $g:\Fp^D\to\Fp^t$, allowing repetitions, such that
\[
             \Pr_g[g(v)=0]\le (D-1)/Q\qquad(v\ne0).
\]
The list takes $Q\operatorname{poly}(t,\log p)$ time to construct,
and each map takes $\operatorname{poly}(D,t,\log p)$ time to apply.
\end{lemma}

\begin{proof}
The test indexed by a monic irreducible polynomial $f$ returns
the coefficient vector of $V\bmod f$, padded with zeros to length $t$. Use all $f$ whose
degrees divide $t$. Enter each one $\deg f$ times.

\emph{Why repeat a test?} A failed test on $v\ne0$ means that
$f$ divides $V$. Multiply the distinct listed factors of $V$.
This product still divides $V$, and its degree counts exactly
the failed entries, including repetitions. It is at most $D-1$. For
$p=t=2$ the list is
\[
               X,\quad X+1,\quad X^2+X+1,\quad X^2+X+1.
\]
The last three tests fail on $X^3+1=(X+1)(X^2+X+1)$.

\emph{Why does the list have length $p^t$?}
Write $I_d$ for the number of monic irreducibles of degree $d$.
Pick a monic polynomial of degree $t$ uniformly. A fixed $f$ of
degree $d$ divides it at least $j$ times with probability $p^{-dj}$
when $dj\le t$, since the quotient by $f^j$ is monic of degree
$t-dj$. Add these probabilities over $j$ to get the average
multiplicity. Factoring always accounts for all $t$ degrees, so
\[
             t=\sum_{dj\le t}d I_d\,p^{-dj}
             \qquad(d,j\ge1).
\]
Subtract the same formula for degree $t-1$. Only $dj=t$ remains,
giving $1=p^{-t}\sum_{d\mid t}d I_d$. This averaging argument
counts a finite list. The algorithm constructs it deterministically.

To make the list, for each required $d$ start with all monic
polynomials of degree $d$. Cross out products of two monic polynomials
of positive degrees $i,d-i$. For each $i$ there are just $p^d$
pairs. The remaining entries are precisely the irreducibles.
\end{proof}

The algorithm can use ordinary long division on coefficient lists.
Algebraically, a remainder modulo an irreducible also represents
evaluation at a root in an extension field. The construction needs
no choice of such a root.

\paragraph{From a remainder to a single row.}
Take the dot product of the remainder with a vector $u\in\Fp^t$.
For a fixed nonzero remainder, exactly $1/p$ of the choices of $u$
give each possible answer. More generally, if several remainders
are independent, the same counting argument gives uniform joint
answers. The only risk is that two or more vectors become
dependent, or one becomes zero, when we take remainders.
For example, two different nonzero binary vectors can acquire
the same remainder. Their sum then has remainder zero. This
suggests looking at every nonzero linear combination at once.
For $k$ independent inputs, we have to guard against $p^k-1$
such combinations. We can tolerate a bad fraction $p^{-k}/m$
because even a perfect row distribution would give each pattern
probability $p^{-k}$. This explains both factors of $p^b$ below.

\begin{lemma}[Short list of rows]\label{lem:menu}
For $b,m\ge1$ choose $Q=p^t$ least with $Q\ge mDp^{2b}$. Compose
each map of Lemma~\ref{lem:remainders} with every dot product on
$\Fp^t$. For any $k\le b$ independent vectors, the fraction of these
$Q^2$ rows giving any prescribed $k$ answers is at most
$(1+1/m)p^{-k}$. The list takes $Q^2\operatorname{poly}(D,t,\log p)$
time to construct.
\end{lemma}
\begin{proof}
If the images become dependent, a nonzero combination of the
original vectors has remainder zero. There are fewer than $p^k$
combinations to consider. The fraction of bad maps is at most
$p^k D/Q\le p^{-k}/m$ by the previous lemma. For every good map,
the $k$ prescribed answers give $k$ independent linear equations
on $u$, with exactly $p^{t-k}$ solutions. Even allowing every answer
on every bad map gives the bound.
\end{proof}

For fixed $p,b$ and $m,D=O(\log n)$ the time and list size are
polylogarithmic in $n$. We try the entire list. Probabilities in
these two lemmas always mean fractions of list entries.

\subsection{Using the tests}\label{sec:one-test}

\paragraph{Choosing rows.}
Use Lemma~\ref{lem:parity} for offline XOR and Lemma~\ref{lem:menu}
for integer sums and both indexes. The same argument now works in
each setting. On $k\le b$ independent vectors the fraction of rows
with prescribed responses is at most $(1+1/m)p^{-k}$.
When $s=O(\log n)$ blocks each use a fixed number $b_0$ of rows, take
$m=sb_0$ and try all row choices in one block together. This is
still a polylogarithmic list. The fraction giving prescribed block
responses on $k\le b$ independent vectors is at most
\[
             \chi P^{-k},\qquad P=p^{b_0},\qquad
             \chi=(1+1/(sb_0))^{b_0},\qquad \chi^s\le e.
\]
A minimizing choice does at least as well as this average.

\paragraph{Testing equality by a minimum.}
A test that excludes a wrong sum excludes every occurrence of that sum.

\begin{lemma}[Separating a target]\label{lem:separate}
Let a cell contain a multiset of vectors and let $z$ be any target.
For each map $g$ in a list count the occurrences $v$ with $g(v)=g(z)$.
If some map separates $z$ from all wrong vectors in the cell,
the smallest count is the multiplicity of $z$. For signed weights,
read the weighted answer from any test attaining the smallest
\emph{unweighted} count.
\end{lemma}
\begin{proof}
Every map keeps all occurrences of $z$. A separating map keeps
only those occurrences. Hence every minimizer keeps exactly those
occurrences, even when $z$ is absent.
\end{proof}

The example in Table~\ref{fig:tiny} shows why the minimum must
use multiplicities. To find a good test even when the target is
absent, include it in the comparison with each wrong vector.

The useful property of universal hashing~\cite{cw} here is a bound on collisions.
Suppose that there are at most $S$ distinct vectors in the cell
and any two different vectors agree on at most a fraction $\gamma$
of the maps. Cross out all maps that confuse $z$ with any wrong
vector. The fraction crossed out is at most $S\gamma$. If
$S\gamma<1$, some separating map remains.

\paragraph{Computing the minimum.}
For each additive map $g$, add the counts with $g(x)=u$ and
$g(y)=g(z)-u$ over all $u$. To serve every target, prepare all
response pairs. With $Q_0$ maps and $Q_0$ responses per side this
takes $Q_0^3$ restricted counts.

Choose $Q_0=p^t$ least with $Q_0\ge 2DS$. At most half the maps of
Lemma~\ref{lem:remainders} are crossed out. Since $Q_0<2pDS$, we pay
$\SO(S^3)$ for the number of counts at fixed $p$ and logarithmic
dimension. We use remainders for integer sums and both indexes.
Offline XOR reads a few coordinates instead (Section~\ref{sec:exact-xor}).

\subsection{From integer sums to vector sums}\label{sec:carries}

Write the digits of a number from low to high. A query for $15$
in base ten has digits $(5,1)$. What should we ask a procedure
that adds the two digit vectors coordinate by coordinate?

\paragraph{One target, two questions.}
Take $X=(3,3,5)$ and $Y=(2,0)$ with target $5$. Add $5$ to
each source value, as in the translation below. Every pair sum
increases by $10$, so the new target is $15$. Give the left positions
weights $(3,-1,1)$ and the right positions weights $(1,-2)$.
The table shows all matching pairs after translation.
\begin{center}
\begin{tabular}{@{}clcrr@{}}
\toprule
Carry into tens & Pairs by value & Raw digit sum &
Pair count & Total weight\\
\midrule
$0$ & $10+5$ & $(5,1)$  & $1$ & $-2$\\
$1$ & $8+7$  & $(15,0)$ & $2$ & $3-1=2$\\
\bottomrule
\end{tabular}
\end{center}
Asking only for $(5,1)$ misses both copies of $8+7$. Asking
both questions gives three pairs of positions and signed sum
zero. Each pair belongs to one row, even if several positions
carry the same value.

\paragraph{The general rule.}
Let $B_0$ be the maximum of one and the absolute source values.
Reject $|z|>2B_0$. Add $B_0$ to each source and $2B_0$ to $z$.
All translated sums lie in $[0,4B_0]$. Take the least $D$ such
that $F^D>4B_0$ for a radix $F\ge2$. Write $z_i$ for digit $i$
of the translated target and $u_i$ for the sum of the two source
digits before carrying. At column $i$ ordinary addition says
$u_i+c_i=z_i+F c_{i+1}$. Read this equality backwards.
\begin{equation}\label{eq:carries}
   u_i=z_i-c_i+F c_{i+1},\qquad c_0=c_D=0,\quad
   c_1,\ldots,c_{D-1}\in\{0,1\},\quad 0\le i<D .
\end{equation}
Try every internal carry string. Discard any resulting vector
with an entry outside $[0,2F-2]$.

\paragraph{Why we can add the answers.}
A matching pair determines the carries successively from $c_0=0$.
Indeed $c_{i+1}=\lfloor(u_i+c_i)/F\rfloor$, which is zero or one
since $u_i+c_i\le 2F-1$. The choice of $D$ rules out a final carry.
Conversely, if its raw digit sum equals a candidate $u$, then
\[
 \sum_{i=0}^{D-1}(u_i-z_i)F^i
   =\sum_{i=0}^{D-1}(c_{i+1}F^{i+1}-c_iF^i)
   =c_DF^D-c_0=0 .
\]
Thus the candidate questions partition the matching pairs.
Some parts can be empty. Over a prime field of order $p>2F$
the same argument applies because all raw digits lie below $p$.

\paragraph{How many questions?}
The only guesses are the $D-1$ internal carries. Since
$F^{D-1}\le4B_0$, their number satisfies
\[
         2^{D-1}\le (4B_0)^{1/\log F}.
\]
For any fixed rational $\nu>0$ and polynomial bound on $B_0$,
a sufficiently large fixed radix makes this at most $n^\nu$
for large $n$. Both the radix and the translation can be fixed
before any queries arrive. We choose the prime after the radix.

\section{An index for every target}\label{sec:index}

Return to the three pairs making $15$ in Section~\ref{sec:carries}.
We know which two digit vectors to ask for. Now imagine that
the pairs are divided among many cells, and we can afford to
inspect only a few cells per query. We need two facts.
\begin{enumerate}
\item Given a candidate sum vector $u$, we can name a short list
of cells containing every pair whose sum vector is $u$.
\item Given a cell on this list, we can count exactly the pairs
in it with sum vector $u$, including their signed weight.
\end{enumerate}
The first fact concerns where a pair goes. The second concerns how
many \emph{different} sums can get there with it. We prove that
these facts suffice before showing how to choose the keys and pay
for the counts. Throughout we assume the size conditions of
Theorem~\ref{lem:index}, namely $|X||Y|\le n^h$ and
$\max(|X|,|Y|)\le n^{h-1}$.

Fix $h\ge2$ and write
\[
  N=\log n,\qquad L_h=\lceil\log(16h)\rceil,\qquad
  \delta=\frac{1}{2^{17}hL_h}.
\]
The budget is $n^{h-\delta+o(1)}$ for construction time and space.
We allow $O(n^{3/4})$ time for an integer query and $O(n^{5/8})$
for XOR. An empty source gives answer zero. For the bounded values
of $n$ excluded in the estimates below, store all pairs sorted by sum.

\subsection{Group pairs and possible shifts}

Merge equal values in each list. Keep both the multiplicity and
the sum of the weights, even when the latter is zero. Divide the
distinct values on each side as evenly as possible into
$R=2^{\lceil N/4\rceil}$ groups, allowing empty groups. A query
can visit all $R^2=\Theta(n^{1/2})$ group pairs. Each contains at
most
\[
   (|X|/R+1)(|Y|/R+1)
      \le n^h/R^2+2n^{h-1}/R+1\le 4n^h/R^2
\]
pairs of values. Here we used both size hypotheses of the theorem
and $R\le n$.

Let $\phi$ assign each source value a key in an additive group
of order $U$. The \emph{index cell} of $(x,y)$ records its
group pair and the shift
$w=\phi(x)+\phi(y)$. Take
\[
   V=h-\tfrac12-\delta,\qquad U=\Theta_h(n^V),\qquad
   S=\lceil n^{7\delta/4}\rceil .
\]
There are $R^2U=\Theta_h(n^{h-\delta})$ cells, with at most
$O(n^\delta)$ pairs of values on average. Our goal is at most $S$
distinct sum vectors in each cell.

The bound $S$ concerns distinct vectors. A million copies of
one sum use only one of the $S$ places.

A query can afford all $R^2$ group pairs. It needs a short list
of shifts for each sum vector. For construction we will read the
same relation backwards, asking which measurements of a sum
are consistent with a fixed shift.

\paragraph{XOR.}
Pad all source words with zeros to a common width $D\ge1$. A target
with a nonzero bit beyond this width has answer zero. Use
$m=12L_h\lceil VN/(12L_h)\rceil$ linear forms over $\mathbb F_2$
as the key, so $U=2^m$. For the sum vector $u=x\oplus y$ the shift
is exactly $\phi(u)$. Conversely, fixing one shift bit prescribes
a parity of $u$.

\paragraph{Integer addition.}
Use the translation in~\eqref{eq:carries}, taking $B_0$ to be
the maximum of one and the absolute source values. Reject targets
outside $[-2B_0,2B_0]$. For sources of magnitude at most $n^{C_0}$,
a fixed power-of-two radix $F\ge 2^{16(C_0+2)}$ gives
$D\le N/16+O(1)$ digits for every translated sum. Write $x,y$ for
the translated source digit vectors. The sum vector $u=x+y$ records
the digit sums before carrying. Each is below $2F$, so we can work
over a prime field of order $p>2F$.

We would like to choose the number $B$ of possible shifts in one
coordinate independently of $p$. Take a linear form $\ell$ over
$\Fp$ and use the representative of $\ell(x)$ in $[0,p)$ to set
\[
             \phi_i(x)=\left\lfloor B\ell(x)/p\right\rfloor.
\]
Even for a fixed value of $\ell(u)$ the shift can vary. For example,
with $p=17$ and $B=5$ the residues $2,2$ round to $0,0$ while $0,4$
round to $0,1$. Both residue sums are four.

The same one-bit ambiguity as in ordinary addition appears here.
Write $B\ell(x)/p=\phi_i(x)+\theta_x$ and likewise for $y$, using
residue representatives in $[0,p)$ and fractional parts
$0\le\theta_x,\theta_y<1$. Reducing $\ell(x)+\ell(y)$
modulo $p$ removes a multiple of $B$ after scaling. Hence for
$w_i=\phi_i(x)+\phi_i(y)\bmod B$,
\begin{equation}\label{eq:round}
  \phi_i(u)\equiv w_i+\lfloor\theta_x+\theta_y\rfloor
                  \pmod B,\qquad
  \lfloor\theta_x+\theta_y\rfloor\in\{0,1\}.
\end{equation}
\emph{At query time}, $u$ is known. Try $\phi_i(u)$ and
$\phi_i(u)-1$ modulo $B$. In the example both shifts $1$ and $0$
are needed. \emph{During construction}, $w_i$ is fixed. Then
$\ell(u)$ lies in two adjacent bins, a cyclic interval of at most
$2p/B+1$ residues. The allowed fraction is at most $3/B$ for
$p>B$. This holds for every way to split $u$ into two summands.

\paragraph{How many coordinates can we afford?}
Each extra coordinate doubles the possible shifts and costs
a factor of three in the bound for a fixed shift. We can make
both losses small by using many bins per coordinate. Choose
a constant $B$ with $\log B\ge8h/\delta$. We specify its prime
factors when we prepare the convolutions. Take
\[
     p>\max\{2F,3B\}\text{ prime},\qquad
     m=2\left\lceil\frac{VN}{2\log B}\right\rceil,\qquad U=B^m .
\]
This rounds the key length up to an even number of coordinates,
so we can later pair them. It gives $VN\le\log U<VN+2\log B$ and
\[
       m\le\delta N/8+2,\qquad
       2^m\le4n^{\delta/8},\qquad 3^m\le n^{\delta/4+o(1)} .
\]
Thus a query pays at most $4n^{\delta/8}$ for the shift guesses
per candidate. The construction uses the last bound.

\subsection{Answering a query once the cells are small}\label{sec:read-cell}

Assume for now that each cell contains at most $S$ distinct sum
vectors. A cell can still have many pairs of positions. We explain
how to obtain their contribution without inspecting the pairs.

\paragraph{Which counts should we add?}
For XOR, use the target as the sum vector $u$ and take $w=\phi(u)$.
For integers let $\mathcal U(z)$ contain the candidates
in~\eqref{eq:carries}, and put
$\mathcal W(u)=\{\phi(u)-e\bmod B:e\in\{0,1\}^m\}$.
For XOR the corresponding sets are singletons.
For a cell $c=(i,j,w)$ write $F_c(u)$ for the total weight of
its pairs with raw sum vector $u$. Then
\[
   f(z)=\sum_{u\in\mathcal U(z)}
         \sum_{w\in\mathcal W(u)}\ \sum_{i,j=1}^R F_{(i,j,w)}(u).
\]
Indeed, a matching pair determines its raw sum vector, its
actual shift and both groups. We try that vector and that
shift by~\eqref{eq:carries} and~\eqref{eq:round} in the integer
case, and by linearity for XOR. Each summand uses an exact
vector equality. Thus the pair contributes once. Two different
vectors can lead us to the same cell, where we ask two
different questions.

\paragraph{How do we recognize the right count?}
Fix $c,u$. Each remainder map $g$ of Lemma~\ref{lem:remainders}
gives two numbers. Let $C_g$ count the pairs of positions in $c$
passing $g(x+y)=g(u)$ and let $A_g$ sum their weights. Every
test keeps the true pairs. A wrong vector spoils at most $D-1$
tests, however often it occurs. Choose the least power $Q_0$ of
$p$ with $Q_0\ge 2DS$. Out of $Q_0$ tests at most $S(D-1)$ are
spoiled, so some test keeps precisely the true pairs. By
Lemma~\ref{lem:separate},
\[
      g_*\in\argmin_g C_g\qquad\Longrightarrow\qquad F_c(u)=A_{g_*}.
\]
This also covers an absent $u$. The minimizing map may depend
on both $u$ and $c$.

\paragraph{The query for $15$.}
To illustrate the tests alone, treat the six pairs of positions
from Section~\ref{sec:carries} as a single cell. Use an odd prime $p>20$.
The maps $g_a(s,t)=s+at\bmod p$ are the remainders modulo $X-a$
of $s+tX$. Two such tests suffice for the example.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
& \multicolumn{2}{c}{$g_{10}(s,t)=s+10t$} &
  \multicolumn{2}{c}{$g_0(s,t)=s$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Candidate $u$ & Pairs & Weight & Pairs & Weight\\
\midrule
$(5,1)$  & $3$ & $0$ & $1$ & $-2$\\
$(15,0)$ & $3$ & $0$ & $2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
Neither $13$ nor $17$ passes either test for these candidates. The first test groups both ways of making
$15$ together. The second separates them by the raw units digit. For $(15,0)$ taking the
smaller signed sum would give $0$ in place of $2$. Taking the
smaller count gives the correct weights in both rows.

\paragraph{Which counts do we store?}
For a remainder map $g$ and responses $a,b$,
restrict the left inputs to $g(x)=a$ and the right inputs to
$g(y)=b$. Call $(g,a,b)$ a \emph{channel}. Each channel gives $R$
left and $R$ right key histograms. For groups $i,j$ with histograms
$A_i,B_j$, the restricted count at shift $w$ is one entry
\[
                (A_i*B_j)(w)=\sum_v A_i(v)B_j(w-v).
\]
We prepare two convolution indices per channel, one on the
multiplicities and one on the signed weight sums.

\paragraph{Why add before minimizing?}
For a fixed $g$, add the two kinds of entries over all response
pairs $a+b=g(u)$. Each passing pair has exactly one such split,
so these totals are $C_g$ and $A_g$. An individual split can miss
true pairs. Only the totals have the common lower bound on
multiplicity that makes the minimum exact.

We have used two promises. The next subsection bounds the
number of different sums in every cell. The last subsection
shows how to prepare the channels within the construction budget.

\subsection{Choosing the keys without listing the pairs}

A shift restricts the sum itself. If a tuple of sums is linearly
independent, the pairs producing it may share endpoints without
affecting the argument. This allows us to use the full product
from Section~\ref{sec:cells}. Section~\ref{sec:report} explains why
prescribing both endpoint keys requires more care.

Set $K=\lceil4h/\delta\rceil$ and use the maps $\mathcal T$ from
Section~\ref{sec:cells}, padding the vectors with zeros to dimension
at least $K$ for these maps. After $i$ key coordinates, a cell $c$
records the group pair and the first $i$ shift coordinates. Count
each distinct source value once on its side. Let $H_j(c,T)$ count
the pairs in $c$ with $T(x+y)=e_j$, using $p=2$ for XOR. Our score is
\begin{equation}\label{eq:index-score}
           P_i=\sum_c W(c)=\sum_{c,T}\prod_{j=1}^K H_j(c,T).
\end{equation}
The product counts choices of $K$ pairs with independent sum
vectors. Computing the factors $H_j(c,T)$ lets us evaluate the
score without enumerating these choices. At step $i$ the algorithm
tries the rows of Lemma~\ref{lem:menu} with order
$K$ and accuracy parameter $m$, and keeps a row minimizing $P_i$.

\begin{lemma}[Distinct sums in every index cell]\label{lem:index-cells}
For fixed $h$ and sufficiently large $n$, this deterministic choice
of rows gives at most $S=\lceil n^{7\delta/4}\rceil$ distinct sum
vectors in every final cell. Choosing the rows takes
$\SO(|X|+|Y|+R^2U)$ time and space.
\end{lemma}

\begin{proof}
If $s(c)$ counts the distinct sum vectors, \eqref{eq:distinct}
gives $s(c)\le p^{K-1}+P_i^{1/K}$. To see why the $K$th root
will help, imagine splitting each cell into $B_i$ equal parts.
A product of $K$ counts would shrink by $B_i^K$, and we would
have $B_i$ such products to add. We prove this decrease up to
the rounding and row-selection losses, even when many pairs
have exactly the same sum.

\paragraph{How many choices stay together?}
A choice counted by $P_{i-1}$, including its map $T$, survives
in $P_i$ precisely when all $K$ pairs enter the same child cell.
Write $B_i$ for the number of children. For each sum, a prescribed
child allows at most a fraction $a_i/B_i$ of the possible responses
to the new row. The two shift calculations give
\[
   (B_i,a_i)=(2,1)\quad\text{for XOR},\qquad
   (B_i,a_i)=(B,3)\quad\text{for integers}.
\]
For a fixed child, the allowed response patterns on the $K$
independent sums occupy at most a fraction $(a_i/B_i)^K$ of all
patterns. By Lemma~\ref{lem:menu}, at most a fraction
$(1+1/m)(a_i/B_i)^K$ of the rows can send all $K$ pairs there.
Summing over the $B_i$ children and the choices counted by
$P_{i-1}$ bounds the average score. The minimizing row satisfies
\[
         P_i\le(1+1/m)B_i(a_i/B_i)^K P_{i-1}.
\]
At the start we have just the group pairs, giving
$P_0\le|\mathcal T| R^2(4n^h/R^2)^K$. Since $U=\prod_i B_i$ and
$(1+1/m)^m\le e$, iteration gives
\begin{equation}\label{eq:index-survival}
       P_m\le e|\mathcal T|R^2U
             \left(\frac{4n^h\prod_i a_i}{R^2U}\right)^K .
\end{equation}
There are three factors to keep track of after taking the
$K$th root. Put $N_{\rm cell}=R^2U$, the number of final cells. Then
\[
 P_m^{1/K}\le
 \underbrace{\frac{4n^h}{N_{\rm cell}}}_{\text{average load bound}}\,
 \underbrace{\prod_i a_i}_{\text{rounding}}\,
 \underbrace{(e|\mathcal T|N_{\rm cell})^{1/K}}_{\text{one worst cell}} .
\]
The first factor is $O(n^\delta)$. The second is at most
$3^m\le n^{\delta/4+o(1)}$ for integers and equals one for XOR.
The last is at most $n^{h/K+o(1)}\le n^{\delta/4+o(1)}$ since
$|\mathcal T|$ is polylogarithmic and $K\ge4h/\delta$. Together these give
\[
 s(c)\le p^{K-1}+n^{\,\delta+\delta/4+\delta/4+o(1)}
           \le \lceil n^{7\delta/4}\rceil=S .
\]
The spare $\delta/4$ absorbs the fixed $p^{K-1}$ and the lower
order factors for sufficiently large $n$.

\paragraph{Computing the score.}
For each left response $v$, the algorithm restricts the sources
to $Tx=v$ and $Ty=e_j-v$. It builds one histogram of key prefixes
per restricted group. Convolving the two histograms of a group pair
counts all shifts at once. Adding over $v$ gives $H_j(c,T)$ for
every cell before the algorithm forms the product.

The algorithm uses ordinary character transforms on the product
of cyclic groups, with the exact arithmetic of
Section~\ref{sec:bit-products}. At prefix length $i$ a trial costs
\[
        \SO\left(|X|+|Y|+R^2\prod_{k\le i}B_k\right).
\]
The number of trials, maps and restrictions is polylogarithmic
for fixed $h$ and field. The algorithm discards each trial table
after computing its score. Even the final prefix needs only $R^2U$
entries.
\end{proof}

Lemma~\ref{lem:index-cells} applies simultaneously to all cells.
The construction can therefore finish before we know any target.

\subsection{The cost of preparing every test}

A single channel has $R^2U$ potential answers. This is already
of order $n^{h-\delta}$, and we need two indices for each of
$Q_0^3$ channels. Since $Q_0=n^{7\delta/4+o(1)}$, the number of
indices is
\[
               2Q_0^3=n^{21\delta/4+o(1)}\le n^{6\delta}
\]
for large $n$. We need to save this factor in the cost of
preparing a channel while keeping one entry cheap to read.

\paragraph{What would suffice?}
Our $n^{6\delta}$ allowance for channels leaves a simple target
for the construction. Each channel should cost a factor
$n^{6\delta}$ less than writing its full table. For an integer
query the $R^2$ group pairs and $2^{D-1}$ carry strings already
use exponents $1/2$ and at most $1/16$. That leaves
$3/4-1/2-1/16=3/16$ for the shifts, the channels and the cost
of reading an entry together. We check these two requirements
separately.

\paragraph{The convolution theorem we use.}
We use Theorem~\ref{thm:online} as a black box here and prove it
in Section~\ref{app:online}. It applies when the group of shifts
is a product of $d$ small groups called \emph{sites}, each a binary
vector space or a pair of equal cyclic groups. Suppose every site
has order between $2$ and a fixed $q$. For fixed rational
$0<\lambda\le1/8$ with $q^{\lfloor\lambda d/3\rfloor}\le R^{1/8}$,
the theorem gives
\[
 \begin{aligned}
 \text{time and space to build one index}
       &\quad \SO\bigl(RU+R^2U\exp(-\lambda^2d/5)\bigr),\\
 \text{time to read one entry}
       &\quad \SO(E),\qquad E=2^{dH_2(2\lambda)}q^{2\lambda d}.
 \end{aligned}
\]
The inputs here are integer histograms with polylogarithmic bit
length. Increasing $\lambda$ saves more in construction but raises
the query cost. The following choice meets both budgets.

\paragraph{Choosing the integer modulus.}
We wanted many bins per coordinate to limit the rounding loss.
The convolution theorem wants small sites. The Chinese remainder
theorem lets us have both. Take $B$ to be the product of
$t=2^{18}h^2$ distinct primes in $[2^{4L_h},2^{6L_h}]$. This gives
$\log B\ge4L_ht=8h/\delta$ as promised. For fixed $h,C_0$
all moduli are constants.

To check that the interval has enough primes, let $\pi(b)$ count
the primes up to an even integer $b$. Each prime power contributes
at most one to the corresponding prime exponent in the factorial
formula for $\binom b{b/2}$. Thus each prime contributes a factor
at most $b$, and
\[
       b^{\pi(b)}\ge\binom b{b/2}
       =\prod_{i=1}^{b/2}\frac{b/2+i}{i}\ge 2^{b/2}.
\]
At $b=2^{6L_h}$ this gives $\pi(b)\ge2^{6L_h}/(12L_h)
\ge2\cdot2^{4L_h}$ since $L_h\ge5$. At most $2^{4L_h}$ primes lie
below the interval, and $t\le2^{4L_h}$.

\paragraph{The site sizes.}
For XOR, group consecutive bits into sites of $12L_h$ bits.
For integers, use the Chinese remainder theorem to split each
coordinate modulo $B$ into cyclic prime factors. Pair equal
factors in consecutive coordinates. The resulting sites have orders
between $2^{8L_h}$ and $2^{12L_h}$ in both cases. Put
$q=2^{12L_h}$ and $\lambda=1/(18h)$. Since
$VN\le\log U\le VN+O_h(1)$ and $V\ge12h/17$, the number $d$ of
sites satisfies
\[
            \frac{hN}{17L_h}\le d\le\frac{hN}{8L_h}+O_h(1).
\]
In particular, the inner dimension condition of the theorem holds.
Indeed,
\[
       \lfloor\lambda d/3\rfloor\log q
         \le N/36+O_h(1)< N/32\le\tfrac18\log R .
\]

\paragraph{Construction time and space.}
One convolution index costs
$\SO(RU+R^2U\exp(-\lambda^2d/5))$. Relative to $R^2U$, the first
term saves a factor $R\ge n^{1/4}$. The second saves more than
$n^{6.25\delta}$ because
\[
  \frac{\lambda^2d}{5\ln2}\ge
       \frac{N}{324\cdot17\cdot5hL_h\ln2}>6.25\delta N .
\]
Both savings pay for all $2Q_0^3$ indices. Scanning the sources for the
channels costs $\SO(n^{h-1+6\delta})$ in total. Including the
choice of keys gives $n^{h-\delta+o(1)}$ time and space.

\paragraph{Query time.}
One convolution entry takes $\SO(E)$ time. Since $9e<32$ and
$2\lambda=1/(9h)$, we have
$H_2(2\lambda)\le\log(9eh)/(9h)\le(L_h+1)/(9h)$. Thus
\[
 \log E=d\bigl(H_2(2\lambda)+2\lambda\log q\bigr)
 \le d\,\frac{13L_h+1}{9h}
 \le d\,\frac{22L_h}{15h},
\]
where the last step uses $L_h\ge5$.

For integers this gives $\log E\le11N/60+O_h(1)$. Each target
has at most $2^{D-1}$ carry patterns and $2^m$ shifts per pattern.
Even reading every channel, the query exponent is at most
\[
 \underbrace{\tfrac12}_{\text{group pairs}}
 +\underbrace{\tfrac1{16}}_{\text{carries}}
 +\underbrace{\delta/8}_{\text{shifts}}
 +\underbrace{6\delta}_{\text{channels}}
 +\underbrace{\tfrac{11}{60}}_{\text{one entry}}+o(1)<\tfrac34 .
\]
Indeed, the constant terms sum to $179/240$. The remaining
$1/240$ more than covers $(6+1/8)\delta$ for all $h\ge2$.

For XOR there are no carries and only one shift. Each site holds
exactly $12L_h$ bits, so $d\le hN/(12L_h)+1$ and
$\log E\le11N/90+O_h(1)$. The exponent is at most
$1/2+6\delta+11/90+o(1)<5/8$. Both inequalities use
$\delta\le1/(2^{17}\cdot10)$ and hold for each adaptive query.
This proves Theorem~\ref{lem:index} given Theorem~\ref{thm:online}.

The remaining task is to share work across the $R^2$ convolutions
for a channel. Readers interested in the consequences of the index
can continue directly to Section~\ref{sec:apps}.

\section{An index for individual convolution entries}\label{app:online}

One channel of Section~\ref{sec:index} supplies $R$ left histograms
and $R$ right histograms, each of length $U$. A query names a pair
of histograms and a shift. Tabulating every answer takes $R^2U$
writes. Storing just the histograms leaves $U$ products to compute
per query. We can save on both sides by preparing part of each
convolution and recovering a requested entry from a few nearby
values. The following result works for general arrays.

For $d\ge1$ let $G=\prod_{\ell=1}^d G_\ell$ have order $U=\prod_\ell q_\ell$,
where $q_\ell=|G_\ell|$. Each site is either a pair of cyclic groups
$(\mathbb Z/m\mathbb Z)^2$ or a binary block $(\mathbb Z/2\mathbb Z)^r$.
The orders may differ across sites. For example, a product of
$d$ binary sites of order two has $U=2^d$ entries. There are
$R^2$ pairs of arrays, and the index must be ready for any
of the $R^2 2^d$ possible requests.

\begin{theorem}[Indexing convolution entries]\label{thm:online}
Fix an integer $q$ and rational $0<\lambda\le 1/8$. Suppose $2\le q_\ell\le q$
and set $\Delta=\lambda d$, $s=\lfloor\Delta/3\rfloor$. Given $R$ arrays
$a_i$ and $R$ arrays $b_j$ on $G$, assume $q^s\le R^{1/8}$.
There is a deterministic index with construction time and space
\[
  \SO\bigl(RU+R^2 U\exp(-\lambda^2d/5)\bigr).
\]
For any $i,j,x$, including adaptively chosen queries, it returns
$\sum_{y\in G}a_i(y)b_j(x-y)$ in worst-case time
\[
  \SO(E),\qquad E=2^{dH_2(2\lambda)}q^{2\lambda d}.
\]
Here $H_2$ denotes binary entropy. The bounds include bit costs
for inputs in a fixed number field with numerators and a common
denominator of polynomial bit length in $d+\log(2R)$. The tilde
hides polynomial factors in that parameter.
\end{theorem}

\paragraph{Where can we share work?}
After one character transform per input array, each entry of a
transformed convolution costs just one multiplication. The
difficulty lies in undoing the transform. A single inverse row
uses all $U$ products. We split the inverse transform into a
sparse part and two corrections. The query evaluates the sparse
part directly. The construction prepares the corrections for many
array pairs together.

\paragraph{A useful normalization.}
For each site take the matrix
\[
 F_\ell[x,y]=
 \begin{cases}
  2^{-r/2}(-1)^{x\cdot y}&\text{on a binary block},\\
  m^{-1}\zeta^{x_1y_2-x_2y_1}&\text{on a cyclic pair},
 \end{cases}
 \qquad \zeta=\exp(2\pi\mathrm i/m).
\]
Each row before normalization is a character. Both matrices are
Hermitian. In the square, the $(x,z)$ entry is the average over
$y$ of the character for $x-z$. This is one if $x=z$ and zero
otherwise, by a geometric sum. Hence $F_\ell^2=I$.
The matrix $F=\bigotimes_\ell F_\ell$ has as its entries the
products of the local entries over all sites. With $\widehat a=\sqrt U\,Fa$,
the product rule for characters gives
\[
 c_{ij}(v)=\widehat a_i(v)\widehat b_j(v),\qquad
                (a_i*b_j)(x)=U^{-1/2}(Fc_{ij})(x).
\]
The index computes the $2R$ forward transforms one site at a
time in $O(dqRU)$ operations and stores the two factors of each
$c_{ij}$ separately.

\subsection{Two costs of a low-rank correction}

Suppose we can write the inverse transform, up to normalization, as
\[
                 F=S+A_{\mathcal E}D
\]
where each row of $S$ has at most $E$ nonzeros and $D$ has one row
for each word in a small set $\mathcal E$. Here $A_{\mathcal E}$
denotes the columns of a basis matrix indexed by $\mathcal E$.
This decomposition exhibits \emph{matrix non-rigidity}. Subtracting
$S$ reduces the rank of $F$ to at most the number of rows of $D$.
Alman and Williams~\cite{awrigidity} proved non-rigidity for
Walsh--Hadamard matrices and Dvir and Liu~\cite{dvirliu} for
generalized Walsh--Hadamard matrices. Alman and then
Kivva~\cite{almanrigidity,almankivva} gave bounds for general
Kronecker products, including factors of different sizes in
Kivva's result.

The sparse part is useful immediately if we can generate a row quickly.
For the other part we face two costs. Even one row of $D$ could
require all $U$ entries of $c_{ij}$. And even after storing $Dc_{ij}$,
a single row of $A_{\mathcal E}$ could ask for every stored value.

\paragraph{Two precedents for short queries.}
Alman and Vassilevska Williams~\cite[Section~4]{avw} store partial
sums called boxes to answer entry queries for a thin matrix product.
To see what their approach would require here, consider a partition
of the sites into two sets. Write $x=x_1+x_2$ with each part
supported on its own set. Then
\[
  (a_i*b_j)(x)=\sum_{y\in G}a_i(x_1+y)b_j(x_2-y).
\]
Since each site has order at most the fixed constant $q$, we
can take a prefix whose order first reaches $\sqrt U$. The two
outer dimensions are then $\Theta_q(R\sqrt U)$,
but the inner dimension is $U$. In Section~\ref{sec:index} we have
$U>R^2$ for large $n$, so this direct reduction misses their thin
regime.

Uzna\'nski~\cite[Lemma~3.1 and Section~3.2]{uz} stores exceptional
intermediate values of a product decoder, stops the backward
expansion of a query at those values and uses matrix multiplication
to batch linear forms. Here we need explicit bounds for both costs
when the vector is the product of two separately stored arrays.

\paragraph{Construction.}
In a suitable basis $F$ only changes signs. A low-degree polynomial
reproduces these signs on words of typical weight. The exceptional
words $\mathcal E$ lie in two tails. Here is the construction in
the order the algorithm performs it.
\begin{enumerate}
\item Choose local sign bases and a short list of translations
      (Lemma~\ref{lem:shift-tail}). For each translation, shift
      all left arrays and take the forward transforms.
\item Keep the sparse part $S=g(W)$ implicit
      (Section~\ref{sec:direct-tail}). For each translation,
      compute each tail across all array pairs by fixing a few
      sites at a time (Lemma~\ref{lem:batch-tail}).
\item For each translated pair, store the weighted sums on one
      boundary layer per tail (Lemma~\ref{lem:read-tail}).
\end{enumerate}

\paragraph{Query $(i,j,x)$.}
Choose a translation that moves $x$ to the prescribed weight.
In the translated index, generate the sparse row, read the nearby
products and add the two boundary sums. Divide the result by
$\sqrt U$.

\subsection{A sparse row from the middle weights}
\label{sec:direct-tail}

A local matrix $F_\ell$ has two sign spaces. Indeed, a vector $v$
is the sum of $(v+F_\ell v)/2$ and $(v-F_\ell v)/2$, which $F_\ell$
fixes and negates, respectively. Both spaces are nonzero since
$F_\ell$ has nonzero off-diagonal entries. Choose a basis of each.
Let $A_\ell$ have these basis vectors as columns, put $B_\ell=A_\ell^{-1}$
and let $A,B$ be the corresponding products over all sites.

A column of $A$ is specified by a word, one basis vector per site.
Its \emph{weight} $w$ counts the negative choices. On that column
$F$ acts by $(-1)^w$. How can we find the weight without explicitly
changing basis? The operator
\[
            W=\sum_{\ell=1}^d (I-F_\ell)/2
\]
counts it. Each summand acts on its own site, leaving all others
alone. It gives zero on a positive choice and the identity on a
negative one. Thus $W$ has eigenvalue $w$ on our column.

\paragraph{A polynomial for the middle.}
At each site the fraction of negative letters is the dimension of
its negative space divided by the site size. Their sum $\mu$ is
the mean weight of a uniform basis word. Consider the integer
weights $0\le w\le d$ with $|w-\mu|<\Delta$. If they run
from $a$ to $b$, put
\[
 g(w)=(-1)^a\sum_{j=0}^{b-a}(-2)^j\binom{w-a}{j}.
\]
Here $\binom{z}{j}=z(z-1)\cdots(z-j+1)/j!$ for any $z$. On the
interval the sum is $(-1)^a(1-2)^{w-a}=(-1)^w$. For example, on
$3,4,5$ it gives $-1,+1,-1$ using just a quadratic. If the interval
is empty use $g=0$. Alman and Williams~\cite[Section~3]{awrigidity}
interpolate parity on inner products to obtain low rank. Here we
interpolate on sign weights to obtain sparsity.

\paragraph{Degree bounds distance.}
One application of $W$ can change at most one letter in the original coordinates. To compute
one row of $g(W)$, start with the unit row at $x$ and apply the
polynomial by Horner's rule. After $j$ steps every nonzero entry
is within $j$ changes of $x$. Keep just this list, merging equal
words after each step. Each entry has at most $1+dq$ successors.
Since $\deg g\le 2\Delta$, the number of locations ever needed is at most
\begin{equation}\label{eq:read-ball}
     \sum_{j\le 2\Delta}\binom dj q^j
            \le 2^{dH_2(2\lambda)}q^{2\lambda d}=E .
\end{equation}
For the inequality, under independent inclusion with probability
$2\lambda$, each subset of size at most $2\lambda d$ has probability
at least $2^{-dH_2(2\lambda)}$. These probabilities sum to at most
one. The query reads the products $c_{ij}(v)$ at the listed
locations and takes the dot product.

\paragraph{What remains?}
Write $c=c_{ij}$. In the chosen basis, $F$ multiplies a word by
$(-1)^w$ and $g(W)$ multiplies it by $g(w)$. Subtracting these
multipliers gives the exact decomposition
\[
      Fc=g(W)c+Az,\qquad z(v)=\big((-1)^{w(v)}-g(w(v))\big)(Bc)(v).
\]
Only the words in $\mathcal E=\{v:|w(v)-\mu|\ge\Delta\}$
can contribute to $z$. Thus $A_{\mathcal E}$ suffices for the
correction, and the displayed formula for $z$ restricted to
$\mathcal E$ gives the map $D$.

For the lower tail call a positive choice cheap and a negative
choice expensive. In the upper tail the roles reverse. In both
cases a word belongs to the tail if it has at most
$k=\lfloor\nu-\Delta\rfloor$ expensive sites, where $\nu=\mu$ or
$d-\mu$ is the mean number of expensive sites. The multiplier in
$z$ always uses the original $w$. A tail with $k<0$ is empty.

\subsection{Computing both tails in batches}

Fix a nonempty tail. Call a word \emph{low} if it has at most $k$
expensive letters. At site $\ell$ let $r_\ell$ be the fraction of
cheap letters. Put $C=\sum_\ell r_\ell=d-\nu$. A low word has at
least $C+\Delta$ cheap sites. We exploit this surplus.

\begin{lemma}[Batches for a tail]\label{lem:batch-tail}
There are $\SO(U\exp(-\lambda^2d/5))$ low words. Computing $z$ on them
for all pairs takes $\SO(R^2U\exp(-\lambda^2d/5))$ time and space.
\end{lemma}

\begin{proof}
A batch requires cheap letters on a set $I$ of
$b_0=\lfloor 3s/4\rfloor$ sites. This leaves a fraction
$r(I)=\prod_{\ell\in I}r_\ell$ of the outputs of $Bc$.
Fix cheap letters $y_I$ and the input letters $v_{\bar I}$ off $I$.
To sum over $v_I$ for all pairs, multiply
\[
 X_{i,v_I}=\widehat a_i(v)\prod_{\ell\in I}B_\ell[y_\ell,v_\ell],
       \qquad Y_{v_I,j}=\widehat b_j(v).
\]
The middle dimension is at most $q^{b_0}\le R^{3/32}\le R^{1/10}$.
There are $q_\ell r_\ell$ choices per site in $I$ and $q_\ell$
per site outside it. The resulting $Ur(I)$ products cost
$\SO(R^2Ur(I))$ by Section~\ref{sec:bit-products}. Applying the
remaining $B_\ell$ one site at a time fits the same bound.

\paragraph{Which batches suffice?}
We cannot multiply over every choice of $I$ and retain the
saving. We need a collection of batches whose total cost is small.
Every $k$-set of expensive sites must avoid some $I$ in the collection.
This covers smaller sets too, since a $k$-set containing a smaller
set avoids $I$ only if the smaller set also avoids it.

Suppose $m$ of the $k$-sets remain uncovered when a new batch
starts. After $j$ sites have been chosen, let $M$ count the sets
still avoiding them and $M_\ell$ those also avoiding unused site
$\ell$. Each retained set avoids $d-k-j$ unused sites. Thus
\[
 \sum_{\ell\ \mathrm{unused}}M_\ell=(d-k-j)M
       \ge (C+\Delta-j)M,\qquad
 \sum_{\ell\ \mathrm{unused}}r_\ell\le C .
\]
The algorithm chooses an unused $\ell$ maximizing $M_\ell/r_\ell$.
By averaging, this retains at least a fraction
$r_\ell(C+\Delta-j)/C$ of the sets while multiplying the batch
cost by $r_\ell$. If the batch covers $m'$ new sets, then
\[
 r(I)\le\frac{m'}m\prod_{j=0}^{b_0-1}\frac C{C+\Delta-j}
 \le\frac{m'}m\exp\left(-\frac{b_0\Delta-b_0(b_0-1)/2}{d}\right).
\]
Indeed $C+\Delta\le d$, so each factor is at most $1-(\Delta-j)/d$.
Since $\Delta/4-2\le b_0\le\Delta/4$, the numerator is at least
$7b_0\Delta/8\ge7\Delta^2/32-2\Delta$. Here $7/32>1/5$ and
$2\Delta/d\le1/4$.

The algorithm removes the $m'$ sets and repeats. Since
$m'/m\le\sum_{i=m-m'+1}^m1/i$, these fractions sum to $O(d+1)$.
Thus the batches cover all low words and
\begin{equation}\label{eq:batch-total}
       \sum_I Ur(I)=\SO\big(U\exp(-\lambda^2d/5)\big).
\end{equation}
Scanning all $k$-sets per batch fits this time budget after
multiplying by $R^2$, since $2^d\le U$ and $r(I)\ge R^{-3/32}$.
The sum in~\eqref{eq:batch-total} also bounds the number of low
words, since each appears in at least one batch. For each array
pair the algorithm sorts by word, keeps one entry per low word
and applies its correction factor.
\end{proof}

\subsection{Moving a query to a prescribed weight}

Even with $z$ in hand, a row of $A$ may read the whole tail.
Suppose we could store the contributions at weight $k$ and finish
the computation when a query arrives. A query close to weight $k$
would have little left to do. A query at the other end of the
weight range might still need the entire table.

We can move the query. Translating the left input translates the
output by the same amount. We prepare a short list of translations
so that every query can move near the middle of the weight range.
This puts it close to the boundary of both tails. It is important
that the shifts work for all queries at once. Otherwise we might
have to prepare a new convolution after learning the query.

\begin{lemma}[A common query weight]\label{lem:shift-tail}
We can label the rows of each $A_\ell$ by signs so that the
two diagonal sign blocks are identities after local basis changes.
There is a fixed list of at most $1+\sum_\ell(q_\ell-1)$ shifts
such that for every $x$, some shift $\xi$ on the list gives $x+\xi$
exactly $\lfloor\mu\rfloor$ negative signs.
\end{lemma}

\begin{proof}
Choose rows $J_+$ on which the positive basis columns give an
invertible square matrix. The complementary rows $J_-$ work for
the negative columns. Indeed the sign spaces of a Hermitian
matrix are orthogonal. A negative vector vanishing on $J_-$ is
supported on $J_+$ and is orthogonal to every choice of values
there. It must vanish.

Give each row its indicated sign. The mean weight of a uniform row
is now $\mu$, as for columns. Normalize each sign basis by inverting
its restriction to the rows of its own sign. Use this basis throughout,
including in Lemma~\ref{lem:batch-tail}.

\paragraph{A path of translations.}
On one-bit sites, flipping the bits in order takes weight $w$ to
$d-w$, passing through $\lfloor d/2\rfloor$. For general sites
number the elements of $G_\ell$ from zero to $q_\ell-1$.
For $0\le v<1$ let $\xi_\ell$ be element number
$\lfloor q_\ell v\rfloor$. For uniform $v$, each local shift is
uniform, so the average weight of $x+\xi$ is $\mu$ for every fixed
$x$. This expectation uses only the marginal distributions at
the sites.

Visit the breakpoints $j/q_\ell$ in order, changing tied sites
one at a time. Save the initial shift and the shift after each
change. For sizes two and four, one list is
\[
 (0,0)\to(0,1)\to\underbrace{(1,1)}_{\text{extra step}}
       \to(1,2)\to(1,3).
\]
For each $x$, some shift in the average gives $x+\xi$ weight at
most $\mu$ and some shift gives it weight at least $\mu$. The
list contains both shifts. Consecutive weights differ by at most
one, so the sequence passes through $\lfloor\mu\rfloor$.
\end{proof}

\paragraph{One translation per query.}
Each listed $\xi$ gives a translated index with
$a_i^\xi(y)=a_i(y-\xi)$.
A query scans the list and uses the same shift for the direct
part and both tails, since
\[
              (a_i^\xi*b_j)(x+\xi)=(a_i*b_j)(x).
\]
The two expensive-letter counts are $t=\lfloor\mu\rfloor$ and
$t=d-\lfloor\mu\rfloor$. For either tail $|t-\nu|<1$.
Since $k=\lfloor\nu-\Delta\rfloor$, we have $k\le t$ and
$t-k<\Delta+2$.

\subsection{Reading a tail by counting paths}

Fix a translation and a nonempty tail. Weight counts expensive letters.
Write $M_k$ for the number of words of weight at most $k$.

\begin{lemma}[Store just the boundary]\label{lem:read-tail}
Given $z$ supported on these words and the fixed query weight $t$
from Lemma~\ref{lem:shift-tail}, we can prepare a table in
$\SO(M_k)$ time and space that returns $(Az)(x)$ for any $x$ of
weight $t$ in $\SO(E)$ time.
\end{lemma}

\begin{proof}
Order cheap letters first. By the chosen normalization,
\[
 A_\ell=
 \begin{pmatrix}I&Q_\ell\\ P_\ell&I\end{pmatrix}
 =
 \underbrace{\begin{pmatrix}I&0\\ P_\ell&I\end{pmatrix}}_{L_\ell}
 \underbrace{\begin{pmatrix}I&Q_\ell\\0&I-P_\ell Q_\ell\end{pmatrix}}_{T_\ell}.
\]
Put $L=\bigotimes_\ell L_\ell$ and $T=\bigotimes_\ell T_\ell$.
In $Az=L(Tz)$ the first pass $T$ can only decrease weight.
Compute $v=Tz$ one site at a time. The second pass $L$ can only
increase weight. How can we stop at weight $k$ and still read
the answer at weight $t$?

\paragraph{Count the intermediate words.}
Suppose a contribution starts at weight $r=1$ and ends at $t=5$.
Four letters must change. Stopping at $k=3$ counts it six times,
once for each choice of two letters to change first. Dividing by
six \emph{before} the pass compensates exactly.

In general, if $b$ has weight $r\le k$ and $x$ has weight $t$, then
\begin{equation}\label{eq:paths}
 \sum_{\operatorname{wt}(y)=k} L[x,y]L[y,b]
       =\binom{t-r}{k-r}L[x,b].
\end{equation}
Each changed site makes one cheap-to-expensive change. In either
step the factor is the same entry of $P_\ell$. Unchanged sites
have factor one. Every choice of $k-r$ of the $t-r$ changes in
the first step determines one intermediate word of weight $k$.
If a transition is impossible both sides vanish. The algorithm
uses only the binomial coefficient in~\eqref{eq:paths}, so it never
has to enumerate the paths.

\paragraph{Store and read.}
Divide each $v(b)$ by $\binom{t-r}{k-r}$, apply $L$ and store just
the weight-$k$ entries $g_k(y)$. Discard heavier words as soon as
they arise since they cannot return. This is the trimming argument
of Bj\"orklund et al.~\cite[Lemma~3]{trim} with local coefficients.
Each pass uses sorted lists of at most $M_k$ words, each producing
at most $q$ successors per site before merging. By~\eqref{eq:paths},
\[
 \sum_{\operatorname{wt}(y)=k} L[x,y]g_k(y)
      =\sum_b L[x,b]v(b)=(Az)(x).
\]
Generate the possible $y$ by changing $t-k$ expensive letters
of $x$ to cheap ones. Since $t-k<\Delta+2$, allowing two extra
changes beyond~\eqref{eq:read-ball} gives at most $(1+dq)^2 E$
candidates.
\end{proof}

\subsection{Exact arithmetic and total cost}\label{sec:bit-products}

\paragraph{The matrix product as a black box.}
We use the following result in exactly its integer form.

\begin{quote}
For all sufficiently large $R$, the product over the integers of
two binary matrices of dimensions $R\times R^{1/10}$ and
$R^{1/10}\times R$ can be computed in $R^2\operatorname{poly}(\log R)$
time \cite[Corollary~C.2]{williamsacc}.
\end{quote}

The inner dimension in our batches is at most
$(q^s)^{3/4}\le R^{3/32}$. Pad with zeros, and use ordinary multiplication
for bounded $R$. The choice to fix only three quarters of the allowed
sites is what lets us use the stated corollary directly. It still
gave a saving of $7/32$ in the coefficient of $\lambda^2d$ before
rounding, where we needed only $1/5$.

\paragraph{From binary to exact entries.}
For nonnegative integer matrices write $X=\sum_a2^aX_a$ and
$Y=\sum_b2^bY_b$ with binary $X_a,Y_b$. Then
\[
                       XY=\sum_{a,b}2^{a+b}X_aY_b.
\]
Separate signs to handle negative integers. For entries in a number
field, clear a common denominator and use coordinates in a rational
basis. Multiply the integer coordinate matrices in pairs, combine
them using the multiplication table of the basis, and restore the
denominators. This takes polynomial overhead in the field degree and
the bit lengths of the coordinates and multiplication table.

For fixed $q$ we adjoin only a fixed set of roots of unity and square
roots. All local bases and matrices come from a finite list. The
coefficients of $g$ have a common denominator dividing $d!$, and
their numerators have $O(d\log(2d))$ bits by the product formula for
the binomial coefficients. The divisors in~\eqref{eq:paths} have
$O(d+1)$ bits and there are at most $d+1$ of them per tail. Their
product is an affordable common denominator.

Clear denominators for a whole pass at a time. Along any contribution
there are polynomially many local factors and at most one product
of two input-dependent entries. The matrix dot products have at
most $R$ terms. Each final query sum uses at most $U$ entries.
Add just the terms visited, in a balanced tree. For $t\ge1$ terms
this takes $t-1$ additions and at most $\lceil\log t\rceil$ extra
bits. All other steps have polynomial fan-in. Since $\log U\le d\log q$,
all bit lengths remain polynomial in $d+\log(2R)$.

\paragraph{Putting the costs together.}
Lemma~\ref{lem:shift-tail} gives $O(dq)$ shifts. For each one the
forward transforms cost $\SO(RU)$. Lemma~\ref{lem:batch-tail}
computes both tails in $\SO(R^2U\exp(-\lambda^2d/5))$ time and space.
The bound on the number of low words pays for applying
Lemma~\ref{lem:read-tail} to all $R^2$ pairs within this same budget.
A query chooses one shift, evaluates the direct row and adds both
corrections before dividing by $\sqrt U$. By~\eqref{eq:read-ball}
and Lemma~\ref{lem:read-tail} this takes $\SO(E)$ worst-case time,
completing the proof of Theorem~\ref{thm:online}. This supplies
the last ingredient of Theorem~\ref{lem:index}. We can now
use the index to answer queries on intervals or on new lists.

\section{Interval queries and future batches}\label{sec:apps}

The index of Theorem~\ref{lem:index} accepts a single target.
By encoding two blocks of positions in the target we can answer
interval queries and select individual pairs.
A different choice of target lets us count solutions when some
of the lists arrive after preprocessing.

\subsection{Encoding two position intervals in a target}

We prove Theorem~\ref{thm:range} using only whole-list lookups
from Theorem~\ref{lem:index}. The distinction between a level
and a block explains how many indices we need. For eight positions,
a query on $[2,6]$ breaks up as
\[
            [2,2]\ \cup\ [3,4]\ \cup\ [5,6].
\]
The last two blocks have the same length. We want to use the same
index for both and change only the target.

\paragraph{Putting a block number in the query.}
Suppose each list has length at most $M$. For $M=1$ one comparison
suffices. Partition each list into consecutive blocks numbered
from zero, ignoring empty blocks at the end. For positions $a,b$ write $i_a,j_b$ for the corresponding
block numbers, both below $M$. Tag each position before merging
equal values, since equal values may lie in different blocks.
We want a single lookup to enforce $x_a+y_b=z$, $i_a=i$ and $j_b=j$.

For XOR, pad the source words with leading zeros to a common width.
Reject a target $z$ with a nonzero bit beyond that width and
otherwise write it at that width. Append two fields of
$\lceil\log M\rceil$ bits each. Write $(i_a,0)$ on the left,
$(0,j_b)$ on the right and $(i,j)$ on the target. XOR compares
the two block numbers separately.

For integers we use three places, one for the sum and one for
each block number. Let $A$ be the maximum of one and the absolute source values.
Reject $|z|>2A$. A difference between $x_a+y_b$ and $z$ has
magnitude at most $4A$, so choose $C=4A+1$ and set
\[
\begin{array}{rcrcrcr}
 x'_a &=& x_a &+& C i_a & & \\
 y'_b &=& y_b & &       &+& CM j_b\\
 \midrule
 z'   &=& z   &+& C i   &+& CM j .
\end{array}
\]
If the tagged equality holds, reduce it modulo $C$. The difference
$x_a+y_b-z$ is a multiple of $C$ of magnitude less than $C$, hence
zero. Cancel the equal sums and divide by $C$. What remains is
$i_a+M j_b=i+M j$. Reducing modulo $M$ gives $i_a=i$, and then
$j_b=j$. Conversely the three required equalities imply the tagged
one by addition. This works even when the original sum is negative.

For example, at the level of two-position blocks in $[1,8]$,
$[3,4]$ has block number $1$ and $[5,6]$ has block number $2$.
With the right block fixed, passing from the first left block
to the second just adds $C$ to the tagged target.

In both constructions the values still have $O(\log M)$ bits and
the weights are unchanged. Thus the tagged target $z'$ gives
\begin{equation}\label{eq:tagged-range}
      f_{\rm tagged}(z')=
      \sum_{\substack{x_a+y_b=z\\i_a=i,\;j_b=j}}\omega_a \omega'_b .
\end{equation}

\paragraph{From blocks to intervals.}
Pad the position ranges to the next power of two with empty
positions. A level of the binary interval tree partitions the
positions into blocks of equal length. Build one tagged index on
the full lists for each pair of levels, $O(\log^2 M)$ indices in
all. The levels select the index. The block numbers select the
target within that index.

For each query interval take the maximal dyadic blocks it contains.
They partition the interval because every singleton it contains
can be enlarged to a maximal block and intersecting dyadic blocks
are nested. At each level there are at most two such blocks.
Indeed, except at the root, the parent of a maximal block crosses
an interval boundary, and at most one child of that parent lies
inside. There are only two boundaries.

The products of the chosen blocks partition the query rectangle.
Sum~\eqref{eq:tagged-range} once for each product. This costs
$O(\log^2 M)$ lookups, with every matching pair of positions
counted once.

\paragraph{The cost of the level pairs.}
For every index take $h=\lceil2/\tau\rceil$ and
$n=\lceil M^{2/h}\rceil$. Then $M^2\le n^h$ and $M\le n^{h-1}$
since $h\ge2$. For fixed $\tau$, the bit bounds transfer from $M$
to $n$, and $n^h=O_h(M^2)$. The total construction time and space
are bounded by
\[
 O(\log^2 M)\,n^{h-\delta+o(1)}
      =M^{2-2\delta/h+o(1)}
      =M^{2-\Omega(\tau^2/\log(2/\tau))}.
\]
A rectangle query takes $\SO(n^{3/4})=\SO(M^{3/(2h)})$ time.
Since $3/(2h)\le3\tau/4$, a factor of $M^{\tau/4}$ remains
to cover all logarithmic factors, including the searches below.

\paragraph{Selecting and listing pairs.}
For unit weights, count all matches in the rectangle and reject
a rank outside the range from one to this count. To select a valid
rank, binary search for the first left prefix within the interval
whose count reaches the rank. Its last position is the desired row.
Subtract the count in the earlier rows and binary search within
the chosen row on the right interval for this residual rank.
Unit weights make both prefix counts monotone. The two searches
make $O(\log M)$ rectangle queries, hence $O(\log^3 M)$ whole-list
lookups altogether. This proves the lexicographic selection bound. Selecting successive ranks gives
$O(M^\tau)$ delay, including the first answer and termination,
even when the rectangle contains no matches.

\subsection{Odd numbers of lists}

Fix the first $h$ lists in Corollary~\ref{thm:batch}.
For an integer target $z$, group the solutions by their last
$h-1$ positions. For each such tuple $\mathbf j$, let
$b(\mathbf j)$ be the sum of its selected values and $w(\mathbf j)$
the product of their weights. If $f(t)$ counts the weighted choices in the
first $h$ lists summing to $t$, the answer is
\[
       \sum_{\mathbf j} w(\mathbf j)\,f\bigl(z-b(\mathbf j)\bigr).
\]
Each solution occurs in exactly one summand. Repeated values in
the new lists can yield the same query several times, once for
each choice of positions. The identity still holds for negative
weights because the two parts of a tuple contribute by multiplication.

\paragraph{Which two lists do we index?}
To realize $f$ by a pair index, split the first $h$ lists into
groups of sizes $\lfloor h/2\rfloor$ and $\lceil h/2\rceil$.
In each group record one partial sum per tuple of positions,
weighted by the product of its weights. A pair of records specifies
all $h$ positions. The two lengths multiply to at most $n^h$,
and the longer is at most $n^{\lceil h/2\rceil}\le n^{h-1}$.
Thus Theorem~\ref{lem:index} applies. Forming the records in
$\SO(n^{\lceil h/2\rceil})$ time fits the construction bound.

For XOR, subtraction is XOR itself. Each solution has just one
such final tuple. There are at most $n^{h-1}$ queries, so the batch
costs
\[
 \begin{aligned}
    \SO(n^{h-1}n^{3/4})&=\SO(n^{h-1/4}) &&\text{for integers},\\
    \SO(n^{h-1}n^{5/8})&=\SO(n^{h-3/8}) &&\text{for XOR}.
 \end{aligned}
\]
Since $\delta<1/4$, the construction bound also covers the time
for a single complete instance. Taking $k=2h-1$, setting the
target to zero and testing the unit-weight answer for positivity
gives the decision bound in Corollary~\ref{thm:batch}.

\subsection{A sharper bound for subsequent 7-XOR batches}\label{sec:seven-batch}

For $h=4$ the preceding argument gives $\SO(n^{3.625})$ time per
batch. The estimate of $\log E$ in Section~\ref{sec:index} used
$V\le h$. Keeping $V=7/2-\delta$ and evaluating the entropy bound
at $h=4$ gives a faster guarantee for the same index.

\begin{corollary}[7-XOR with four fixed lists]\label{cor:seven-batch}
Given four lists of at most $n$ binary words of $O(\log n)$ bits each,
we can build a deterministic index in time and space
$n^{4-\delta+o(1)}$, where $\delta=1/3{,}145{,}728$.
For any three further such lists and any target, the index returns
the exact weighted count of seven-tuples with that XOR in
$O(n^{3.607})$ worst-case time per batch. Weights may be signed
and batches may be chosen adaptively.
\end{corollary}

\begin{proof}
Form $X$ from the pairwise XORs of the first two lists and $Y$
from those of the next two. Keep the product of the two weights at
each position. This takes $\SO(n^2)$ time. Both lengths are at most
$n^2$, so their product is at most $n^4$ and neither exceeds $n^3$.
We can use the index of Section~\ref{sec:index} with $h=4$.
Then $L_4=6$ and $\delta=1/(2^{17}\cdot4\cdot6)$, giving the
stated construction bound.

Each site holds $72$ bits. With $N=\log n$ we have
\[
  d=\left\lceil\frac{(7/2-\delta)N}{72}\right\rceil
     \le\frac{7N}{144}+1,\qquad
  q=2^{72},\qquad \lambda=\frac1{72}.
\]
One convolution entry takes $\SO(E)$ time by
Theorem~\ref{thm:online}, including the choice of translation.
Since $2\lambda=1/36$,
\[
  \log E=d\bigl(H_2(1/36)+2\bigr),\qquad
  H_2(1/36)\le\frac{\log(36e)}{36}<\frac7{36}.
\]
Here $H_2(x)\le x\log(e/x)$ and $36e<2^7$.

One target gives one shift. For each of the $R^2=O(n^{1/2})$
group pairs, reading both counts for all channels requires at
most $2Q_0^3=n^{21\delta/4+o(1)}\le n^{6\delta}$ entries for large
$n$. Thus a lookup takes $\SO(R^2 n^{6\delta} E)$ time, at most
$n^{\alpha+o(1)}$ for
\[
  \alpha=\tfrac12+6\delta+
       \frac7{144}\left(2+\frac7{36}\right)<0.606677<0.607 .
\]
Let $r_i,s_j,t_k$ be the words in the new lists, with weights
$a_i,b_j,c_k$. For target $z$ return
\[
           \sum_{i,j,k} a_i b_j c_k\,
                f(z\oplus r_i\oplus s_j\oplus t_k).
\]
Even when several triples give the same lookup key, each solution
determines just one triple of positions. The $n^3$ possible lookups
and all weight arithmetic take $n^{3+\alpha+o(1)}$ time. The strict
gap to $3.607$ absorbs the logarithmic factors.
\end{proof}

Including construction, the first instance still costs
$n^{4-\delta+o(1)}$ time. The batch bound applies each time we
reuse the four stored lists.

\subsection{Reporting a future batch}

To find witnesses we can keep a separate count for each left group.
If the left list has at most $n$ positions, a positive group leaves
only $O(n^{3/4})$ distinct left values to try, even if the right
list has $n^{h-1}$ positions.

\begin{corollary}\label{cor:future}
For $|X|\le n$ and $|Y|\le n^{h-1}$, the construction budget of
Theorem~\ref{lem:index} also permits reporting for any later list
$Z$ of polynomial length in total time
\[
       \SO\big(|Z|+|Z_{\rm distinct}|n^{3/4}+T_v n^{3/4}+T\big).
\]
Here $T_v$ counts the distinct matching triples of values and $T$
counts the matching triples of positions for the batch.
\end{corollary}

\begin{proof}
Keep the original position lists and a dictionary for $Y$.
Group equal targets in $Z$ and run a unit-count query per distinct
target. The query already reads all the counts needed to keep a
separate total for each left group. Scan each positive group, looking
up $z-x$ in the full right dictionary for each left value $x$.

A group contains at most $\lceil n/R\rceil$ distinct values.
Each scan has at least one matching value triple for that target
and group. A triple determines both the target and the left group,
so there are at most $T_v$ scans. Every matching value triple lies
in a positive group and is found once. For each triple the algorithm
outputs the Cartesian product of its three position lists. Grouping,
queries, scans and expansion give the four terms in the bound.
\end{proof}

Here a pair has a unique group pair and shift. This is why the
group totals add directly. In the offline reporter of
Section~\ref{sec:report} a pair may have several representations.
We will use positive counts to locate matches and remove duplicates
after the search.

\section{Counting by listing projection errors}\label{sec:projection}

Many triples may satisfy the original equation. Count on shorter
vectors where all genuine triples still match. Then use the reporter
only on lists in which \emph{every} match is a mistake.

\subsection{From supplied targets to a short projection}\label{sec:project-rows}

Use $h=2$ for three lists and $h=3$ for five in Theorem~\ref{thm:count}.
For integers we also allow any fixed $h\ge2$. Partition $2h-1$ lists
into groups of sizes $1,h-1,h-1$. Record each partial sum with the
product of its weights. For a prescribed total $t$, replace each
sum $b$ in the last group by $t-b$. This takes $\SO(n^{h-1})$ time
and gives lists $X,Y,Z$ of lengths at most $n,n^{h-1},n^{h-1}$.
If the three lists are supplied, skip this step. We seek a separate
answer for each position of $Z$.

For XOR set $p=2$ and $\nu=0$. Each target $z$ gives just one
candidate sum vector $u=z$. For integer addition choose a small
rational $\nu>0$. In Section~\ref{sec:carries} choose the radix
so that each target gives at most $n^\nu$ candidate vectors $u$,
one per admissible carry pattern. Take $p>2F$ large enough for
the reporting profile.

In either case the lengths of the three vector lists are at most
$n,n^{h-1},n^{h-1+\nu}$ in $\Fp^D$, with $D=O(\log n)$.
Each candidate retains the position of its original target.
A true pair satisfies $x+y=u$ for exactly one of the candidates
for that position. It may pass the projection for several of them,
so we must correct the answer separately for each candidate.

\paragraph{Why correct each candidate separately?}
Return to the integer example of Section~\ref{sec:carries}.
Project $(s,t)$ to $s+10t$ over a prime field with $p>20$.
Both candidates $(5,1)$ and $(15,0)$ project to $15$. The pair
$10+5$ therefore passes twice. Its contribution of $-2$ is correct
for $(5,1)$ and an error for $(15,0)$. Removing the latter
contribution \emph{adds} two. The two copies of $8+7$ have the
reverse roles.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Candidate & Projected weight & Weight of errors & Difference\\
\midrule
$(5,1)$  & $0$ & $3-1=2$ & $-2$\\
$(15,0)$ & $0$ & $-2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
The projected totals happen to give the correct grand total of
zero. If the first left weight were $4$ instead of $3$, each
projected total would be $1$. Adding them would give $2$ for a
true answer of $1$. We use ordinary multiplicities when choosing
a projection.
Only the final convolution and the correction use signed weights.

\paragraph{How do we count all matches on short words?}
A table indexed by $\Fp^D$ could be much larger than the input.
On a projection to $d$ coordinates, we can fill all $p^d$ entries
in $\SO(p^d)$ time for fixed $p$. Appendix~\ref{app:routines}
gives the full convolution routines. The binary routine groups
pairs of marked subsets by their total size. A bit present on
both sides can be marked on the left, on the right or on both.
The weights $1+1-2=0$ cancel that bit. The order of summation
matters for the implementation. If $F_i(U)$ counts marks of size
$i$ in $X\cap U$ with input weight $a(X)$, then
\[
 \sum_i(-2)^i F_i(U)
   =\sum_X a(X)(1-2)^{|X\cap U|}=\widehat a(U).
\]
Thus combining ranks first gives exactly the Walsh coefficients.
We keep ranks separate and first recover the union of the marks
(Appendix~\ref{sec:walsh}). For odd primes the algorithm counts
residues of dot products and uses character orthogonality.

\paragraph{How short should the projection be?}

Choose $0<\zeta<1$ and put $d=\lceil(h-\zeta)\log_p n\rceil$.
If $D\le d$, use a full convolution with the signed source weights
and add the answers over the candidates for each target. Otherwise choose
$d$ common linear measurements, one row at a time. Write $\mathcal P$
for the projection as we build it.

\paragraph{What we can count.}
A triple with discrepancy $w=x+y-u$ survives exactly when
$\mathcal P w=0$. Convolve the two projected source histograms
and read the result once per projected candidate. Use unit
weights and retain duplicate positions.

\paragraph{What we want to minimize.}
At each step try every row from Section~\ref{sec:one-test}
with $b=1,m=3d$ as the next measurement. Keep the row giving
the fewest survivors. True vector triples
contribute the same count to every trial, so we also minimize the
number of mistakes. Each surviving mistake has $w\ne0$ and passes
at most a fraction $(1+1/(3d))/p$ of the trials. Thus some row
keeps at most this fraction of the mistakes, and the chosen row
does at least as well. Starting with all possible position triples
and using $(1+1/(3d))^d\le e^{1/3}<2$, we are left with at most
\begin{equation}\label{eq:false}
     n^{2h-1+\nu}\left(\frac{1+1/(3d)}{p}\right)^d
          < 2n^{h-1+\nu+\zeta}.
\end{equation}
For earlier ways to control false positives see
Alman and Vassilevska Williams~\cite[Remark~23]{avw},
Fischer, Kaliciak and Polak~\cite[full version, Lemma~3.2]{fkp} and
Majdoddin~\cite[Lemma~15.7]{majd}.

\paragraph{Paying for every trial.}
For XOR use the parity checks of Lemma~\ref{lem:parity} and the
marked subsets of Appendix~\ref{sec:full}. For integers use
Lemma~\ref{lem:menu} and the residue counts of Appendix~\ref{sec:prime-full}.
Both procedures compute a convolution on at most $p^d$ words
in $\SO(p^d)$ time. There are only polylogarithmically many trials.
Including list construction, source scans and reading the answers,
the total cost is
\[
          \SO\big(n^{1/4}+p^d+n^{h-1+\nu}\big)
              =\SO\big(n^{h-\zeta}+n^{h-1+\nu}\big).
\]

One final convolution uses the signed weights. Sum its answers
over the candidates for each target position. Every true pair has its
correct weight. We must now subtract the mistakes, including any
match of the same pair to a second candidate.

\paragraph{Which triples do we have to find?}
A triple contributes an error precisely when $\mathcal P w=0$ and
$w\ne0$. To express both conditions by one equality we will
append a prefix of each original vector to its projection.

\subsection{One subtraction per mistake}

Suppose we compare $101\oplus011=110$ with $000$ after projecting
onto the last bit. The first two bits both expose this mistake.
Append prefixes of length $j$ and flip the last appended target
bit. Only the first disagreement gives a match.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Prefix length $j$ & Appended source XOR & Appended target & Report?\\
\midrule
1 & $1$   & $1$   & yes\\
2 & $11$  & $01$  & no\\
3 & $110$ & $001$ & no\\
\bottomrule
\end{tabular}
\end{center}

In the integer example, $10+5$ gives raw sum $(5,1)$.
Against $(15,0)$ its discrepancy is $(-10,1)$. Both coordinates
expose the error. Checking the first coordinate reports it with
offset $-10\bmod p$. A test at the second coordinate requires
agreement at the first, so it cannot report the same error again.

Number coordinates from 1 for this step. For each $j$ and each
$b\in\Fp\setminus\{0\}$ give the reporter the lists
\[
  (\mathcal P x,x_{\le j}),\qquad
  (\mathcal P y,y_{\le j}),\qquad
  (\mathcal P u,u_{\le j}+b e_j).
\]
Here $e_j$ is the final unit vector of the prefix. These records
match exactly when
\[
       \mathcal P w=0\quad\hbox{and}\quad w_{\le j}=(0,\ldots,0,b).
\]
Every mistake appears at its first nonzero coordinate and only
for the value there. True vector triples never appear. For each
reported position triple subtract the product of the source
weights from the original target's answer. For a total count,
multiply by the target weights and sum. There are $D(p-1)$ calls,
each in dimension at most $d+D=O(\log n)$.

We pay an initial cost to find which requests contain matches, with
exponent $D_h+\nu$ up to slack. Recovering matches costs extra
per triple of values, with exponent $a_*$. Section~\ref{sec:report}
derives both numbers.

\begin{proposition}[Cost of correction]\label{prop:correction}
Suppose that on the vector list sizes above one can report all matches in time
\[
    O\big(n^{D_h+\nu+\eps}+T_v n^{a_*+\eps}+T\big)
\]
for every fixed $\eps>0$, where $0\le a_*\le1$, $T_v$ is the number of distinct matching value triples and $T$ counts index triples. Then any fixed
$e>\max\{D_h,h-\zeta,h-1+\zeta+a_*\}$
is a valid counting exponent, provided $\nu=0$ or we can make $\nu$ arbitrarily small.
\end{proposition}
\begin{proof}
Every call has $T_v\le T<2n^{h-1+\nu+\zeta}$ by~\eqref{eq:false}. Substituting in the
reporting bound and adding the projection gives, up to logarithmic factors,
\[
 n^{D_h+\nu+\eps}
  + n^{h-\zeta}
  + n^{h-1+\zeta+a_*+\nu+\eps}.
\]
The third term also pays for reading all candidate vectors and scanning
the errors. Take $\nu,\eps$ inside the strict margins. The remaining
slack pays for the logarithmic number of calls and all logarithmic factors.
\end{proof}

The projection only tells us how many errors we must find.
Repeating a full convolution after appending a long prefix could
cost $p^{d+D}$. Section~\ref{sec:cover} shows how several targets
can share the work of examining only the outputs they request.

\section{Representing keys and sharing the cost of requests}\label{sec:cover}

In a call to the 5-XOR reporter, we may have $n^2$ targets. Trying
all $n$ left inputs for each target costs cubic time even if no pair
matches. We want different targets to share the work. For integer
decision, c0ldzy17~\cite{cold} uses local covers and shared subset
tables. Carmel~\cite[Section~5]{carmel} uses a two-copy random
representation.

\paragraph{Representing a sum by a union.}
The keys $110$ and $011$ overlap in the middle bit. Put them in
positions 1 and 2 of a table, and read a set of positions by taking
the XOR of its entries. The two keys now have disjoint names,
\[
\begin{array}{rcccl}
 \{1\} & \sqcup & \{2\} & = & \{1,2\} \\
 110   & \xor   & 011   & = & 101 .
\end{array}
\]
A target with key $101$ can request the union $\{1,2\}$ without
knowing which source used which position. We will give each key
several names so that every ordered pair of keys has a disjoint
representation. Later we must recover individual pairs, so we also
need a bound on how many times one pair can appear.

\paragraph{Sharing the work across unions.}
Suppose every source name is a $t$-set of positions in $[L]$.
Let $A(I)$ and $B(J)$ count the left and right inputs with those
names. For each $U\subseteq[L]$ put
$A^\downarrow(U)=\sum_{I\subseteq U}A(I)$ and define
$B^\downarrow$ similarly. Each requested $2t$-set $W$ has split count
\begin{equation}\label{eq:split}
 \sum_{I\sqcup J=W} A(I)B(J)
   =\sum_{U\subseteq W}(-1)^{|W|-|U|}
                         A^\downarrow(U)B^\downarrow(U).
\end{equation}
If $I,J\subseteq W$ miss a position of $W$, toggling it in $U$
pairs terms of opposite sign. A pair covering $W$ must be disjoint
since $|I|+|J|=|W|$.

For $L=6$ and $t=1$ there are fifteen possible unions and
thirty ordered splits. The requests $\{2,5\}$ and $\{2,6\}$ each use four entries
on the right of~\eqref{eq:split}, but we compute the entries for
$\varnothing$ and $\{2\}$ just once. We will bound the number of
different entries needed for a whole collection of requests.

For integer addition a name may use a position more than once.
For instance, a digit two in the output has splits $(0,2),(1,1),(2,0)$. We first construct
names that work for sets and multisets, then extend the counting
identity to both.

\subsection{Counting names, outputs and splits}

Fix a prime $p$ and an alphabet $\{0,\ldots,r-1\}$ with $r\ge2$.
A probability law describes the digit frequencies that the
algorithm will use in each block. Let $W$ be an output digit with
rational probabilities $\pi_i$. Conditional on $W=w$, let
$(U_1,U_2)$ be uniform among the $w+1$ nonnegative integer splits
of $w$. Both source digits have the same law $\alpha$.
Write $\mathsf H$ for entropy in bits and set
\[
 H=\mathsf H(W),\qquad G=\E\log(W+1),\qquad
 J=\mathsf H(U_1,U_2)=H+G,\qquad A=\mathsf H(U_1).
\]
Indeed the pair determines $W$, and the split supplies another
$\log(w+1)$ bits given $W=w$. We will use $G<H$. In particular the
largest output digit of positive probability is some $m>0$.
Either source digit can equal $m$, but they cannot both equal $m$.
Their dependence gives $J<2A$ by strict subadditivity.

Each block represents one piece of a key. Call a block length
$\ell$ compatible if
$\ell\Pr(U_1=i,U_2=j)$ is integral for every $i,j$. Fix a
sufficiently large compatible length. Let
$\mathcal W$ and $\mathcal S$ consist of the words of length $\ell$
with empirical laws $\pi$ and $\alpha$, respectively. Call $(u,v)$
an \emph{edge} if $u,v\in\mathcal S$ and $w=u+v\in\mathcal W$,
where addition is over the integers in each coordinate. We allow
every compatible joint law for $(u,v)$.

Write $N_0=|\mathcal W|$. Permuting positions gives every $w$ the
same number $S_0$ of splits, so there are $E=N_0S_0$ edges. The
multinomial formula counts $2^{\ell H'+O_r(\log\ell)}$ words of any
fixed type of entropy $H'$ on our digit or digit-pair alphabet.
It gives
\[
 \begin{aligned}
 \log N_0&=\ell H+O_r(\log\ell),&
 \log|\mathcal S|&=\ell A+O_r(\log\ell),\\
 \log E&=\ell J+O_r(\log\ell),&
 \log S_0&=\ell G+O_r(\log\ell).
 \end{aligned}
\]
The prescribed joint type alone gives the lower bound on $E$.
Even without the source type constraints each $w$ has only
$\prod_i(w_i+1)=2^{\ell G}$ splits, giving the upper bound.
The estimate for $S_0$ follows from $S_0=E/N_0$.

For binary digits with density $\rho=\Pr(W=1)$, the names are
sets of size $\rho\ell/2$. Each output has size $\rho\ell$ and
exactly $\binom{\rho\ell}{\rho\ell/2}$ ordered disjoint splits.
Thus $H=H_2(\rho)$, $G=\rho$ and $A=H_2(\rho/2)$.

\subsection{Bounding the number of edges under one linear constraint}

We would like roughly $\sqrt{E}$ keys on each side. Then the number
of ordered key pairs is close to the number of edges. We plan to
assign keys by one linear map. If many edges satisfy a common
linear constraint, their images will satisfy one too. We bound this
concentration before choosing the map.

For XOR take $p=r=2$. For integers choose
$p>\max\{r,2(r-1)^2\}$. Write $\beta$ for the law of
$\lfloor W/2\rfloor$, obtained by grouping consecutive digit
probabilities in pairs. Call a profile \emph{admissible} if
\[
 G<H,\qquad \beta_0\ge\beta_1\ge\cdots,\qquad
 \mathsf H(\beta)<J/2 .
\]
Section~\ref{sec:rates} checks the profiles we use. Take
$P=p^{b_0}$ to be the least power of $p$ at least $\sqrt{N_0S_0}$.
Then $\log P=\ell J/2+O_{p,r}(\log\ell)$.

\begin{lemma}\label{lem:fibre}
For an admissible profile, $p$ as above and sufficiently large
compatible $\ell$, fix $a,b\in\Fp$ not both zero and $v_0\in\Fp^\ell$.
At most $P$ edges satisfy $au+bv=v_0$.
\end{lemma}
\begin{proof}
If one coefficient vanishes, the equation fixes a source word.
Each such word occurs in $E/|\mathcal S|$ edges by permutation
symmetry, with rate $J-A<J/2$ bits per position in the limit.
If $a=b$, the equation fixes $w=u+v$, leaving $S_0$ choices of
rate $G<J/2$. These cases exhaust the binary field.

It remains to consider the integer construction with $a,b$
distinct and nonzero. We may assume a solution exists. Knowing
any one of $u,v,w$ determines the edge. For example, given $w$,
substituting $v=w-u$ leaves $(a-b)u=v_0-bw$.

\paragraph{One of the three words has fixed parities.}
Compare any two solutions at a coordinate $i$. Write
$(s,t)=(\Delta u_i,\Delta v_i)$ for the ordinary integer
differences there. We know $as+bt=0$ modulo $p$. This is the
same line for every pair of solutions and every coordinate.
Take any two such differences $(s,t)$ and $(s',t')$. Then
\[
        st'-s't\equiv0\pmod p,\qquad
        |st'-s't|\le2(r-1)^2<p .
\]
The determinant is therefore zero as an integer. Now reduce it
modulo two. Two distinct nonzero vectors in $\mathbb F_2^2$
would have nonzero determinant, so all the nonzero parity
differences must be the same. There are just three possibilities.
\[
\begin{array}{c|ccc}
 \text{Nonzero difference modulo two} &(0,1)&(1,0)&(1,1)\\
 \text{Word with unchanged parity in every position}&u&v&w=u+v
\end{array}
\]
If all differences are even we may take any of the words.
In particular a single choice of word works for all coordinates.

\paragraph{Counting what is left to specify.}
Once the parities are fixed, the quotients on division by two
recover the chosen word and hence the edge. Write $t_i$ for the
quotient at position $i$. Each of the three digits is at most
$w_i$, so $t_i\le\lfloor w_i/2\rfloor$. Give quotient words the
product distribution with digit law $\beta$. Since $\beta$ is
nonincreasing, each word we use has probability at least
\[
 \prod_i\beta_{t_i}\ \ge\ \prod_i\beta_{\lfloor w_i/2\rfloor}
     =2^{-\ell\mathsf H(\beta)} .
\]
The last equality holds because each output word has the
prescribed digit frequencies. Distinct edges have distinct
encodings, and their probabilities sum to at most one.
Hence at most $2^{\ell\mathsf H(\beta)}$ edges qualify.
This is less than $P$ for sufficiently large $\ell$ since
$\mathsf H(\beta)<J/2$.
\end{proof}

\subsection{Local tables covering every key pair}

A $b_0$-by-$\ell$ matrix $M$ and offsets
$\lambda,\mu\in\Fp^{b_0}$ give the following keys for $u+v=w$,
\[
                 (Mu+\lambda)+(Mv+\mu)=Mw+\lambda+\mu .
\]
Each choice of offsets gives a \emph{local table} mapping names
and output words to keys. Changing the offsets just translates the
keys. It preserves the number of edges realizing each translated
key pair. We can therefore first limit multiplicities, then choose
translations to cover all pairs.

\begin{lemma}[Local cover]\label{lem:cover}
For an admissible profile and sufficiently large compatible $\ell$,
let $C=p^{8\lceil\sqrt\ell\rceil}$. We can deterministically find
$f=O_p(\ell C)$ local tables with a common matrix. Together they
cover every ordered key pair. In each table at most $C$ edges
realize a given pair, across all outputs.
\end{lemma}
\begin{proof}
We first prove that a suitable matrix exists. For this argument
alone, let $M$ be uniform and take zero offsets. Fix an ordered key
pair. Call an edge a hit if $M$ maps its endpoints to these keys.
If there are $X$ hits, $X^k$ counts ordered sequences of $k$ hits
with repetitions, where $k=\lceil\sqrt\ell\rceil$. We bound the
expected number of ways to extend any feasible prefix by one hit.

Condition on the edges in the prefix being hits. This prescribes
$M$ on the span $V$ of their endpoints, where $|V|\le p^{2k}$.
Extending a basis of $V$ shows that the images of new independent
directions remain uniform and independent.

An edge that adds two dimensions hits with probability $P^{-2}$.
There are at most $E$ such edges. An edge that adds no dimension
has both endpoints in $V$, leaving at most $|V|^2$ possibilities.

If the edge adds just one dimension, some nonzero combination
$au+bv$ lies in $V$. There are $p+1$ coefficient pairs up to scaling,
$|V|$ choices of the value, and at most $P$ edges for each by
Lemma~\ref{lem:fibre}. A hit prescribes the image of the one new
direction, so its probability is at most $P^{-1}$. Adding the three
bounds gives at most
\[
 \frac E{P^2}+\frac{(p+1)|V|P}{P}+|V|^2
 \le 1+(p+1)p^{2k}+p^{4k}\le p^{4k+2}
\]
expected extensions. Iterating $k$ times bounds $\E X^k$ by
$p^{k(4k+2)}$ for each of the $P^2$ key pairs. Some matrix has
the sum of these powers at most its average. For this matrix
every multiplicity satisfies
\[
 X^k\le\sum_{\text{key pairs}} X^k
     \le P^2p^{k(4k+2)}\le p^{8k^2}=C^k .
\]
The last inequality uses $E\le p^{2\ell}$, $P<p\sqrt E$ and
sufficiently large $\ell$.

At least $E/C>P^2/(p^2C)$ key pairs now occur. Uniform offsets
translate any fixed pair uniformly over all pairs. Thus some
translation covers at least a fraction $1/(p^2C)$ of the remaining
pairs. Repeating this argument $O_p(C\log P)$ times leaves fewer
than one uncovered pair.

The deterministic construction checks matrices by counting edges
per key pair. It keeps the first matrix with all counts at most $C$.
At each step it searches the offset pairs for one covering the
required fraction. Both searches depend only on the fixed block
parameters.
\end{proof}

We build the local tables once. Each block still costs a factor
for the choice of table and the multiplicity within it. The bound
$\log(fC)=O_p(\sqrt\ell)$ is small compared with $\log N_0$,
which grows linearly with $\ell$.
Section~\ref{sec:report} accounts for the accumulated cost.

\subsection{Counting splits at requested words}

Suppose we receive a collection of output words. A \emph{subword}
of $w$ is any word $t\le w$ coordinatewise. The union of the
subwords of all requests is their \emph{downward closure}. We first
bound its size and then show how to share the counting work on it.

\paragraph{Two ways to pay for a subword.}
Use the weighted cutoff argument of Wang~\cite{wang,benchmark}.
Assign digit costs $0=c_0<c_1<\cdots<c_{r-1}$ and add them over
the word. Each length-$L$ request with frequencies $\pi$ costs
$L\bar c$, where $\bar c=\sum_i\pi_i c_i$. Choose $0<\kappa<\bar c$.
We need two bounds. Across all requests we charge once for each
different word of cost at most $L\kappa$. Let $2^{LB}$ bound their
number. Each individual request pays for its own more expensive
subwords, at most $2^{LQ}$ of them. Both estimates allow
polynomial factors in $L$.

For any $0<y,z\le1$ we may use
\begin{equation}\label{eq:prices}
 \begin{aligned}
 B&=\log\Big(\sum_j y^{c_j}\Big)-\kappa\log y,\\
 Q&=\sum_i\pi_i\log\Big(\sum_{j=0}^i z^{c_i-c_j}\Big)-(\bar c-\kappa)\log z .
 \end{aligned}
\end{equation}
For the first bound, a word of cost $c$ gets weight $y^c$.
All words together weigh $(\sum_j y^{c_j})^L$, and each inexpensive
word weighs at least $y^{L\kappa}$. For the second, fix $w$ and give
each subword of cost $c$ weight $z^{L\bar c-c}$. Each of the
$L\pi_i$ occurrences of digit $i$ contributes a factor
$\sum_{j=0}^i z^{c_i-c_j}$ to the total weight. Each expensive
subword weighs at least $z^{L(\bar c-\kappa)}$. Dividing each total
by the corresponding lower bound gives~\eqref{eq:prices}. The
algorithm uses neither the costs nor the weights.

We use inclusion--exclusion as in the subset convolution algorithm of
Bj\"orklund et al.~\cite{bhkk}. For binary words, Carmel's selected
subset convolution theorem~\cite[Theorem~3.1]{carmel} gives the next
bound at our cutoffs. For larger alphabets we use the multiset
argument of Chan et al.~\cite[Theorem~3.3]{cimy}. We include the proof
to allow a different cost for each digit.

\begin{lemma}[Selected convolution]\label{lem:selected}
Let $L=j\ell=O(\log n)$. Suppose integer tables $a,b$ supported on
$\mathcal S^j$ have polylogarithmic lookup time and entry bit lengths.
For $T_0$ requests $w\in\mathcal W^j$ we can deterministically compute
all sums $\sum_{u+v=w}a_u b_v$ in time
\[
                       \SO(2^{LB}+T_0\,2^{LQ}) .
\]
The addition in $u+v=w$ is coordinatewise over the integers.
\end{lemma}
\begin{proof}
Each block of a request has frequencies $\pi$, so the full request
does too. Its collection of subwords contributes to a downward
closure $\mathcal D$ of size $\SO(2^{LB}+T_0\,2^{LQ})$. Start a
dictionary with the requests. Whenever a word enters the dictionary
for the first time, try decrementing each of its positive digits in
turn. This generates exactly $\mathcal D$. Read only source entries
in $\mathcal D$, returning zero if any block has the wrong type.

To derive the counting identity, imagine two labeled slots at a
digit two in $w$. In the split $(1,1)$ the two sources can choose
their slots in four ways. Two choices cover both slots. The splits $(2,0)$ and $(0,2)$
also give two covering placements each if we order the items on
each side. Thus all three splits have the same factor of two.

In general position $i$ has $w_i$ labeled slots. Write
$|u|=\sum_i u_i$. With $t_i$ slots available at position $i$, the
weighted count of ordered placements on the left is
\[
          A_a(t)=\sum_{u\le t} a_u\prod_i\binom{t_i}{u_i}u_i! .
\]
Define $A_b(t)$ on the right in the same way. In their product
the two sides may use the same slot. Inclusion--exclusion over unused
slots gives
\[
 \sum_{u+v=w}a_u b_v
 =\frac{1}{\prod_i w_i!}
   \sum_{t\le w}(-1)^{|w|-|t|}
   \left(\prod_i\binom{w_i}{t_i}\right) A_a(t)A_b(t).
\]
Indeed the binomial factors choose the available slots. Each unused
slot may be included or excluded with opposite signs. Only placements
covering all slots survive. The source types imply
$|u|+|v|=|w|$ since $2\E U_1=\E W$. Every slot is therefore used
exactly once, forcing $u+v=w$. Each such pair gives $\prod_i w_i!$
placements, which explains the denominator.

The algorithm never lists the placements. It computes both
placement tables, multiplies them pointwise and applies the signed
sum on all of $\mathcal D$. Each transform has coefficients that factor over
coordinates. In a pass for one coordinate, each entry reads at most
$r$ words formed by decreasing that digit or leaving it unchanged.
All these words stay in $\mathcal D$. The passes use
$O(rL|\mathcal D|)$ arithmetic operations after setup. For fixed $r$
each pass increases bit lengths by $O_r(1)$ beyond the sizes needed
for the input or product, hence $O_r(L)$ additional bits suffice.
The final division is exact and the identity holds for signed
weights by linearity.
\end{proof}

With unit weights we can now tell which requests contain a pair
with the right key. Section~\ref{sec:report} tests whether any pair
in such a request also has the right sum.

\section{Sparse reporting of exact matches}\label{sec:report}

A target can now request all representations of its key. Every
pair in a request may still have the wrong sum. Before searching
for individual pairs, we will decide whether the request contains
even one pair with the right sum. Here a match means $x+y=z$ on
the lists given to the reporter. For the calls in
Section~\ref{sec:projection}, these matches are precisely the
projection errors.

For a fixed admissible profile and subword bounds from
Section~\ref{sec:cover}, put
\begin{equation}\label{eq:Dh}
 D_h=\max\left\{\frac{hB}{H},\ h-1+\frac{h(H-G+2Q)}{2H}\right\},
 \qquad a_*=\frac{2G}{H+G}.
\end{equation}
The two terms in $D_h$ pay for subwords shared across requests and
subwords charged to individual requests. The exponent $a_*$ pays
for recovering a left input after a request passes the test.
If $x$ occurs ten times, its value may still turn up in several
requests for the same $y,z$. We keep only one record of the value
triple $(x,y,z)$ before expanding it into triples of positions.
This explains the two different output terms below.

\begin{theorem}[Sparse reporting]\label{thm:report}
Fix an integer $h\ge2$ with $hJ/(2H)>h-1$ and a constant $\nu\ge0$.
Let $X,Y,Z$ be lists over $\Fp^D$, $D=O(\log n)$, of lengths at most
$n,n^{h-1},n^{h-1+\nu}$, respectively. For every fixed $\eps>0$ a
deterministic algorithm lists all triples $x+y=z$ in time
\[
             O\big(n^{D_h+\nu+\eps}+T_v n^{a_*+\eps}+T\big),
\]
where $T_v$ counts distinct matching triples of values and $T$
counts matching triples of indices.
\end{theorem}

To apply this theorem, recall the two costs in
Proposition~\ref{prop:correction} that depend on the projection
length. As $\zeta$ increases, the cost exponent $h-\zeta$ for
counting decreases and the exponent $h-1+\zeta+a_*$ for recovering
errors increases. They agree at $\zeta=(1-a_*)/2$.

\begin{theorem}[Counting criterion]\label{thm:criterion}
For binary XOR take an admissible profile with $p=r=2$. For integer
sums take a profile admissible for all sufficiently large primes.
An exponent $e$ for counting supplied targets is valid if
\[
                  \max\{D_h,\ h-(1-a_*)/2\}<e<h .
\]
\end{theorem}
\begin{proof}
Since $Q\ge0$, the second term of~\eqref{eq:Dh} and $D_h<h$ give
$h(H-G)/(2H)<1$. This is exactly the condition $hJ/(2H)>h-1$ of
Theorem~\ref{thm:report}. Also $G<H$ gives $a_*<1$. Choose a
rational $\zeta$ close enough to the balancing value above that
\[
 \eps+\nu<e-\max\{D_h,\ h-\zeta,\ h-1+\zeta+a_*\}
\]
holds for sufficiently small $\eps>0$ and $\nu$. Take $\nu=0$ for
XOR and $\nu>0$ for integers. In the integer case choose the
radix $F$ in~\eqref{eq:carries} for this $\nu$, then a prime
$p>\max\{2F,r,2(r-1)^2\}$ large enough for the profile.
Proposition~\ref{prop:correction} now gives the claim.
\end{proof}

\paragraph{Which choices depend on the input size?}
We now prove Theorem~\ref{thm:report}. Its input bounds fix
$h,\nu$ and the field. Fix the profile and the time allowance
$\eps$ as well. First reserve a smaller allowance $\eta$ for
repeated representations and tests. Next choose the block length
$\ell$ so that the local tables fit this allowance even when
used in every block. Finally choose the number $K$ of slots so that a
$K$th root turns the bound on the total score into a useful bound
for one cell. These choices are fixed before we take $n$ large.
The number of blocks then grows with the input length.

\paragraph{Reporting algorithm.}
Stop if any list is empty. Otherwise proceed as follows.
\begin{enumerate}
\item Merge equal values in each list and keep their positions.
      Start with empty keys. Until the last step each distinct
      value has just one record.
\item While the number of possible output words is below $n^h$,
      try each candidate block of measurements. For each trial
      generate the requests of the target keys and count the
      occurrences in them. Keep a block minimizing the score
      $\Psi_{j+1}$ defined below, where $j$ blocks are already fixed.
      This controls both the number of values per source key and
      the number of different sums per request.
\item Test each final request for an exact match by minimizing
      counts as in Lemma~\ref{lem:separate}. Discard the requests
      whose minimum is zero.
\item For each remaining request, split just enough blocks to
      obtain a short list of left values $x$. Look up $z-x$ in
      the full right dictionary. Remove duplicate value triples,
      then expand their lists of positions.
\end{enumerate}

\subsection{Bounding requests for every trial}

Each sequence of $b_0$ measurements gives one \emph{key block}.
To evaluate a candidate for the next key block we have to generate
its requests and count occurrences in them. Even a rejected candidate
incurs this cost, so the bound must hold for every trial.

\paragraph{Choosing the block length.}
Fix a rational $\eta>0$ with $16\eta<\eps$. For a compatible
length $\ell$, Lemma~\ref{lem:cover} gives $f$ local tables. Each
table has $N_0$ output words of length $\ell$, $S_0$ splits per word
and $P=p^{b_0}$ keys on each side. At most $C$ splits in one table
realize a given key pair. We allow a pair up to $a$ representations
and use $s$ key blocks, where
\[
           a=\lceil n^\eta\rceil,\qquad s=\lceil\log_{N_0} n^h\rceil .
\]
Take $\ell$ large enough that
\[
                 N_0^{1-1/h}\le P<N_0,\qquad (p^2fC)^s\le a
\]
for all large $n$. Indeed $\log_{N_0}P\to J/(2H)\in(1-1/h,1)$, and
\[
              (p^2fC)^s\le p^2fC\cdot n^{h\log_{N_0}(p^2fC)} .
\]
The exponent on the right tends to zero with increasing $\ell$.
We find the local tables only once. This estimate pays for the
table choices and repeated representations across all $s$ blocks.
Also take $\ell$ large enough that the two exponent errors in
Section~\ref{sec:report-work} are below $\eps-16\eta$.

\paragraph{A cell and its occurrences.}
At depth $j$ the linear map $\Lambda_j$ assigns each input a key
with $j$ blocks, starting with the empty key at depth zero. A cell
specifies a target $z$ and, for each block, a local table index and
an output word. It is a \emph{request} if the concatenated output
keys of these words in their respective tables equal $\Lambda_jz$.

An \emph{occurrence} in a request consists of a pair $(x,y)$
and one split of each output word. The decoded source keys of
these splits must concatenate to $\Lambda_jx$ and $\Lambda_jy$.
By additivity each occurrence satisfies
\[
                         \Lambda_j(x+y)=\Lambda_jz .
\]
If $x+y=z$, the local cover guarantees at least one table and
split in each block for these source keys. Its output decodes to
the target key. Each block offers at most $fC$ such choices, so
each true value triple has at least one and at most $(fC)^s\le a$
final representations. A request at depth $j$ already specifies
the table indices, leaving at most $C^j$ occurrences of a given
pair.

\paragraph{The cost of a rejected block.}
There are $F_j=|Z|(fN_0)^j$ possible cells. We store only
the $R_j$ requests. For a prescribed sum key in one block there
are $P$ ordered key pairs, since the left key determines the right.
Each pair has at most $C$ edges in any one table. Every output
word accounts for $S_0$ edges, so at most
\[
            \frac{PC}{S_0}=\frac{P^2}{N_0S_0}\frac{CN_0}{P}
                         \le p^2 C N_0/P
\]
words have that key in the table. For each local key we store
the list of matching table indices and words. A target's requests
are the Cartesian product of its $j$ lists. Hence
\begin{equation}\label{eq:requests}
           R_j\le |Z|(p^2 fC)^j(N_0/P)^j
                    \le |Z|a(N_0/P)^j .
\end{equation}
The algorithm first checks if any of these lists is empty. If
so it skips this target. Otherwise it enumerates the product.
Generation takes $\SO(|Z|+R_j)$ time for every candidate block,
even when many targets have key zero.

\paragraph{From average scores to individual cells.}
We will average the product~\eqref{eq:moment} from
Section~\ref{sec:cells} over $F_j$ possible cells or $P^j$ possible
source keys. Passing from the average to the worst cell costs a
$K$th root in Lemma~\ref{lem:cell}. Choose
$K\ge7$ with $K\eta>2h-1+\nu+\eta$, and pad vectors with zeros to
dimension at least $K$. Then for large $n$,
\[
                 \big(20|\mathcal T|\max(F_s,P^s)\big)^{1/K}\le a .
\]
Indeed $P^s\le N_0^s<N_0n^h$, $F_s\le n^{h-1+\nu}aN_0n^h$, and
$|\mathcal T|$ is polylogarithmic for each fixed $K$. Both $\ell$
and $K$ stay fixed as $n$ grows.

\subsection{Choosing one block at a time}

A source bucket groups distinct values of one source $U$ by
their key under $\Lambda_j$. Let $m$ be the length bound for $U$,
namely $n$ for $X$ and $n^{h-1}$ for $Y$. In the score
$\Phi(c,\mu_j)$ each occurrence in a request contributes its sum,
so different splits of one pair contribute separately. The
algorithm computes the following scores from counts alone.
\[
 \begin{aligned}
 V_j(U)&=P^{-j}\sum_{\text{source buckets }b}\Phi(b,am/P^j),\\
 A_j&=F_j^{-1}\sum_{c\text{ requested}}\Phi(c,\mu_j),
                   \qquad \mu_j=a^4N_0^{s-j},\\
 \Psi_j&=V_j(X)+V_j(Y)+A_j .
 \end{aligned}
\]
Empty source buckets have score one. Unrequested cells contribute
zero. The scales decrease by a factor $P$ per block for source
buckets and $N_0$ for sums. The extra factor $a^4$ in $\mu_j$
will pay for pairs sharing an endpoint or satisfying other linear
relations. At depth zero each source has at most $m$ entries and
each cell at most $n^h\le N_0^s$ pairs. Hence
$\Psi_0\le3(1+1/a)^K\le4$ for large $n$.

At depth $j<s$ the algorithm tries every candidate block from
Section~\ref{sec:one-test} and appends one minimizing $\Psi_{j+1}$.
It uses order $2K$ and accuracy parameter $sb_0$ in
Lemma~\ref{lem:parity} for XOR or Lemma~\ref{lem:menu} for integers.
The expectations below average over this list with the earlier
blocks fixed. The algorithm only compares scores. It never forms
the tuples counted by the product in~\eqref{eq:moment}.

Write $\chi=(1+1/(sb_0))^{b_0}$, so $\chi^s\le e$.
Prescribing block responses on $k\le2K$ independent vectors succeeds
on at most a fraction $\chi P^{-k}$ of candidates.

\begin{lemma}[Source buckets]
If $\Psi_j\le20$, every bucket of $U$ has size at most
$p^{K-1}+a^2m/P^j$. The maximum $B_j$ over both sources satisfies
\begin{equation}\label{eq:small-load}
                     B_j\le 2a^2 N_0^{s-j}.
\end{equation}
For $j<s$ we also have $\E V_{j+1}(U)\le\chi V_j(U)$.
\end{lemma}
\begin{proof}
Each bucket has $\Phi\le20P^j$. Its entries are distinct, so
Lemma~\ref{lem:cell} bounds its size by
\[
            p^{K-1}+(am/P^j)(20|\mathcal T|P^j)^{1/K}.
\]
The root is at most $a$. Even for the larger source we have
$n^{h-1}/P^j\le N_0^{(s-j)(1-1/h)}$ by our lower bound on $P$.
Also $p^{K-1}\le a^2$ for large $n$, giving~\eqref{eq:small-load}.

For the expectation, fix a child bucket and a map $T\in\mathcal T$.
A choice occupying $k$ slots in~\eqref{eq:moment} uses $k$
independent vectors. Reaching that child requires prescribed responses
on all of them. The scale change multiplies the weight by $P^k$,
while the survival probability is at most $\chi P^{-k}$.
Averaging over $T$ and over the $P$ children of each bucket
gives the claim for $V_{j+1}(U)$.
\end{proof}

\paragraph{What changes for sums?}
Consider a requested parent, one of its $fN_0$ possible children
and a map $T$. A choice with $k$ occupied slots extends to a
choice in the child only by adding a new split to each occupied
slot. There are $S_0^k$ ways to specify these splits, even before
testing the child's target key. Each way prescribes responses
on the $2k$ endpoints. If they are independent, the expected
weight multiplier is at most
\[
 \underbrace{N_0^k}_{\text{scale}}\,
 \underbrace{S_0^k}_{\text{splits}}\,
 \underbrace{\chi P^{-2k}}_{\text{prescribed responses}}
       =\chi(N_0S_0/P^2)^k\le\chi .
\]
The inequality uses exactly the condition $P^2\ge N_0S_0$ from
the local cover.

The product guarantees independence of the sums. Their endpoints
can still be dependent. For example, $x+y_1$ and $x+y_2$ may be
independent even though both pairs use the same $x$. The first
two factors of~\eqref{eq:moment} expand to
\[
              1+H_1/\mu_j+H_2/\mu_j+H_1H_2/\mu_j^2 .
\]
A choice of these two pairs contributes to the last term.
Removing the second pair gives a choice counted by $H_1/\mu_j$,
which still specifies $x$. How many two-pair choices could give
the same shorter choice? The equation
$\Lambda_j y_2=\Lambda_jz-\Lambda_jx$ leaves at most $B_j$
partners, each with at most $C^j$ old splits. The two-pair
choices therefore contribute at most $B_j C^j/\mu_j$ times
the weight of the shorter choice. A general dependence also
lets us recover a key.

\subsection{Erasing one pair in a linear dependence}

\begin{lemma}[Dependent endpoints]
Fix a requested parent at depth $j<s$ and a map $T$. In the
expansion of its product in~\eqref{eq:moment}, choices with dependent
endpoints account for at most a fraction $p^{2K}B_j C^j/\mu_j$
of the weight.
\end{lemma}
\begin{proof}
Consider the choices satisfying one fixed nonzero relation
$\sum_i(b_i x_i+d_i y_i)=0$ on the endpoints, with zero coefficients
at empty slots. If $b_i=d_i$ everywhere, the same coefficients
give a nonzero relation on the sums, contradicting their independence.

Let $i$ be the first slot with $b_i\ne d_i$. Removing the pair
in this slot maps each choice to a shorter choice in the same
product. The coefficient list identifies the missing slot. The
remaining pairs determine $v=b_i x_i+d_i y_i$ by the relation.
Since $\Lambda_j(x_i+y_i)=\Lambda_j z$, we have
\[
                (b_i-d_i)\Lambda_jx_i=\Lambda_jv-d_i\Lambda_jz .
\]
Since $b_i-d_i$ is invertible, this fixes the left key and hence
the right key.

How many choices map to the same shorter choice? If $d_i\ne0$,
the left bucket contains at most $B_j$ possible values of $x_i$,
and each determines $y_i=(v-b_i x_i)/d_i$. If $d_i=0$, then
$x_i=v/b_i$ is fixed and the right bucket contains at most $B_j$
possible values of $y_i$. In either case each of the at most $B_j$
pairs has at most $C^j$ representations in this parent.

Each preimage weighs $1/\mu_j$ times the weight of its image.
For this one relation, summing over the shorter choices therefore
bounds the weight by $B_j C^j/\mu_j$ times the whole product.
There are at most $p^{2K}$ coefficient lists. Summing their bounds
can only overcount choices satisfying several relations. The
algorithm need never find a relation or reconstruct an erased pair.
\end{proof}

The fraction of weight just bounded decreases with $a$, whereas
the cost of one block stays fixed. This lets us bound the score
even if every extension of a dependent choice survives.

\begin{lemma}[Induction on the key length]
Put $\gamma=2p^{2K}(N_0S_0)^K$. If $\Psi_j\le20$ and $j<s$, the
minimizing block gives $\Psi_{j+1}\le(\chi+\gamma/a)\Psi_j$.
For large $n$ every chosen prefix satisfies $\Psi_j\le20$.
\end{lemma}
\begin{proof}
By~\eqref{eq:small-load}, $C^j\le a$ and $\mu_j=a^4N_0^{s-j}$,
the fraction of dependent weight is at most
\[
        \frac{p^{2K}\cdot2a^2N_0^{s-j}\cdot a}{a^4N_0^{s-j}}
        =\frac{2p^{2K}}a .
\]
Even if all splits work, a dependent choice gains a factor at
most $(N_0S_0)^K$. Independent choices gain a factor at most
$\chi$ in expectation. These estimates apply to every possible
child and every $T$.

Unrequested children contribute zero, and a requested child has a
requested parent. Averaging over $T$ and $fN_0$ possible children
per parent gives $\E A_{j+1}\le(\chi+\gamma/a)A_j$ since
$F_{j+1}=fN_0F_j$. Adding the source bounds gives the same
inequality for $\E\Psi_{j+1}$. The minimizing block does at
least as well as this average. Starting from $\Psi_0\le4$,
induction closes because
\[
 4(\chi+\gamma/a)^j\le4\chi^s\exp(\gamma s/a)
                 \le4e+o(1)<20 \qquad(0\le j\le s).
\]
Here $\gamma$ is fixed, $s=O(\log n)$ and $a\ge n^\eta$.
\end{proof}

\subsection{Testing requests for exact matches}\label{sec:exact-xor}

A request is \emph{positive} if at least one occurrence has sum
equal to its target $z$. Keep its representations fixed throughout
the following tests. We count occurrences with unit weights, so a
positive minimum in Lemma~\ref{lem:separate} certifies a match.

\paragraph{Integer sums.}
The bound $\Psi_s\le20$ gives $\Phi(c,a^4)\le20F_s$ in every final
request. Lemma~\ref{lem:cell} bounds the number of distinct sums by
\[
        p^{K-1}+a^4(20|\mathcal T|F_s)^{1/K}
                       \le p^{K-1}+a^5\le2a^5 .
\]
Take $Q_0$ to be the least power of $p$ at least $4Da^5$.
By Lemma~\ref{lem:remainders}, at most a fraction
$2a^5(D-1)/Q_0<1/2$ of the maps confuse $z$ with any wrong sum
in a fixed cell. Thus some map separates $z$, and the minimum
count over the $Q_0$ maps tests positivity exactly.

\paragraph{XOR.}
We can use the same parity checks as in the projection. We keep
only occurrences agreeing with the target on every chosen check.
Our aim is to reduce the dimension of the span of the surviving
sums below $K$ in every cell. For this it suffices to eliminate
all fully occupied choices in~\eqref{eq:moment}.

Let $Z_i$ count these choices after $i$ checks, without normalization,
summing over cells and maps. Initially
\[
 Z_0=\sum_{c\text{ requested}}\sum_{T\in\mathcal T}
                  \prod_{i=1}^K H_i(c,T)
        \le20|\mathcal T|F_s\,a^{4K}\le a^{5K}.
\]
Take $m=\lceil\log(a^6)\rceil$ and $q=2^m$. For each of the $m$
checks, try every row of Lemma~\ref{lem:parity} with $b=K$ and
accuracy parameter $m$. Keep a row minimizing the new count.

True occurrences always survive. For a full choice to survive,
its $K$ independent sums must all agree with the same target. In
particular they must agree with each other, so only two response
patterns can work, all zeros and all ones. This gives a survival
fraction at most $2(1+1/m)2^{-K}$ without any independence assumption
on the target. Iterating gives
\[
       Z_m\le Z_0(1+1/m)^m\,2^{-m(K-1)}
                    \le e\,a^{6-K}<1
\]
for large $n$ since $K\ge7$. This integer is zero. Any $K$
independent surviving sums would give a full choice for some
$T\in\mathcal T$ by Lemma~\ref{lem:cell}. Thus each surviving span
has dimension at most $K-1$.

\paragraph{Separating an absent target.}
The first two bits distinguish the four sums $000,110,011,101$,
yet the absent target $001$ agrees with $000$ on these bits.
The span of the surviving sums \emph{and} $z$ has dimension at
most $K$. A matrix whose columns form a basis has a nonsingular
minor using all its columns. The coordinates of the selected rows
distinguish all vectors in the enlarged span, including $z$.

The algorithm needs no basis. It tries all coordinate sets of size
at most $K$ and counts surviving occurrences agreeing with $z$ on
those coordinates. One test keeps precisely the true occurrences,
so the minimum again tests positivity exactly.

\paragraph{Counting the XOR trials.}
Label each input by its responses to the checks so far, including
the trial row. There are at most $q$ labels per side. For source
labels $(v,w)$, send the restricted counts only to targets labeled
$v\oplus w$. For each cell, $T$ and slot $i$, sum all contributions
to $H_i$ before multiplying the factors. The final tests require
at most $\sum_{i=0}^K\binom Di4^i$ additional choices of positions
and source patterns. This factor, the number of parity checks and
the number of candidates per check are all polylogarithmic. Thus
the XOR test takes $\SO(q^2)=\SO(a^{12})$ passes since $q<2a^6$.

\subsection{Work and recovery}\label{sec:report-work}

We first pay for identifying the positive requests. Keep $\ell$
fixed and put
\[
 d_\ell=\max\left\{\frac{h\ell B}{\log N_0},\
        h-1+\frac{h(\log(N_0/P)+\ell Q)}{\log N_0}\right\}.
\]

\begin{lemma}[Detection cost]
Including rejected trials and the final positivity tests, detection
takes $\SO(a^{13}n^{d_\ell+\nu})$ time for XOR and
$\SO(a^{16}n^{d_\ell+\nu})$ time for integers.
\end{lemma}
\begin{proof}
For a fixed depth $j$ and sequence of local table indices,
each left name $u\in\mathcal S^j$ decodes to one key. Its entry
is the size of the corresponding bucket in a histogram of
$\Lambda_jx$. The same rule applies on the right. For a split
$u+v=w$ the product of entries counts all pairs realizing that
split. Lemma~\ref{lem:selected} computes the sum of these products
at each requested word. Only names in the downward closure need
a histogram lookup.

To compute $A_j$, restrict the inputs to $Tx=t$ and $Ty=e_i-t$.
Sum over $t\in\Fp^K$ to obtain each $H_i$, then multiply the factors
of~\eqref{eq:moment}. If several targets request the same word
and table indices, we compute the product once and count it once
per target. To compute $V_j(U)$, scan each distinct source value once
per $T$, grouping by key and counting values sent to each $e_i$.
Subtract the number of occupied keys from $P^j$ to account for
empty buckets. The counts and scale factors have polylogarithmic
bit lengths, so we can compare the rational scores exactly.

A pass generates the requests in $\SO(|Z|+R_j)$ time and groups
them by their sequence of table indices. For each sequence, one
scan of the lists supplies the histograms. Writing $L=j\ell$,
Lemma~\ref{lem:selected} and~\eqref{eq:requests} give total cost
\[
 \begin{aligned}
 &\SO\left(f^j(n^{h-1+\nu}+2^{LB})+R_j2^{LQ}\right)\\
 &\qquad\le\SO\left(a\big(n^{h-1+\nu}+2^{s\ell B}
             +n^{h-1+\nu}(N_0/P)^s2^{s\ell Q}\big)\right)\\
 &\qquad=\SO(a n^{d_\ell+\nu}).
 \end{aligned}
\]
The shared work is repeated for at most $f^j\le a$ sequences.
The number $R_j$ already includes every choice of tables. We used
$N_0/P>1$ and $s\le h\log n/\log N_0+1$. The extra block costs a
constant for fixed $\ell$, and $d_\ell\ge h-1$ covers the scans.

Because $p,K,b_0$ are fixed, the number of stages, candidate blocks,
maps $T$, slots and responses $t$ together give a polylogarithmic
factor. Constructing the parity lists takes $\SO(n^{1/4})$ time.
The bound above applies separately to every restricted pass in
the final tests. Section~\ref{sec:exact-xor} uses $\SO(a^{12})$ such passes
for XOR. For integer sums, the algorithm adds the counts for all source
responses summing to the target response under a given remainder
map. It minimizes these totals over all maps. The $Q_0$ maps and
at most $Q_0^2$ response pairs per map take $\SO(a^{15})$ passes
including list construction. Multiplying by the single factor
$a$ per pass gives the stated bounds.
\end{proof}

\paragraph{Why search only a prefix?}
A positive request certifies at least one true pair. Trying all
$S_0^s$ splits of its words costs a limiting exponent $hG/H$ per
request. For the 5-XOR choice $\rho=.415$ in Section~\ref{sec:rates},
this is $3\rho/H_2(\rho)>1.27$, more than the cost of trying all $n$
left inputs. Once the first few blocks narrow the left bucket
enough, a lookup of $z-x$ in the full right dictionary checks
the entire equation. The remaining blocks need never be split.

\begin{lemma}[Recovery cost]
Given the positive requests, the prefix buckets and the right
dictionary, we can report all matching triples of positions exactly
once in time $\SO(T_v a^3 n^{\log_P S_0})+O(1+T)$.
\end{lemma}
\begin{proof}
Every positive request contains at least one matching value
triple. Each such triple has at most $(fC)^s\le a$ representations,
so there are at most $aT_v$ positive requests. We need no witness
to obtain this bound.

Take $j_*=\lceil\log_P n\rceil$, the first depth at which the number
of possible keys reaches $n$. We have $j_*\le s$ because
$P^s\ge N_0^{s(1-1/h)}\ge n^{h-1}\ge n$. In each positive request
enumerate the $S_0^{j_*}$ splits of its first $j_*$ words. Each
split gives a left bucket with at most
$p^{K-1}+a^2n/P^{j_*}\le2a^2$ entries by the source bound.
Look up $z-x$ for every $x$ in this bucket. This takes at most
\[
            aT_v\cdot S_0^{j_*}\cdot2a^2
                  \le 2S_0T_v a^3 n^{\log_P S_0}
\]
lookups, which also bounds the work to enumerate prefixes up to
logarithmic factors.

Every true triple occurs in some positive request, so the search
tries its prefix. A lookup may also find a triple represented in
another cell. All successes satisfy the full equation, and there
are at most as many as lookups. Sort the value triples and discard
repetitions. For each remaining triple expand the Cartesian product
of its three position lists, using $O(T)$ total time.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:report}]
Scanning the inputs builds all prefix buckets and the dictionary
within the detection budget. As $\ell$ increases through compatible
lengths, Section~\ref{sec:cover} gives
\[
 \frac{\log N_0}{\ell}\to H,\qquad
 \frac{\log P}{\ell}\to J/2,\qquad
 \frac{\log S_0}{\ell}\to G .
\]
Thus $d_\ell\to D_h$ since $H-J/2=(H-G)/2$, and
$\log_P S_0\to 2G/J=a_*$. For the 5-XOR example this last
exponent is $2\rho/(H_2(\rho)+\rho)<.596$. Our choices of $\eta$ and the
fixed $\ell$ give
\[
 d_\ell+16\eta<D_h+\eps,\qquad
 \log_P S_0+3\eta<a_*+\eps .
\]
These strict margins absorb the polylogarithmic factors for all
sufficiently large $n$. Use enumeration for the finite initial
range.
\end{proof}

Section~\ref{sec:rates} chooses the digit laws so that both
detection and recovery fit the time allowed for correcting
projection errors.

\section{Choosing the digit laws}\label{sec:rates}

We now check the exponents in Theorem~\ref{thm:count}. Each row
of Table~\ref{tab:rates} for $2h-1$ lists applies to source
lists $X,Y$ and a supplied target list $Z$, where
$|X|\le n$ and $|Y|,|Z|\le n^{h-1}$. We first
identify which cost determines each bound. We then give the
parameters and verify the inequalities.

\subsection{The three costs of counting}

In 5-XOR the choice $\zeta=1/5$ gives projection time
$\SO(n^{2.8})$ and fewer than $2n^{2.2}$ errors. Even a factor
of $n^{.596}$ per error fits inside the projection budget.
The expensive step is finding which requests contain a match.

Recall the detection exponent $D_h$ and the recovery exponent
$a_*$ from Section~\ref{sec:report}.
\[
 D_h=\max\left\{\underbrace{\frac{hB}{H}}_{\text{shared subwords}},
 \ \underbrace{h-1+\frac{h(H-G+2Q)}{2H}}_{\text{charged to requests}}\right\},
 \qquad a_*=\frac{2G}{H+G}.
\]
The source law is $\alpha_j=\sum_{i\ge j}\pi_i/(i+1)$ by the
uniform split. We read source entries only on the downward
closure of the requests, so $hA/H$ does not enter this maximum.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Problem & $r$ & $\zeta$ & Bound on $D_h$ & $a_*$ below & $e$\\
\midrule
3XOR  & 2 & .20 & 1.92080050 & .389 & 1.920801\\
5-XOR & 2 & .20 & 2.99153874 & .596 & 2.991539\\
\midrule
3SUM  & 3 & .10 & 1.92027940819 & .403 & 1.920280\\
5-SUM & 12 & .03 & 2.98477509720 & .671 & 2.9847751\\
7-SUM & 28 & .03 & 3.99570976411 & .765 & 3.9957098\\
9-SUM & 59 & .03 & 4.99851980756 & .816 & 4.9985199\\
11-SUM & 114 & .03 & 5.99942266358 & .848 & 5.9994227\\
13-SUM & 208 & .03 & 6.99975579312 & .870 & 6.9997558\\
15-SUM & 369 & .03 & 7.99989065374 & .886 & 7.9998907\\
\bottomrule
\end{tabular}
\caption{The bound on $D_h$ pays for detection even when there
are no errors. For each law, the projection and recovery costs
also fit below the exponent $e$.}
\label{tab:rates}
\end{table}

In every row of Table~\ref{tab:rates}, the displayed $\zeta$ gives
\[
             \max\{D_h,\ h-\zeta,\ h-1+\zeta+a_*\}<e<h .
\]
This suffices for Theorem~\ref{thm:criterion} since balancing the
last two costs can only lower their maximum, to $h-(1-a_*)/2$.
For example, in 5-SUM the projection and recovery exponents
before slack are $2.97$ and at most $2+.03+.671=2.701$.

\paragraph{Why check the last digit?}
For 5-SUM the displayed bound on $D_3$ is only $2.8\cdot10^{-9}$
below $e$. This gap must pay for carries, repeated representations
and the use of finite blocks. Section~\ref{pg:five-proof} checks
these allowances separately.

\paragraph{How large is large?}
For our XOR construction, $C=2^{8\lceil\sqrt\ell\rceil}$ and $\log N_0\le\ell H$.
Since $s\ge h\log n/\log N_0$, even $C^s\le\lceil n^\eta\rceil$
for all large $n$ requires $\ell\ge(8h/(\eta H))^2$. At $h=3$
and $\eta=10^{-9}$ this exceeds $6\cdot10^{20}$ for our density.

\subsection{Binary densities and cutoffs}\label{sec:binary-limit}

For XOR, $p=r=2$ and $c_i=i$. Write $\rho=\Pr(W=1)$ for the
density of ones. Each one goes to either source with equal
probability, so $H=H_2(\rho)$, $G=\rho$ and $A=H_2(\rho/2)$ in bits.
Both densities in Table~\ref{tab:xor-splits} satisfy $G<H$.
This suffices for admissibility since $\beta=(1)$.

A request of length $L$ has $\rho L$ ones. For
$\rho/2<\kappa<\rho<1/2$, the shared bound covers all subsets of
size at most $\kappa L$. A larger subset of a request omits
fewer than $(\rho-\kappa)L$ of its ones. The corresponding binary
entropy bounds are
\[
          B=H_2(\kappa),\qquad Q=\rho H_2(\kappa/\rho).
\]
These also follow from~\eqref{eq:prices} with
$y=\kappa/(1-\kappa)$ and $z=(\rho-\kappa)/\kappa$.
Table~\ref{tab:xor-splits} gives both terms of $D_h$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Problem & $\rho$ & $\kappa$ & Shared & Charged to requests\\
\midrule
3XOR & $1/7$ & $.1339761$ & $1.92080050$ & $1.92080028$\\
5-XOR & $.415$ & $.4096003$ & $2.99153870$ & $2.99153874$\\
\bottomrule
\end{tabular}
\caption{Upper bounds on the two terms of $D_h$ for XOR.
Rounding up leaves room for a finite block length in both rows.}
\label{tab:xor-splits}
\end{table}

\paragraph{Room for the implementation.}
For the rows of Table~\ref{tab:xor-splits}, we can take
$\eta=10^{-9}$ and a fixed block length large enough that each
exponent error is below $10^{-7}$. In particular, $\log_P S_0$
stays below $.596$ for both rows. The factor $O(a^{13})$ from
Section~\ref{sec:report} gives detection exponents at most
\[
 \begin{aligned}
  1.92080050+13\eta+10^{-7}&=1.920800613<1.920801,\\
  2.99153874+13\eta+10^{-7}&=2.991538853<2.991539
 \end{aligned}
\]
up to $o(1)$. Recovery has exponent at most
$h-1+1/5+.596+3\eta+o(1)<h-1/5$. This leaves the projection,
including its parity checks, within $\SO(n^{h-1/5})$.

\paragraph{Finer bounds.}
The more precise 3XOR parameters
\[
 \rho=.142712992294636578059963,\qquad
 \kappa=.133843170083254042646024
\]
round to Carmel's choices $(.14271,.13384)$ for integer
3SUM~\cite[p.~14]{carmel}. They give $D_2<1.920800399237004158084$.
The right side is a valid exponent $e$ if $\eta$ is below a
hundredth of the certified gap and the block error below a quarter
of it. For 5-XOR, keeping $\rho=.415$ and changing the cutoff to
$.40960032$ gives $D_3<2.99153872700$.

\paragraph{Why does the binary bound stop at five lists?}

For $0<\rho\le1/2$, concavity gives $H_2(\rho)\ge2\rho=2G$.
Since $Q\ge0$, the request cost satisfies
\[
       h-1+\frac{h(H-G+2Q)}{2H}\ \ge\ h-1+\frac h4 .
\]
For $\rho>1/2$, a cutoff $\kappa\ge1-\rho$ includes every word
of weight $(1-\rho)L$ in the shared bound, so
$B\ge H_2(1-\rho)=H$. For a smaller cutoff, consider any
$(1-\rho)L$ of the ones in a request. Each of the
$2^{(2\rho-1)L}$ supersets within the request is expensive.
Thus $Q\ge2\rho-1$, and $H/2\ge1-\rho$ gives
$H/2+Q\ge\rho=G$. The same lower bound on the request term
follows. For $h\ge4$ at least one of the two bounds reaches $h$.
This argument concerns only the binary profile with this cutoff.

\subsection{Comparison with randomized XOR decision}\label{sec:decision-comparison}

For deterministic 3XOR, Majdoddin~\cite[Corollary~18.5]{majd} gives exponent $1.99451$ for decision. The thin matrix product notes~\cite{thin} give the per-target bound in Table~\ref{tab:comparison}. Splitting weights by sign and bit extends the counts to signed inputs at polylogarithmic cost.

In concurrent work, Open Math~\cite{om} extends Carmel's two-copy representation~\cite[Section~5]{carmel} to $\mathbb F_p^D$ for every fixed prime $p$, proving coverage and controlling collisions even in characteristic two. Arbitrary dimension adds $\SO(nD)$ time. The bound holds on every run. Positive answers include a verified witness. The miss probability is at most $n^{-c}$ for any fixed $c\ge1$.

\paragraph{What happens after a positive count?}
Both algorithms count disjoint splits of selected sets. For decision, random linear tests seek a request whose pairs all have the right sum. Scanning the short list then gives a witness. For counting, we must subtract each projection error exactly once. Its first bad coordinate identifies the call. Within a call we remove duplicate reports before correcting the count.

\paragraph{Putting the costs in the same variables.}
For $h=2$ in 3XOR and $h=3$ in 5-XOR, write
$\lambda=\rho/H_2(\rho)$. The density $\rho$ is the same
in~\cite{om}. Its cutoff $\theta$ is our $\kappa$ and its
parameter $\gamma_L$ is $h/2$. Under this substitution the two
leading exponents in~\cite{om} are
\[
  E_{\rm shared}=\frac{hH_2(\kappa)}{H_2(\rho)},\qquad
  E_{\rm targets}=h-1+\frac h2(1-\lambda)+h\lambda H_2(\kappa/\rho).
\]
These are exactly the terms of $D_h$ for $G=\rho$,
$B=H_2(\kappa)$ and $Q=\rho H_2(\kappa/\rho)$.
Table~\ref{tab:xor-compare} evaluates the same expressions at
both sets of parameters.

\begin{table}[htbp]
\centering\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}llrrrr@{}}
\toprule
Problem & Parameters & $\rho$ & $\kappa$ & $E_{\rm shared}$ & $E_{\rm targets}$\\
\midrule
3XOR & Open Math & $.157$ & $.147$ & $1.92089594$ & $1.92085381$\\
     & Here & $1/7$ & $.1339761$ & $1.92080050$ & $1.92080028$\\
\midrule
5-XOR & Open Math & $.409$ & $.404$ & $2.99160841$ & $2.99109016$\\
      & Here & $.415$ & $.4096003$ & $2.99153869$ & $2.99153873$\\
\bottomrule
\end{tabular*}
\caption{The two leading costs agree at common parameters.
Values here are rounded to the nearest eight decimal places.
Table~\ref{tab:xor-splits} rounds upward for the proof.}
\label{tab:xor-compare}
\end{table}

\paragraph{What about the other costs?}
In the two-copy construction of~\cite{om}, $P^2$ has exponent
$d=(h/2)(1+\lambda)$. The source term has exponent
\[
                h-1+hH_2(\rho/2)/H_2(\rho)-d .
\]
At our parameters $d>1.24$ and $d>2.12$ for three and five lists,
respectively. In particular $d>h-1$ as required for the collision
estimate. The corresponding source exponents are below $1.02$ and
$2.13$. All four rows satisfy $\rho/2<\kappa<\rho<1/2$, with
$\lambda<.26$ for three lists and $\lambda<.43$ for five.
For instance $\rho=.157$ gives $\lambda\approx .250365$, so we
use the $.26$ bound from the final cost calculation of~\cite{om}.
We check these inequalities with rational bounds on logarithms.

Open Math states exponents $1.9210$ and $2.9917$ for randomized
decision. The two leading costs coincide at common parameters.
The distinction is the guarantee. Theorem~\ref{thm:count} gives
deterministic exact counts with signed weights and a separate
answer for each target.

\subsection{Integer digits and rational bounds}\label{sec:five-proof}
For the seven integer rows in Table~\ref{tab:rates}, we need a
prime $p>\max\{r,2(r-1)^2\}$ large enough for the input digits
as well. The certificates give $G<H$,
a nonincreasing law $\beta$ for the grouped digits and
$J/2-\mathsf H(\beta)>1/10$ in bits. This checks admissibility.

\paragraph{How to read an integer row.}
For instance, the 5-SUM row concerns lists of lengths $n,n^2,n^2$.
The projection table costs $n^{2.97}$ up to logarithmic factors.
There are fewer than $2n^{2.03+\nu}$ errors, so recovery at a
cost below $n^{.671}$ per error before slack contributes an
exponent at most $2.701+\nu$. Both fit comfortably. The remaining
question is whether detection fits below $2.9847751$. This is why
the next calculation concentrates on the two terms of $D_h$.

\paragraph{Three lists.}
In the rest of this section we use natural logarithms for all
entropy and cost estimates. This multiplies each rate in bits by
$\ln 2$, leaving the ratios in~\eqref{eq:Dh} unchanged. For 3SUM we use Wang's exact ternary profile,
costs and evaluation points~\cite{wang}. The construction builds
on c0ldzy17's ternary labels~\cite{cold}, with numerical certificates by
Joshua Wharton and refinements by Hrishik Sai Bojnal~\cite{benchmark}.
The parameters are
\[
 \pi=\frac{(406027953884819,\ 79325547226134,\ 14646498889047)}
                {5\cdot10^{14}},\qquad c=(0,1369,2740),
\]
\[
 \kappa=\frac{2790453661435908961}{10^{16}},\qquad
 y=\frac{199750991630287}{2\cdot10^{14}},\qquad
 z=\frac{49905618228487}{5\cdot10^{13}}.
\]
With these values, \eqref{eq:prices} gives $D_2<1.92027940819$.

\paragraph{Which 3SUM bound is comparable?}
For per-target integer counts see the comparison
with~\cite[Theorem~W1]{xuword} in Section~\ref{sec:results}.
For decision, Carmel~\cite[Theorem~1.1]{carmel}
gives randomized $O(n^{1.921})$ time. Liu~\cite[Theorem~1.1]{liu}
gives deterministic $O(n^{1.8340})$ time over the reals.
For the integer decision benchmark, refinements of Tao He's
construction by Luka Spinoti, Jerry Jiaheng Chen,
Rasmus \symbol{"D8}stergaard and Sam Williams give exponents below
$1.81899$~\cite{benchmark}. See Fischer, Jin and Xu~\cite{fjx}
for the relation between counting and decision.

\paragraph{Five through fifteen lists.}
Each law with $3\le h\le8$ specifies masses, increasing integers
$x_i$ and an integer $v$. The end of the source file \texttt{rates.tex}
gives all six laws. Table~\ref{tab:five-law} also prints
the law for $h=3$. The probabilities $\pi_i$ are the masses
divided by their sum. With $c_i=1000\ln(x_i/x_0)$, $t=v/1000$,
$y=\exp(-1)$ and $z=\exp(-t)$, the bounds in~\eqref{eq:prices} are
\[
 B=b+\kappa,\quad b=\ln\sum_i\exp(-c_i),\qquad
 Q=q-t\kappa,\quad q=\sum_i\pi_i\ln\sum_{j\le i}\exp(tc_j).
\]
Increasing $\kappa$ raises the shared cost and lowers the cost
charged to each request. We balance upper bounds on the two
terms of $D_h$. For $H,G,b,q$ we use bars for upper bounds
and underlines for lower bounds. As in~\eqref{eq:prices},
$\bar c$ denotes the mean cost. Put
\[
 \chi_h=\frac{h-1}{h}\overline H+\frac{\overline H-\underline G}{2}.
\]
The two bounds are $h(\overline b+\kappa)/\underline H$ and
$h(\chi_h+\overline q-t\kappa)/\underline H$. They agree at
\[
             \kappa=\frac{\chi_h+\overline q-\overline b}{1+t}.
\]
The certificate checks $0<\kappa<\bar c$. These costs and cutoffs
serve only to bound the size of the downward closure. The algorithm
never compares logarithms.

\paragraph{Verification.}
We use rational bounds. Powers of two reduce each
logarithm to $1\le x\le2$. For $w=(x-1)/(x+1)$ we have
\[
 0\le\ln x-2\sum_{j=0}^{m-1}\frac{w^{2j+1}}{2j+1}
 \le\frac{2w^{2m+1}}{(2m+1)(1-w^2)}.
\]
The integer checks round outwards with 35 terms at 96 fractional bits or
40 terms at 112 fractional bits. To bound $q$, the certificate
computes $R_i=\sum_{j\le i}(x_j/x_i)^v$ by $R_0=1$ and
$R_i=1+(x_{i-1}/x_i)^v R_{i-1}$. Rounding powers upwards during
repeated squaring gives an upper bound on
$q=\sum_i\pi_i\ln R_i+t\bar c$.

\subsection{The numerical certificate for 5-SUM}\label{pg:five-proof}

We can check the 5-SUM bound by direct substitution. Here $h=3$,
$r=12$, $v=11583$ and $t=11.583$. The masses in
Table~\ref{tab:five-law} sum to $10^{14}-1$, so
$\pi_i=m_i/(10^{14}-1)$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rrr@{\hspace{19pt}}rrr@{}}
\toprule
$i$ & $m_i$ & $x_i$ & $i$ & $m_i$ & $x_i$\\
\midrule
0 & 22488023721504 & 1000000000000000 & 6 & 5610473865770 & 1001439347296234\\
1 & 17353845538176 & 1000280688817148 & 7 & 4445725970314 & 1001673984128509\\
2 & 13718547122482 & 1000526926917358 & 8 & 3484055231198 & 1001919084414912\\
3 & 10953265426194 & 1000759147713472 & 9 & 2685084671827 & 1002180375479149\\
4 & 8777226631801 & 1000985570390789 & 10 & 2015028370801 & 1002467663643864\\
5 & 7030552669164 & 1001211060436554 & 11 & 1438170780768 & 1002804260166859\\
\bottomrule
\end{tabular}
\caption{The twelve digits for 5-SUM. The masses $m_i$ give
the probabilities and the integers $x_i$ determine the digit
costs independently of the signed input weights.}
\label{tab:five-law}
\end{table}

\paragraph{Step 1. Admissibility.}
The masses decrease, so the grouped probabilities
$\beta_j=\pi_{2j}+\pi_{2j+1}$ decrease as well.
Applying the logarithm bounds of Section~\ref{sec:five-proof}
to $H=-\sum_i\pi_i\ln\pi_i$ and $G=\sum_i\pi_i\ln(i+1)$ gives
\[
\begin{aligned}
 2.20822916001289 &< H < 2.20822916001290,\\
 1.11413584445529 &< G < 1.11413584445530,\\
 (H+G)/2-\mathsf H(\beta)&>0.13858 .
\end{aligned}
\]
In particular the law is admissible and $a_*=2G/(H+G)<.671$.

\paragraph{Step 2. The two subword costs.}
The exact rational cutoff $\kappa=.73453189319731248$ suffices.
With $c_i=1000\ln(x_i/x_0)$ and $\bar c=\sum_i\pi_i c_i$, we get
\[
\begin{aligned}
 \bar c&>.74591>\kappa,\\
 B&=\ln\sum_i(x_0/x_i)^{1000}+\kappa < 2.19702246857172,\\
 Q&=\sum_i\pi_i\ln R_i+t(\bar c-\kappa) < .17782303745100.
\end{aligned}
\]
Here $R_i=\sum_{j\le i}(x_j/x_i)^{11583}$. Thus even the powers
inside the logarithms involve only rational numbers.

\paragraph{Step 3. The time bound.}
Each denominator uses the lower endpoint for $H$. In the second
numerator, $H-G$ is at most the upper endpoint for $H$ minus the
lower endpoint for $G$. Hence
\[
 D_3=\max\left\{\frac{3B}{H},\ 2+\frac{3(H-G+2Q)}{2H}\right\}
 <2.98477509720.
\]
With $\zeta=.03$ the other costs are at most $2.97$ and $2.701$
before slack. Even adding $10^{-11}$ for carries, $16\cdot10^{-11}$
for repetitions and tests, and $10^{-9}$ for the block approximation
to the largest cost gives $2.98477509837<2.9847751$.

\paragraph{Integer data.}
The block \texttt{INTEGER-PROFILES} at the end of
\texttt{rates.tex} records the parameters as comments, keyed by $h$. The arrays \texttt{masses} and
\texttt{weights} give $m_i$ and $x_i$ in increasing order of
$i$, starting at zero. The field \texttt{v} gives $1000t$.
The weights in this block specify the digit costs and are
independent of the input weights.

\subsection{From the four digit laws to exact counts}\label{sec:count-proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
The first four rows of Table~\ref{tab:rates} have $h=2$ for
lengths $n,n,n$ and $h=3$ for lengths $n,n^2,n^2$.
For each of these admissible laws we have verified
\[
      D_h<e,\qquad h-\zeta<e,\qquad h-1+\zeta+a_*<e<h .
\]
These are the inequalities used in Theorem~\ref{thm:criterion}.
Indeed, $D_h<h$ ensures that Theorem~\ref{thm:report} applies.
Proposition~\ref{prop:correction} uses that reporter on the
projection errors, charging the three exponents above for detection,
projection and recovery, respectively. The strict gaps absorb the
carry allowance for integers, the reporting slack and the
logarithmic factors. Each error is subtracted once at its first
disagreement. This leaves the signed count at every target
position in total time $O(n^e)$, with $e$ as in the table.
\end{proof}

\subsection{A law for every fixed odd integer arity}

Fix $h\ge2$. We want one formula for the integer law that
works for every such $h$. It suffices to save a little on each
of the three costs in Theorem~\ref{thm:criterion}. Recall that
$W$ is a request digit and $U_1$ is the left part of its uniform
split. Write $H=\mathsf H(W)$, $G=\E\ln(W+1)$,
$J=H+G$ and $\Delta=H-G$. All rates here use natural logarithms.

\paragraph{How much do we have to save?}
Subtract the three exponents in the criterion from $h$. We get
\[
\begin{array}{@{}ll@{}}
\text{Shared subwords} & h-hB/H=h(H-B)/H,\\[2pt]
\text{Individual requests} &
 h-\bigl(h-1+h(\Delta/2+Q)/H\bigr)=1-h(\Delta/2+Q)/H,\\[2pt]
\text{Projection and recovery} & (1-a_*)/2=\Delta/(2J).
\end{array}
\]
A uniform digit on $r$ symbols has $H=\ln r$. With that law the
first bound in~\eqref{eq:prices} at $y=1$ gives $B=H$, losing
the first saving. We give a little more mass to smaller digits
so that we can take $y<1$. How large should the alphabet be?
We will see that $\Delta$ is at most a little over one, and
$hQ$ stays bounded. To keep the second saving positive, we
therefore choose $\ln r$ just a constant above $h/2$.

\paragraph{The distribution and the cutoff.}
Set
\[
 \begin{gathered}
 r=2\lceil8\exp(h/2)\rceil,\qquad L_0=\lceil\log_2(2h)\rceil,
 \qquad t=\ln\left(1+\frac1{16hr}\right),\\
 Z_t=\sum_{j=0}^{r-1}\exp(-tj),\qquad
 \pi_i=\frac{\exp(-ti)}{Z_t},\qquad c_i=i,\qquad
 \xi=\frac1{16hL_0},\qquad \kappa=\E W-\xi .
 \end{gathered}
\]
The ratio $\exp(-t)$ is rational, so a fixed block length can
realize the split frequencies. We show that every saving above
exceeds
\[
           \sigma=\frac{1}{2048h^2L_0r}.
\]
\paragraph{Two estimates for nearly uniform digits.}
Since $tr<1/(16h)$, the largest and smallest probabilities
differ by a factor at most $\exp(1/(16h))$. Comparing each to
the average $1/r$ gives
\[
 \frac{\exp(-1/(16h))}{r}\le\pi_i\le
 \frac{\exp(1/(16h))}{r}\le\frac{1+1/(8h)}{r}.
\]
Thus $0\le\ln r-H\le 1/(16h)$ by $H\ge-\ln\max_i\pi_i$.
As $16\exp(h/2)\le r\le18\exp(h/2)$, we have
\[
                  h/2+2<H<2h .
\]
To bound $\Delta$, first replace $H$ by $\ln r$. The difference
$\ln r-G$ is the average of $\ln(r/j)$ with weights $\pi_{j-1}$.
For equal weights the first half of the terms are at least
$\ln 2$, and the decreasing function gives an integral upper bound,
\[
 \frac{\ln2}{2}\le\frac1r\sum_{j=1}^r\ln(r/j)
     \le\frac1r\int_0^r\ln(r/x)\,dx=1 .
\]
Use the probability bounds and subtract $\ln r-H$ to obtain
\[
 \frac14<\exp(-1/(16h))\frac{\ln 2}{2}-\frac1{16h}
 \le\Delta\le 1+\frac1{8h}.
\]

\paragraph{Admissibility.}
We already have $G<H$. The masses decrease, so grouping them
in consecutive pairs gives a decreasing law $\beta$ supported
on $r/2$ symbols. Hence
\[
 \mathsf H(\beta)\le\ln(r/2)<H-\Delta/2=J/2.
\]
Indeed $(\ln r-H)+\Delta/2\le1/32+17/32<\ln 2$.
This verifies all three conditions in Section~\ref{sec:cover}
for any sufficiently large prime. We now check the savings in order.

\paragraph{Shared subwords.}
The choice of the law makes the cutoff calculation exact.
From $-\ln\pi_i=\ln Z_t+ti$ and $y=\exp(-t)$ we get
\[
      H=\ln Z_t+t\E W,\qquad B=\ln Z_t+t\kappa,\qquad H-B=t\xi .
\]
Since $t>1/(32hr)$ and $H<2h$, the saving $ht\xi/H$ exceeds
$1/(1024h^2L_0r)=2\sigma$.

For listing we also need $A<H$. The lower bound on $\pi_i$
gives $\E W\ge \exp(-1/(16h))(r-1)/2>2\xi$, so
$0<\E U_1=\E W/2<\kappa<\E W$. Every source word therefore
has cost below the cutoff. Their multinomial count for arbitrarily
large compatible lengths gives $A\le B<H$.

\paragraph{Individual requests.}
Each expensive subword of length $m$ differs in cost from its
request by less than $m\xi$. Set $z=\xi/(1+\xi)$ in the second
bound of~\eqref{eq:prices}. Each digit contributes a sum bounded
by $1+z+z^2+\cdots=1+\xi$, so
\[
 Q\le\ln(1+\xi)+\xi\ln(1+1/\xi),\qquad
 hQ\le\frac{1/L_0+4\ln 2}{16}<\frac14 .
\]
Here $\ln(1+\xi)\le\xi$ and $1+16hL_0\le(2h)^4$.
It follows that $h(\Delta/2+Q)<h/2+5/16$. Compare this with
$H>h/2+2$. The saving exceeds $(2-5/16)/H>27/(32h)$.

\paragraph{Projection and recovery.}
Since $\Delta>1/4$ and $J<2H<4h$, the last saving satisfies
$\Delta/(2J)>1/(32h)$. Both of the last two savings exceed
$\sigma$. Thus Theorem~\ref{thm:criterion} gives the exponent
\[
           e=h-\sigma=h-\frac{1}{2048h^2L_0r}.
\]
The strict gaps let us fix the carry allowance and reporting slack
before choosing the radix and prime. For fixed $h$ the alphabet
is constant as $n$ grows. The saving is
$\Omega(\exp(-h/2)/(h^2\log h))$ for integer sums.

\section{Limits of the bounds and open questions}\label{sec:questions}

\paragraph{Can we avoid fast matrix multiplication for seven lists?}
The seven-list calculation used only one property of the
four-list index beyond its construction cost. A single query
took $O(n^{1-\eps})$ time for a fixed $\eps>0$. Can we achieve both savings
using the operations of the offline 5-XOR algorithm?
Section~\ref{sec:binary-limit} identifies a specific obstruction.
For the binary labels there, our upper bound on at least one of
the two costs reaches $n^4$. We pay once for each small subset
shared by different requests, then separately for each remaining
subset of each request. A different representation
would have to change one of these two charges. The calculation
leaves open whether a different search can avoid paying them.

\paragraph{Where does odd arity enter?}
For $2h$ lists the same split leaves $n^h$ questions. Spending
even one operation per question uses the whole meet-in-the-middle
budget. Can we count a batch of targets given implicitly by the
remaining lists without generating them one at a time? A faster
single-target index alone cannot remove this expense.

\paragraph{How much does word length matter?}
The bound on word length enters before the first convolution.
For instance, the parity construction in Appendix~\ref{app:parity}
splits a word into constantly many pieces and takes the product
of their row lists. For longer words this product may be too
large. In the integer case the number of possible carry patterns
also grows with the number of digits. Can we retain the
deterministic per-target bounds with a separate charge for reading
longer inputs? The randomized decision comparison in
Section~\ref{sec:decision-comparison} already allows arbitrary
dimension over a fixed prime field.

\paragraph{Can we reduce the constants?}
The worst-cell estimate in Lemma~\ref{lem:index-cells} includes
every vector in the span of $K-1$ independent sums. That span
may be much larger than the set of sums that occur. Can one
bound the number that actually occur there? For the offline
algorithm the large parameter is instead the local table length.
Even a construction that improves the multiplicity bound at
moderate lengths would clarify the cost of the proof.

\paragraph{Can we shorten the queries further?}
For the index, fix the construction saving instead and ask how
quickly a single answer can be read. Theorem~\ref{thm:range}
lets us make the query exponent as small as we please, but the
guaranteed construction saving then tends to zero. It would
be useful even for membership to obtain polylogarithmic queries
with a fixed power saving in both construction and
space~\cite[Conjecture~5]{gklp}. The present algorithm already
pays for a growing number of group pairs before reading a single
convolution entry from each. Improving the cost per entry alone
would leave that expense in place.

\section*{Numerical data and scope of verification}
Section~\ref{pg:five-proof} prints all the parameters for 5-SUM.
The source of Section~\ref{sec:rates} includes the exact integer
data for five through fifteen lists. Numerical checks bound
the rounding errors in the exponents. Tests on small instances
compare the counts with direct enumeration, sometimes using
direct computations in place of the large subroutines. These
tests do not establish the asymptotic bounds.

\identifiedonly{\section*{AI Usage Statement}
The mathematical arguments in this paper were developed through extensive dialogue between the authors and AI systems, primarily OpenAI Codex Astra 6.3. OpenAI Codex and Claude also drafted the manuscript, incorporating the authors’ feedback and suggestions over many rounds of revision.

The present version is preliminary. Human review is ongoing, and we plan to prepare a more polished version once that review is complete.}

\bibliographystyle{alpha}
\bibliography{refs}

\appendix
\section{Counting routines for supplied targets}\label{app:routines}

Section~\ref{sec:projection} needs two operations. It chooses a
parity check from a short list and counts projected matches for
all targets at once. We give their implementations here so that
the arithmetic used in the two XOR algorithms is explicit.

\subsection{Constructing the parity checks}\label{app:parity}

For Lemma~\ref{lem:parity} it suffices to make either answer on
each nonzero word occur on at most $1/2+\theta$ of the rows,
where $\theta=1/(4m\,2^b)$. A standard small-bias construction
would suffice~\cite{aghp}. The following construction uses
parity checks and exact integer comparisons.

Cut each word into pieces of width at most
$\lfloor(\log n)/4\rfloor$, filling each piece before starting the
next. This gives constantly many pieces for large $n$.

\paragraph{One piece, one word.}
For a piece of width $w$, make a test for each nonzero $v$ and bit
$y$. A row $r$ passes it when $r\cdot v=y$ modulo two. Exactly half
the rows pass any test, by flipping a bit where $v$ is one.
Give each test weight one. Repeat the following rule, a form of
multiplicative weights~\cite[Figure~1]{ahk}, with this choice of $\theta$.

\begin{enumerate}
\item Choose the bits of a row passing tests of at most half the
total weight, as described below. Append the row.
\item Multiply the weight of each passed test by $1+\theta$.
\end{enumerate}

Choose bits from right to left. Assign each test to the \emph{last}
bit it reads. At that bit exactly one choice passes the test.
The two costs thus sum to the weight of this group. Take the
cheaper bit, breaking ties toward zero. We pass at most half the
weight in each group, hence at most half overall.

On two bits the first row is $00$. Now tests asking for zero cost
more. On the right only $v=01$ is settled, so we choose one.
On the left $10$ and $11$ favor opposite choices equally, giving
the row $01$.

Each step multiplies the total weight by at most $1+\theta/2$.
After $J=4(w+1)/\theta^2$ steps, any test with $H$ successes satisfies
\[
          (1+\theta)^H \le 2^{w+1}(1+\theta/2)^J .
\]
Taking natural logs and using $x/(1+x)\le\ln(1+x)\le x$ gives
$H/J\le (1+\theta)(1/2+\theta/4)\le 1/2+\theta$.
With $q=1/\theta$ we can multiply passed weights by $q+1$ and all
others by $q$. Comparisons stay exact with $O(J\log(q+1))$ bits.
Each test is charged to one bit and updated once per row.
This costs $\SO(2^w)\le\SO(n^{1/4})$ for the piece.

\paragraph{The whole word.}
Take every concatenation of one listed row per piece. The list
still has polylogarithmic size. For a nonzero word, fix the rows
outside a piece where it is nonzero. Their contribution can only
flip the desired answer. Thus either answer still occurs on at
most $1/2+\theta$ of the list.

Since $2\theta(2^b-1)\le1/m$, the joint bound in
Section~\ref{sec:parity} follows. The construction takes
$\SO(n^{1/4})$ time in total.

\subsection{Full XOR convolution by counting marked subsets}\label{sec:full}

Identify a binary word with its set of one bits. For histograms
$a,b$ on subsets of $[d]$, we want
\[
            f(S)=\sum_{X\triangle Y=S} a(X)b(Y).
\]
It is easier to ask whether the symmetric difference \emph{contains}
a specified set $T$. We can recover exact answers from these totals.

\paragraph{One cancellation per unwanted bit.}
Mark a subset $I$ of $X$ and a subset $J$ of $Y$. Require $I\cup J=T$.
Give a position marked twice weight $-2$ and a position marked once
weight $1$. For a bit of $T$ the total over its possible marks is
\[
 \underbrace{0}_{\text{absent on both sides}},\qquad
 \underbrace{1}_{\text{present on one side}},\qquad
 \underbrace{1+1-2=0}_{\text{present on both sides}} .
\]
For example, with $X=\{1,2\}$, $Y=\{2,3\}$ and $T=\{1,3\}$,
both marks are forced. Adding $2$ to $T$ gives exactly the
cancellation on the right.

Choices on different bits are independent. If $C_k(T)$ counts mark
pairs of total size $k$ and union $T$, weighted by $a(X)b(Y)$ alone,
then $k-|T|$ bits were marked twice. Consequently
\[
                \sum_{k=|T|}^{2|T|}(-2)^{k-|T|}C_k(T)
                       =\sum_{S\supseteq T} f(S).
\]

\paragraph{How do we count the marks?}
For each set $U$ count left markings of size $i$ inside $U$,
and right markings of size $j$ inside $U$. Their totals are
\[
 F_i(U)=\sum_X a(X)\binom{|X\cap U|}{i},\qquad
 G_j(U)=\sum_Y b(Y)\binom{|Y\cap U|}{j}.
\]
Start each $X$ at weight $a(X)$ with zero marks. Replace its bits by
those of $U$, one position at a time. From each state we may write
either bit unmarked. If both the old and new bit are one, we may
also mark it, increasing the mark count by one. Add weights at equal
states. A state records only the new prefix, the old suffix and
the number of marks, giving at most $(d+1)2^d$ states per step.
This computes $F$ and, with the other input, $G$.

A pair of markings inside $U$ has a unique union. Hence
\[
       M_k(U):=\sum_{i+j=k}F_i(U)G_j(U)=\sum_{T\subseteq U}C_k(T).
\]
Invert these subset sums, apply the double-mark weights, then
invert the superset sums above. For a subset sum, pass through
the bits in turn, adding to each set containing the bit the entry
with that bit removed. Subtraction undoes a pass. Reversing
containment gives the superset operation. This is ranked subset
counting as in Bj\"orklund et al.~\cite[Section~2.3]{bhkk}.
There are $O((d+1)^2 2^d)$ arithmetic operations. The number of
summands and the absolute factors are at most $2^{O(d)}$, so
intermediate entries need only $O(d+1)$ extra bits beyond the
input product size. This bound holds for signed weights as well.

\subsection{The same counts give Walsh convolution}\label{sec:walsh}

A Walsh coefficient is itself a signed count. Fix $U\subseteq[d]$.
Add $a(X)$ if $X$ meets $U$ in an even number of positions and
subtract $a(X)$ otherwise. This gives
\[
                  \widehat a(U)=\sum_X a(X)(-1)^{|X\cap U|}.
\]
We can get exactly this sign by giving each mark in Appendix~\ref{sec:full} weight $-2$.

\paragraph{One bit, two orders of summation.}
Take $X=Y=U=\{1\}$ with unit weights. On each side the choices
to leave the bit unmarked or mark it weigh $1-2=-1$. We can
multiply these signed counts, or group the four choices by their union.
\[
  (1-2)^2
  =\underbrace{1}_{\text{empty union}}
   +\underbrace{(-2)+(-2)+4}_{\text{union }\{1\}}
  =1+(-2)\underbrace{(1+1-2)}_{\text{double-mark cancellation}} .
\]
The factor $-2$ accounts for covering the bit once. The remaining
$1+1-2=0$ says exactly that the XOR omits this bit.

\paragraph{Combine sizes first.}
For a fixed $X$ we have the same two choices at each position of
$X\cap U$. Thus the table $F_i(U)$ by number of marks satisfies
\[
 \sum_i(-2)^iF_i(U)
 =\sum_X a(X)\sum_{I\subseteq X\cap U}(-2)^{|I|}
 =\sum_X a(X)(1-2)^{|X\cap U|}=\widehat a(U).
\]
Thus evaluating $\sum_i F_i(U)t^i$ at $t=-2$ gives a Walsh
coefficient. Applying the same rule on the right and grouping
by $k=i+j$ gives
\[
 \widehat a(U)\widehat b(U)
   =\sum_{i,j}(-2)^{i+j}F_i(U)G_j(U)
   =\sum_k(-2)^k M_k(U).
\]

\paragraph{Recover the union first.}
For union $T$, each covered position contributes a factor $-2$
and each of the $k-|T|$ double marks contributes another $-2$. Thus
\[
\begin{aligned}
 \sum_k(-2)^k M_k(U)
 &=\sum_{T\subseteq U}(-2)^{|T|}
       \underbrace{\sum_{k=|T|}^{2|T|}(-2)^{k-|T|}C_k(T)}
                  _{\displaystyle\sum_{S\supseteq T} f(S)}\\
 &=\sum_S f(S)\sum_{T\subseteq S\cap U}(-2)^{|T|}
   =\widehat f(U).
\end{aligned}
\]
This proves $\widehat f(U)=\widehat a(U)\widehat b(U)$ directly from the markings.

\paragraph{What do we actually compute?}
The Walsh algorithm multiplies one signed count per side at each
$U$ and applies the inverse Walsh transform. We multiply counts
for each pair of sizes and recover $C_k(T)$ by inclusion--exclusion.
Only then do we cancel double marks, using shifts and signs to
apply their weights. Both calculations use cancellation. Only the
first forms the Walsh transforms of the input histograms.

Both take $\SO(2^d)$ time. The exponent saving comes from counting
on a short projection and finding its errors efficiently
(Section~\ref{sec:project-rows}).

\subsection{Full convolution for integer digits}\label{sec:prime-full}

For integer addition the histograms $a,b$ are on $\Fp^d$ with $p$
an odd prime. We use a direct count to compute
$f(z)=\sum_{x+y=z}a(x)b(y)$.

\paragraph{A cancellation in one coordinate.}
Choose a row $c\in\Fp^d$. Give a pair $(x,y)$ one vote at $z$ if
$c\cdot(x+y-z)=0$, minus one vote if this residue is $1$, and zero
otherwise. A true pair votes one for every row. A false pair has a
nonzero discrepancy in some coordinate. Keeping the other coefficients
fixed and varying this one visits each residue once, so its votes
cancel. For example, modulo three a nonzero discrepancy in one digit gives one vote of each sign and one zero as its coefficient varies.

\paragraph{What does a single row tell us?}
For each row keep just $p$ counters on each side,
\[
 A_c(i)=\sum_{c\cdot x=i}a(x),\qquad B_c(j)=\sum_{c\cdot y=j}b(y).
\]
Multiply by trying all $p^2$ residue pairs and adding their products
to the counter for $i+j$. Call the result $C_c$. Our vote count says
\[
     p^d f(z)=\sum_{c\in\Fp^d}\big(C_c(c\cdot z)-C_c(c\cdot z+1)\big).
\]

\paragraph{How do we avoid a loop over all $(c,z)$?}
There are $p^d$ rows and $p^d$ outputs. Even one lookup per row
for each output would take $p^{2d}$ steps. Instead we replace
one letter at a time. After we have used a letter, all we need
from it is its contribution to the running dot product. We can
add together all records with the same remaining letters, the
same replacement letters and the same running residue.
\begin{enumerate}
\item Start with $a(x)$ at $(x,0)$. Replace $x_1$ by all possible
$c_1$, adding $c_1x_1$ to the residue. Merge equal states by addition.
After $j$ steps a state consists of
\[
       (c_1,\ldots,c_j,x_{j+1},\ldots,x_d)\quad\text{and}\quad
       c_1x_1+\cdots+c_jx_j\pmod p.
\]
At the end we have $A_c(i)$. Do the same for $b$ and form $C_c$.
\item Start with $C_c(i)$ at $(c,i)$. Replace each $c_j$ in turn by
all possible $z_j$, now \emph{subtracting} $c_jz_j$ from the residue.
At each $z$, subtract counter one from counter zero and divide by $p^d$.
\end{enumerate}
Each pass has at most $p^{d+1}$ states and at most $p$ transitions
per state. This costs $O_p((d+1)p^d)$ arithmetic operations for
every fixed odd prime. All counts have magnitude at most
$(1+\|a\|_\infty)(1+\|b\|_\infty)p^{O(d+1)}$. The final division is
exact even for signed data. This is character orthogonality in
counting form.

\section{Listing solutions}\label{app:listing}

In 5-XOR we could afford $n^{.596}$ work for each of $O(n^{2.2})$
projection errors. Suppose instead we want all solutions and there
are $n^{5/2}$ distinct matching triples of values. Paying the same
rate would cost $n^{3.096}$. We can reduce the cost per triple by
sharing the search for left values across many positive requests.

Partition $2h-1$ lists of length at most $n$ into groups of sizes
$1,h-1,h-1$. Form each sum by choosing one entry from every list
in its group. Negate the sums in the third group. For binary words
use XOR throughout. Write $T_v$ for
the number of distinct triples of group values satisfying $x+y=z$
and $T$ for the number of corresponding tuples of original positions.

\begin{theorem}\label{thm:listing}
For five lists of $O(\log n)$-bit words, a deterministic algorithm
lists all zero-XOR tuples in $O(n^{2.997}+T_v n^{0.09}+T)$ time.
For every sufficiently small fixed $\eps>0$, a second deterministic
listing bound is
\[
            O\big(n^{h-\Omega_h(\eps/\log(2/\eps))}
                       +T_v n^\eps+T\big).
\]
This bound holds for XOR on $O(\log n)$-bit words with $h=2,3$
and for addition of polynomially bounded integers with every
fixed $h\ge2$.
\end{theorem}

We apply the detection algorithm of Section~\ref{sec:report}
directly to the grouped values, skipping the projection. For
integers we use the carry vectors of~\eqref{eq:carries}. Each
matching value triple determines a unique carry vector. As before,
we retain one input record per distinct value and store its
positions. We will strengthen the guarantee on the positive
requests and replace the search inside them.

\subsection{Bounding the number of possible left values}

Call $x$ \emph{possible} in a requested cell if some split sequence
decodes on the left to its key. Each such sequence gives one
occurrence of $x$, even if no right input has the required right
key. Once we recover $x$, a dictionary lookup for $z-x$ tells us
whether it works.

Assume $A<H$ and choose the profile so that
\[
                  \theta=1-\frac{h(H-G)}{2H}>0 .
\]
The exponent $\theta$ controls how many left occurrences
we must recover per cell. Choose rational $\sigma',\sigma,\xi$
with $\theta<\sigma'<\sigma$ and $0<\xi<1$. We will bound the
number of occurrences by $\lceil n^{\sigma'}\rceil$, use about
$n^\sigma$ bins per cell and reserve a fraction $\xi$ of the key
blocks for the final search. We can choose
$\eta$ and the block approximation errors as small as needed after
fixing these parameters.

\paragraph{One more product in the score.}
For a requested cell $c$ at depth $j$, let $c_X$ be the multiset of
its possible left occurrences. Add to $\Psi_j$ the term
\[
           \frac1{F_j}\sum_{c\text{ requested}}
                \Phi\big(c_X,an(S_0/P)^j\big).
\]
Unrequested cells contribute zero. At depth zero the added term is
at most $(1+1/a)^K$, so the initial total is at most $4+o(1)$.

For any possible child, a choice with $k$ occupied slots in its
parent uses $k$ independent left vectors by~\eqref{eq:moment}.
Each of at most $S_0^k$ split choices prescribes their $k$ responses.
With the same factor $\chi$ as in Section~\ref{sec:report}, the
expected multiplier, including the scale change, is at most
\[
                  S_0^k\cdot\chi P^{-k}\cdot(P/S_0)^k=\chi .
\]
The induction from Section~\ref{sec:report} therefore still bounds
the score by $20$, since $(4+o(1))e<20$ for large $n$. To compute
this term use the restricted left inputs and take the right table
identically one on $\mathcal S^j$ in Lemma~\ref{lem:selected}.
This counts each compatible split once per left value, within the
same detection bound.

At depth $s$, Lemma~\ref{lem:cell} and the choice of $K$ bound the
number of distinct possible left values in any requested cell by
\[
                    p^{K-1}+a^2 n(S_0/P)^s .
\]
For fixed $x$ its key and the output key determine the right key.
Thus $x$ occurs at most $C^s\le a$ times. The exponent of the
unscaled count comes from
\[
 1+h\frac{\log(S_0/P)}{\log N_0}
       =1+h\frac{G-J/2}{H}+O(\log\ell/\ell)
       =\theta+O(\log\ell/\ell).
\]
Rounding $s$ adds $o(1)$ to the exponent of $n(S_0/P)^s$.
Choose $3\eta$ and the block error together below $\sigma'-\theta$.
For large $n$ each requested cell now has at most
$b=\lceil n^{\sigma'}\rceil$ left occurrences, including all
representations.

\subsection{Recovering many values in one round}

There are at most $aT_v$ positive cells, since each contains a
matching triple and each triple has at most $a$ representations.
If there are none, stop. In each remaining cell we want to recover
all possible left values from counts alone.

\paragraph{When does a bin reveal its contents?}
In a bin with $010,010,011$, only the last bit has positive
counts for both symbols. Reading this bit splits the bin into
two occurrences of $010$ and one of $011$. Now in each nonempty bin
exactly one symbol has positive count at every coordinate. This
criterion is necessary and sufficient for the bin to contain just
one distinct value. Reading those symbols gives the value, and the
bin size gives its multiplicity.

\paragraph{Choosing one map for all cells.}
At the start of a round all unresolved occurrences in a positive
cell belong to one bin. A common list of $m=\lceil\sigma\log_p n\rceil$
linear rows partitions them by response into $q=p^m$ possible bins
per cell. The algorithm chooses these rows one at a time. For each
candidate it sums the squares of the new bin sizes over all cells
and keeps a row minimizing this sum. The next subsection shows how
to compute these sizes without seeing the individual occurrences.

A square counts ordered pairs of occurrences in the same bin.
Occurrences of the same value always stay together, so their
contribution is independent of the candidate. We therefore minimize
the number of pairs of different values left together. Such a pair
stays together only if the new row vanishes on its nonzero
difference. As in Section~\ref{sec:one-test}, use the order-one
list with accuracy parameter $m$ from Lemma~\ref{lem:parity} for
XOR or Lemma~\ref{lem:menu} for integers. At most a fraction
$(1+1/m)/p$ of the candidates keep the pair together.

Let $W_{\rm rem}>0$ be the number of unresolved occurrences at the
start of a round. There are at most $bW_{\rm rem}$ ordered pairs in
common cells. At each row the minimum is at most the average over
candidates. After $m$ rows the number of unequal pairs still together
is at most
\[
 bW_{\rm rem}\left(\frac{1+1/m}{p}\right)^m
       \le\frac{ebW_{\rm rem}}q<\frac{W_{\rm rem}}2
\]
for large $n$, since $\sigma>\sigma'$. This bound is over all cells
together, which is why a common map suffices.

The algorithm reads every bin containing a single distinct value
and resolves all its occurrences in that cell. Each unresolved
occurrence is the first member of at least one surviving ordered
pair with a different value. Thus fewer than half remain. The next
round chooses a fresh map. Since initially $W_{\rm rem}\le aT_vb$
is polynomial in $n$, after $O(\log n)$ rounds no unresolved
occurrence remains.

\subsection{Computing the histograms}

\paragraph{Removing the values recovered in earlier rounds.}
For a trial map and one bin, restrict $X$ to inputs with the
corresponding response. To read the final bins also restrict one
coordinate to one symbol at a time. These restrictions depend only
on $x$. First count all original left occurrences satisfying them
in each positive cell.

A value may already be resolved in one cell and still be unknown
in another. Each cell therefore keeps its own list of recovered
values and their multiplicities. Every occurrence of a given $x$
in this cell goes to the same bin and passes the same symbol tests.
Once the original histograms are ready, one scan of this cell's
list suffices to subtract each known multiplicity from its bin
and the corresponding symbol counts. This gives the unresolved
histograms without reconstructing any splits. Each list has length
at most $b\le q$.

\paragraph{Sharing the first blocks.}
Group positive cells by their sequence of local table indices.
For one sequence and one restriction, fill a table on
$\mathcal S^s$ from the histogram of the restricted left keys. In a single block,
output $w$ asks us to sum over the $S_0$ words $u\in\mathcal S$
with $w-u\in\mathcal S$. Each such local summation costs constant
time for fixed $\ell$.

Apply these summations to the first $j=\lfloor(1-\xi)s\rfloor$
blocks in turn. Each pass replaces a source block with
$M=|\mathcal S|$ choices by an output block with $N_0$ choices.
Since $A<H$, we have $M<N_0$ for large $\ell$. The largest table
therefore has $N_0^j M^{s-j}$ entries. For each positive cell
the algorithm enumerates the remaining splits and reads
$S_0^{s-j}$ entries.

Each trial at row $i$ uses $p^i\le q$ restrictions, including trials
we reject. Reading the final bins takes $q(1+pD)$ restrictions.
There are only polylogarithmically many rounds, rows and candidates.
All histograms and subtractions together cost
\[
             \SO\left(qf^s(n+N_0^jM^{s-j})
                           +qaT_vS_0^{s-j}\right).
\]
The second term also covers reading bins and checking $z-x$ in the
right dictionary. Every solution occurs in a positive cell, and a
successful lookup always gives a solution, possibly represented
elsewhere. Sort and deduplicate the value triples before expanding
their position lists in $O(T)$ additional time.

\paragraph{The three costs.}
We have $hA/H>hJ/(2H)>h-1\ge1$ by $2A>J$ and $\theta>0$. Thus even
the initial source table pays for scans and row list construction.
Since $q$ has exponent $\sigma$ and $s$ is about $h\log n/\log N_0$,
the table size contributes $h(1-\xi+\xi A/H)$ and the remaining
splits contribute $\xi hG/H$ in the limit. Using $f^s\le a$ and
taking $\eta$ and the block errors small enough for any fixed
$\eps_0>0$ gives total time
\begin{equation}\label{eq:listing}
 O\left(n^{D_h+\nu+\eps_0}
     +n^{\sigma+h(1-\xi+\xi A/H)+\eps_0}
     +T_v n^{\sigma+\xi hG/H+\eps_0}+T\right).
\end{equation}
The first term pays for detection, the second for preparing tables
and the third for reading them. Take $\nu=0$ for XOR.

\paragraph{Five lists under XOR.}
Take $\rho=\Pr(W=1)=.325$ and $\kappa=.324$. This gives
$.03586<\theta<.03587$. Choose $\sigma=.037$ and $\xi=.047$.
Rational bounds on the logarithms give
$3A/H<2.111350$ and the following upper bounds before slack,
\[
 \begin{aligned}
 3B/H &< 2.996512, &
 3-\theta+3Q/H &< 2.996398,\\
 \sigma+3(1-\xi+\xi A/H)&< 2.995234, &
 \sigma+3\xi G/H &< 0.087372 .
 \end{aligned}
\]
The strict margins in~\eqref{eq:listing} give $2.997$ for the
initial exponent and $.09$ per matching value triple.

\subsection{Trading preparation for recovery}

We prove the second bound of Theorem~\ref{thm:listing}. For $h\ge3$
the aim is to make $\theta$ arbitrarily small and positive while
keeping $1-A/H\ge\lambda>0$ for a constant depending only on $h$.
To see why, take $5\theta<h\lambda$ and choose rational parameters
with
\[
            \theta<\sigma'<\sigma<2\theta,\qquad
            4\theta<h\lambda\xi<5\theta .
\]
The bins cost less than $2\theta$ in the exponent. Deferring the
last $\xi$ fraction of blocks saves at least $h\lambda\xi>4\theta$
in preparation. The exponent per triple is below
$(2+5/\lambda)\theta$ before slack since $G<H$.

\paragraph{Choosing two blocks.}
The equation $\theta=0$ is equivalent to $G/H=1-2/h$.
For the first block take a binary digit with density $\rho=1/4$.
Then $G=\rho$, $H=H_2(\rho)$ and $A=H_2(\rho/2)<H$, with
$G/H<1/3\le1-2/h$. For the second block we need $G/H>1-2/h$
and $A<H$. For 5-XOR take binary density $1/3$. Its entropy
is below one, so $G/H>1/3$, and $H_2(1/6)<H_2(1/3)$. Use $p=2$
for both blocks. For integers take the tilted law from
Section~\ref{sec:rates}, measuring its rates in bits, and use
one sufficiently large prime for both blocks.

Concatenate the two blocks in fixed positive rational proportions,
taking each length divisible by its joint frequency denominators.
The rates $H,G,A$ are the corresponding weighted averages. Varying
the proportions brings $\theta$ arbitrarily close to zero from
above. Both laws satisfy $A\le(1-\lambda)H$ with a common
$\lambda>0$, so the same holds for their mixture.

The parameters $N_0,S_0,M,P,f,C$ multiply. In particular,
$N_0S_0\le P^2<p^4N_0S_0$ and $\log(fC)=O_{p,h}(\sqrt\ell)$ for
total length $\ell$. Replace $p^2$ by $p^4$ in the repetition
budget. Count splits and perform summations separately in the two
parts of each block.

\paragraph{Paying for detection.}
To bound the downward closure, assign digit $i$ at a position
with law $\pi$ the cost $-\log(\pi_i/\pi_0)$. This is linear in $i$
with slope at least some $b_h>0$ for either law. Let the cutoff
$\kappa$ be the mean cost per digit of a request minus $d>0$.
Each length-$L$ request has product probability $2^{-LH}$.
Reducing its total cost by at least $Ld$ multiplies this
probability by at least $2^{Ld}$.
Thus every inexpensive word has probability at
least $2^{-L(H-d)}$. For an expensive subword the total digit
deficit is at most $Ld/b_h$. The number of nonnegative deficit
vectors with that sum or less is
$\binom{L+\lfloor Ld/b_h\rfloor}{L}$. Thus
Lemma~\ref{lem:selected} applies with $B\le H-d$ and
$Q=O_h(d\log(2/d))$.

Take $d=c\theta/\log(2/\theta)$ with $c$ small enough that
$hQ/H<\theta/2$. The shared cost saves at least $hd/H$ in the
exponent. The request exponent is $h-\theta+hQ/H<h-\theta/2$.
Choose $\theta$ between two sufficiently small positive constant
multiples of $\eps$ so that $(2+5/\lambda)\theta<\eps/2$. Taking
$\eps_0,\nu$ small compared with $d$ in~\eqref{eq:listing} gives
the claimed tradeoff.

\paragraph{Three lists for either operation.}
Here it suffices to apply Theorem~\ref{thm:report} directly. Take
a small binary density $\rho$ and $\kappa=(1-c)\rho$ for fixed
$0<c<1/2$ with $H_2(c)<1/4$. Then $B=H_2((1-c)\rho)$ and
$Q=\rho H_2(c)$ by Section~\ref{sec:rates}. Since
$H_2(\rho)=\rho\log(e/\rho)+O(\rho^2)$, we have $B/H\to1-c$
as $\rho\to0$. Choose rational $\rho$ so that
$\theta=\rho/H$ lies between two sufficiently small positive constant
multiples of $\eps$. Then $2Q/H<\theta/2$ and $2G/J<2\theta$.
The first inequality leaves a saving of at least $\theta/2$ in
the request exponent. The second keeps the recovery exponent below
$\eps$ with room for slack. This proves the second bound.

\section{Uniform bounds as the number of lists grows}\label{app:growing}

Theorem~\ref{lem:index} holds for each fixed $h$. In that
setting a query takes $O(n^{3/4})$ time for integer sums and
$O(n^{5/8})$ for XOR. If $h$ grows with $n$, the constants in
those bounds may grow too. We give a single time bound for both
operations that tracks the dependence on $h$.

Where could the construction lose its saving? In
Section~\ref{sec:index}, computing one score involves a sum
over all changes of basis of order $K$. Both $K$ and the field
size can now grow. Even writing down these matrices can take
more time than we have to spare. A collision count will give
us a shorter list of maps that suffices for every score.

The second difficulty comes from rounding. The cost of testing
a row depends on the number of key prefixes already present.
We can afford a longer list of candidates at the start than
at the end. We therefore try the most expensive rows first.

\begin{theorem}\label{thm:uniform-index}
Let $N=\log n$, $H_*\ge2$ be an integer, $L_*=\lceil\log(16H_*)\rceil$
and $h$ an integer with $2\le h\le8H_*$. Suppose
\[
 \begin{array}{ll}
 H_*^3L_*^2=o(N) & \text{for XOR},\\
 H_*^4L_*^2=o(N) & \text{for integer addition}.
 \end{array}
\]
Let $|X||Y|\le n^h$ and $\max(|X|,|Y|)\le n^{h-1}$. Allow $O(H_*N)$-bit
keys and targets and signed weights of $(H_*N)^{O(1)}$ bits.
With $L_h=\lceil\log(16h)\rceil$ and $\delta=1/(2^{17}hL_h)$,
deterministic construction and space are $n^{h-\delta+o(\delta)}$.
Each adaptive target takes $O(n^{0.8})$ worst-case time for the exact
weighted pair count. We use random access with $O(H_*N)$-bit addresses
and charge for multiword arithmetic.
\end{theorem}

Use the conventions of Section~\ref{sec:index} for empty inputs
and targets outside the possible range. Handle $n=1$ directly.
Retain the parameters
\[
 V=h-\tfrac12-\delta,\qquad K=\lceil4h/\delta\rceil,\qquad
 R=2^{\lceil N/4\rceil},\qquad S=\lceil n^{7\delta/4}\rceil .
\]
Put $\sigma=\delta N$. Relative to the $2^{hN}$ possible pairs
we must save a factor $2^{\sigma-o(\sigma)}$. Thus a construction
costing $2^{hN-\sigma}$ can absorb overhead $2^{o(\sigma)}$.
Since $1/\delta=O(H_*L_*)$, the growth assumptions imply
\[
  H_*^2 L_*=o(\sigma)\quad\text{for XOR},\qquad
  H_*^3 L_*=o(\sigma)\quad\text{for integers}.
\]
These estimates are uniform in $h$. In particular, every polynomial
in $H_*N$ fits in the allowed overhead.

\subsection{Counting collisions to shorten the list of maps}

In Lemma~\ref{lem:index-cells} the maps serve two purposes.
First, each tuple counted in~\eqref{eq:index-score} must have
independent sums. Any linear map sending these sums to the $K$
unit vectors guarantees this. Second, a large cell must contribute
many tuples. Previously we used a separate map for each independent
tuple to prove this. A single map suffices for a cell if it sends
many of its distinct sums to each unit vector. We construct a
common list containing such a map for each large cell.

\paragraph{The field for the score.}
Take $p_0=2$ for XOR and pad the words to a common width. For
integers let $C$ be a fixed integer bounding the constant in the
$O(H_*N)$ input width. Choose radix $F=2^{16(CH_*+2)}$, so the
translated sums need at most $N/16+O(1)$ digits. The prime count in
Section~\ref{sec:index} lets us find a prime $2F<p_0\le(2F)^2$
by trial division. Thus even before carrying, each digit sum is
less than $p_0$.

Let $D$ be the dimension of the sum vectors over $\mathbb F_{p_0}$
and put $b=p_0^K$, the number of possible images of a sum under
a map to $\mathbb F_{p_0}^K$. In either case
\[
                 \log b=K\log p_0=o(\sigma).
\]
Indeed $K=O(H_*^2L_*)$. For integers the additional factor
$\log p_0=O(H_*)$ explains the stronger growth assumption.

\paragraph{A map that fills every image class.}
Apply Lemma~\ref{lem:menu} over $\mathbb F_{p_0}$ in dimension
$KD$, with order $K$ and accuracy parameter $16b$. Reshape each
row into a $K$-by-$D$ matrix $T$. The resulting list $\mathcal T$
has size $2^{o(\sigma)}$ by the bound on $\log b$. For a nonzero
vector $v$, the $K$ entries of $Tv$ are responses of the original
row to $K$ vectors, each supported on a different group of
$D$ coordinates and equal to $v$ there. They are independent, so
\[
                 \Pr_T[Tv=0]\le 1/b+1/(16b^2).
\]

Fix a cell with $s$ distinct sums. Write $d_y$ for the number of
these sums with image $y$ under $T$. The sum $\sum_y d_y^2$ counts
ordered collisions. The $s$ diagonal pairs always collide. Each
other pair collides only when $T$ kills its nonzero difference.
Subtracting the contribution of a perfectly even distribution gives
\[
 \E_T\sum_y(d_y-s/b)^2
   =\E_T\sum_y d_y^2-s^2/b
   \le s+s^2/(16b^2).
\]
For $s\ge16b^2$ the right side is less than $(s/(2b))^2$.
A single class with fewer than $s/(2b)$ sums would exceed this
bound on its own. Hence some $T$ gives at least $s/(2b)$ distinct
sums in every class, including each unit vector class.

Let $m$ denote the number of rows of the final key. Each distinct
sum has at least one representing pair, so this map contributes
at least $(s/(2b))^K$ to $P_m$. Combining the two ranges of $s$,
we obtain for every final cell
\[
                    s\le\max\{16b^2,\,2bP_m^{1/K}\}.
\]
The algorithm never identifies the map that gives this bound.
It computes the score for the whole list. For each map and group
pair it uses at most $Kb$ restricted convolutions on the current
prefix, one for each unit vector and possible left response.

\paragraph{How much can rounding cost?}
At row $i$ write $B_i$ for the number of shifts. We seek a list
on which a counted tuple can reach any prescribed child on at
most a fraction $(1+1/m)(a_i/B_i)^K$ of the rows. The loss $a_i$
allows for rounding. With $U=\prod_{i=1}^m B_i$, the proof
of~\eqref{eq:index-survival} gives
\[
 2bP_m^{1/K}\le
  2b\cdot(e|\mathcal T| R^2U)^{1/K}
       \cdot\frac{4n^h}{R^2U}\cdot\prod_{i=1}^m a_i .
\]
The bound $4n^h/R^2$ on the number of pairs in each initial cell
still follows from the two list size hypotheses. It suffices to arrange
\begin{equation}\label{eq:uniform-budget}
    \log U=VN+o(\sigma),\qquad
    \sum_{i=1}^m\log a_i\le (15/32)\sigma+O(1).
\end{equation}
Indeed $\log(R^2U)=hN-\sigma+o(\sigma)$ and $hN/K\le\sigma/4$.
The small-cell bound $16b^2$ has logarithm $o(\sigma)$. For the
remaining cells we get
\[
 \log s\le
 \underbrace{\sigma}_{\text{average load}}
 +\underbrace{\sigma/4}_{\text{maximum over cells}}
 +\underbrace{15\sigma/32}_{\text{rounding}}
 +o(\sigma)<7\sigma/4 .
\]
Thus every cell has at most $S$ distinct sums.

\paragraph{XOR.}
Take $m=12L_h\lceil VN/(12L_h)\rceil$ bits. Here $B_i=2$ and
$a_i=1$ meet~\eqref{eq:uniform-budget}. Lemma~\ref{lem:menu}
with order $K$ and accuracy parameter $m$ gives the required row
estimate. The list size and construction time are $2^{o(\sigma)}$
since $\log m+\log D+K=o(\sigma)$. Every prefix table has at
most $R^2U$ entries, and even scanning the sources for each trial
fits within $R^2U\,2^{o(\sigma)}$ total time. The scores have
$O(KhN+\log|\mathcal T|)$ bits.

\subsection{Choosing the most expensive integer rows first}

If $t$ bits of the key remain after the next row, its prefix table
has only $R^2U/2^t$ entries. We can try $2^t$ rows for the cost of
one pass over the final table. This favors many bins in the first
coordinates, where we can afford a long list of trial rows.
Toward the end we must shorten the lists. We will do this by
reducing the number of bins in two steps.

\paragraph{The schedule.}
Within this subsection, $B_j$ refers to the common number of bins
in group $j$ of rows, for $j=1,2,3$. Use the product of the first
$t_j$ primes in $[2^{4L_h},2^{6L_h}]$ as $B_j$.
Give this group $V_jN$ bits of the key and take
$m_j=2\lceil V_jN/(2\log B_j)\rceil$ rows, again pairing equal
cyclic factors. Choose the parameters as follows.
\[
\begin{array}{c|ccc}
 j&t_j&V_j&\text{upper bound on }m_j\\ \hline
 1&2^{18}h^2&V-1/8-1/(8L_h)&\sigma/8+2\\
 2&2^{18}h&1/8&\sigma/64+2\\
 3&2^{18}\lceil h/L_h\rceil&1/(8L_h)&\sigma/64+2
\end{array}
\]
The last column follows from $4L_ht_j\le\log B_j\le6L_ht_j$
by dividing each target length by $4L_ht_j$ and adding two.
Rounding up to even lengths gives
\[
 m=\sum_jm_j\le5\sigma/32+6,\qquad
 \log U=\sum_j m_j\log B_j=VN+O(h^2L_h)=VN+o(\sigma).
\]
Thus even a loss of eight per row meets~\eqref{eq:uniform-budget},
since $3m\le15\sigma/32+18$.

\paragraph{Why use two fields?}
The small field makes $b=p_0^K$ affordable, but rounding needs
room for $B_1$ bins. Keep $p_0$ for computing the score. For
rounding use a prime $p$ with $M_0<p\le M_0^2$, where
$M_0=\max\{3B_1,K!(2F)^K\}$. To see that independence survives,
take a tuple counted by the product. Its column matrix has a
$K$-row minor nonzero modulo $p_0$. Over the integers its determinant
is nonzero and has absolute value at most $K!(2F)^K$ by the digit
bound. It remains nonzero modulo $p$, so the tuple is independent
over $\mathbb F_p$ as well. Trial division finds $p$ within cost
$2^{o(\sigma)}$ since
\[
      \log M_0=O(h^2L_h+K(H_*+\log K))=o(\sigma).
\]

\paragraph{A list for intervals of responses.}
Fix a row in group $j$ and write $B=B_j$. Applying
Lemma~\ref{lem:menu} to every exact response pattern would require
a list of size polynomial in $p^K$, even when $B$ is small.
By~\eqref{eq:round}, a counted tuple can enter a given child only
if each of its $K$ responses lies in a prescribed cyclic interval
of length $2p/B$. To bound this event we need only
$\ell=\lceil B/4\rceil$ frequencies per sum.

Take $Q$ to be the least power of $p$ at least $Dm\ell^K$. Compose
the remainders of Lemma~\ref{lem:remainders} with all dot products
to obtain $Q^2$ rows. To analyze the resulting list, let $r$
be a uniform list entry and write
$\omega^y=\exp(2\pi\mathrm i y/p)$ for real $y$. For $v\ne0$,
\[
                      |\E_r\,\omega^{r\cdot v}|\le D/Q .
\]
Indeed, for each nonzero remainder of $v$ the dot product is
uniform, so the roots of unity cancel. Only zero remainders can
contribute. We use these phases only in the analysis.

\paragraph{Bounding the probability of all $K$ intervals.}
For an interval centered at $\xi$ put
\[
            A_\xi(x)=\ell^{-1}\sum_{a=0}^{\ell-1}\omega^{a(x-\xi)} .
\]
For $x$ in the interval there is a representative within $p/B$
of $\xi$. The phases lie on an arc of length at most
$2\pi(\ell-1)/B\le\pi/2$. After a common rotation centering the arc
at angle zero, each phase has real part at least $1/\sqrt2$.
The rotation preserves the magnitude of the sum. It follows that
$2|A_\xi(x)|^2$ is at least one throughout the interval and
nonnegative everywhere else.

For independent sum vectors $v_1,\ldots,v_K$ and centers
$\xi_1,\ldots,\xi_K$, the product of the squared magnitudes at
$x_i=r\cdot v_i$ is an average. Each term corresponds to two
frequency lists $c,c'\in\{0,\ldots,\ell-1\}^K$. The fraction
$\ell^{-K}$ with $c=c'$ contributes one per term. Each remaining
term is a fixed phase times $\omega^{r\cdot v}$ for
$v=\sum_i(c_i-c'_i)v_i$. Since $\ell<p$ and the vectors are
independent, $v$ is nonzero. Thus the expectation of such a term
has magnitude at most $D/Q$, giving
\[
 \Pr[\text{all intervals}]\le
 2^K\E_r\prod_i |A_{\xi_i}(r\cdot v_i)|^2
 \le 2^K(\ell^{-K}+D/Q)
 \le (1+1/m)(8/B)^K .
\]
The last step uses $D/Q\le\ell^{-K}/m$ and $2/\ell\le8/B$.
This proves the row estimate with loss eight. As in
Section~\ref{sec:index}, the algorithm tries the entire list and
keeps a row minimizing the new score.

\paragraph{Paying for the trials.}
Since $Q<pDm\ell^K$, the list in group $j$ has
$\log(Q^2)=O(K\log B_j)+o(\sigma)$. Generating it takes time
polynomial in $Q,D,\log p$. Compare the first term to the key
bits that remain even at the end of the group.
\[
\begin{array}{c|ccc}
 j&\log B_j&K\log B_j&\text{remaining bits, at least}\\ \hline
 1&O(h^2L_h)&O(h^4L_h^2)=o(N)&N/8\\
 2&O(hL_h)&O(h^3L_h^2)=o(N/L_h)&N/(8L_h)\\
 3&O(h+L_h)&O(h^3L_h)=o(\sigma)&0
\end{array}
\]
The middle estimate follows from
$h^3L_h^3=O(H_*^4L_*^2)$, since $L_h=O(h)$. In the first two
groups the reduced prefix table size pays for every trial. In the
last group the list itself costs $2^{o(\sigma)}$.

Even a fresh scan per trial fits because
$R(|X|+|Y|)=O(n^{h-3/4})$ and the longest list has size $2^{o(N)}$.
The maps, restrictions and number of rows to choose add a factor
$2^{o(\sigma)}$. Reuse the lists and discard each trial table
after computing its score. The total time and space are at most
$R^2U\,2^{o(\sigma)}$.

\subsection{Uniform arithmetic and query time}

\paragraph{Returning to the small field.}
Use $\mathbb F_{p_0}$ for the equality tests, taking $Q_0$ to be
the least power of $p_0$ at least $2DS$. All wrong sums in a cell
together spoil at most $S(D-1)<Q_0/2$ maps by
Lemma~\ref{lem:remainders}. The minimum in
Lemma~\ref{lem:separate} therefore gives an exact result for every
target, including absent ones. Since $\log(p_0D)=o(\sigma)$,
the number of channels satisfies
\[
               Q_0^3=2^{(21/4+o(1))\sigma}<2^{6\sigma}.
\]
Listing the maps alone takes $Q_0\operatorname{poly}(H_*N)$ time.
Scanning both lists for all channels costs at most
$n^{h-1}2^{6\sigma+o(\sigma)}$, within budget.

\paragraph{The convolution indices.}
Theorem~\ref{thm:online} is stated for fixed site sizes. We check
its estimates and the arithmetic in its proof separately. As in
Section~\ref{sec:index}, put $\lambda=1/(18h)$ and $q=2^{12L_h}$.
For XOR, combine bits into $d=m/(12L_h)$ sites. For integers,
split each $B_j$ by the Chinese remainder theorem and pair equal
cyclic factors, giving $d=\tfrac12\sum_j t_jm_j$. Each site uses
between $8L_h$ and $12L_h$ bits. Since $V\ge12h/17$ and
$VN\le\log U\le VN+O(h^2L_h)$, this yields
\[
       \frac{hN}{17L_h}\le d\le\frac{hN}{8L_h}+O(h^2).
\]

The matrix dimensions fit because
$\lfloor\lambda d/3\rfloor\log q\le N/36+o(N)<(\log R)/8$.
For construction the term $RU$ saves a factor $R$ relative to
$R^2U$. The exponential saving in the second term also pays for
both the multiplicity and weight indices for all $Q_0^3$ channels,
since
\[
       \frac{\lambda^2d}{5\ln2}
       \ge\frac{N}{324\cdot17\cdot5hL_h\ln2}>6.25\sigma .
\]
For one entry we use $H_2(2\lambda)\le\log(9eh)/(9h)
\le 2L_h/(9h)$ to get
\[
   \log E=d\bigl(H_2(2\lambda)+2\lambda\log q\bigr)
        \le d\,\frac{14L_h}{9h}\le\frac{7N}{36}+o(N).
\]
A query visits $R^2$ group pairs. Integers require at most $2^{D-1}$
carry patterns and $2^m$ shifts per pattern. XOR uses just one
sum vector and one shift. We charge both operations for the
integer carry and shift choices and use the same bound on the
number of sites. Including all channels, the common query exponent
is at most
\[
       1/2+1/16+5\delta/32+6\delta+7/36+o(1)<0.8 .
\]
This is a convenient uniform upper bound. The separate estimates
in Theorem~\ref{lem:index} still apply at fixed $h$.

\paragraph{Translations and local operations.}
The proof in Section~\ref{app:online} uses at most $1+dq$
translations. The breakpoints are rational. Sorting them and
trying the shifts costs polynomial time in $d,q$. The extra factor
$(1+dq)^2$ in the last read and the work in the local row operations
are also polynomial in $d,q$. These costs are $2^{o(\sigma)}$
because $q=2^{12L_h}$.

\paragraph{Representing local coefficients.}
For XOR the $12L_h$ bits in a site give a normalization factor
$2^{-6L_h}$. Rational arithmetic suffices, including for prefix
convolutions with unnormalized forward transforms.

For integers all $B_j$ divide $B_1$, so a primitive root of unity
of order $B_1$ suffices for every prefix and paired transform.
Compute its cyclotomic polynomial by exact division over the
divisors of $B_1$. Each polynomial has roots of magnitude one,
so its coefficients have $O(B_1)$ bits by the expansion into
linear factors. Building the multiplication table in the power
basis takes time polynomial in $B_1$. To obtain the local
eigenbases choose independent columns of the two sign projectors.
Expand local systems into rational systems and solve by
fraction-free elimination. The determinant bound gives bit lengths
polynomial in $B_1,H_*N$.

\paragraph{Combining the coefficients.}
Use one common denominator per layer. The number of different
local coefficients is polynomial in the preceding parameters.
Each transform path has polynomial length, and the logarithm of
the number of paths is polynomial too. Each contraction has only
one bilinear step. A subsequent score product uses at most $K$
factors. Thus intermediate bit lengths stay polynomial in $H_*N$
for XOR and in $B_1,H_*N$ for integers.

In Section~\ref{sec:bit-products} the number of binary matrix
products is polynomial in the field degree and the bit length. The inner
dimension is at most $(R^{1/8})^{3/4}=R^{3/32}$, so the cited
integer product bound applies uniformly. Since $\log B_1=o(\sigma)$,
the overhead per operation remains $2^{o(\sigma)}$. This fits both
the construction and query estimates. Even storing multiword
scalars, $O(H_*N)$-bit addresses suffice.

\paragraph{Checking the bounds for finite inputs.}
We can decide when to use the construction without knowing how
fast an allowed sequence approaches its asymptotic regime.
Before generating any lists, store sorted pairs instead if
$H_*^3L_*^2>N$ for XOR or $H_*^4L_*^2>N$ for integers. This keeps
addresses within $O(H_*N)$ bits even on exceptional inputs.

Compute the rounded dimensions by comparing integer powers.
Before choosing rows, check
\[
            S\ge16b^2,\qquad q^{8\lfloor\lambda d/3\rfloor}\le R .
\]
After choosing the rows, check $S^K\ge(2b)^K P_m$. Together the
tests certify the cell bound and the matrix dimensions. If any
test fails, store all pairs sorted by sum. Along every allowed
growth sequence all tests eventually pass. This proves
Theorem~\ref{thm:uniform-index}.

\subsection{Two uses of uniformity}

For batches we take $H_*$ equal to the number of stored lists.
The $n^{h-1}$ possible complementary targets now cost at most
$O(n^{h-1}n^{0.8})=O(n^{h-1/5})$ time in total. The sharper
batch bounds of Corollary~\ref{thm:batch} assume fixed $h$.

\begin{corollary}
Taking $H_*=h$, the exact count for $2h-1$ lists of length $n$ costs
$n^h\,2^{-\Omega(N/(h\log(2h)))}$ under the corresponding growth
condition. After indexing the first $h$ lists, each batch of $h-1$
lists and a new target costs $O(n^{h-1/5})$.
\end{corollary}

\begin{proof}
Split the first $h$ lists as evenly as possible into two groups.
Form their partial sums as in Section~\ref{sec:apps}. The two
lengths satisfy the hypotheses of Theorem~\ref{thm:uniform-index}.
Partial sums have $O(hN)$ bits, and products of tuple weights have
polynomial bit length in $hN$. For each of at most $n^{h-1}$ tuples
from the new lists, query its complement and multiply by its weight.
The strict gap in the query exponent absorbs this arithmetic.
The resulting $O(n^{h-1/5})$ cost is within the construction bound,
whose saving in the exponent of two is
$\Omega(\delta N)=\Omega(N/(h\log(2h)))$.
\end{proof}

For interval queries we can now let the query exponent tend
to zero. The price is one more factor of $H_*$ in the growth
condition. To see why, recall that we choose the exponent by
changing the scale of the input. For lists of length $M$ this
reduces $\log n$ to about $(\log M)/H_*$.

\begin{corollary}
For two lists of length $M$ with $O(\log M)$-bit values, put $N_M=\log M$.
Assume $H_*^4L_*^2=o(N_M)$ for XOR or $H_*^5L_*^2=o(N_M)$ for integers.
The range index has construction time and space
$M^2 2^{-\Omega(N_M/(H_*^2\log(2H_*)))}$ and query time $O(M^{1/H_*})$
for counting and unweighted selection.
\end{corollary}

\begin{proof}
Apply~\eqref{eq:tagged-range} for each pair of dyadic levels,
taking
\[
        h=2H_*,\qquad n=\lceil M^{1/H_*}\rceil .
\]
Padding the interval trees leaves the lists unchanged. Their
lengths satisfy $M^2\le n^h$ and $M\le n^{h-1}$, and the tagged
values have $O(N_M)=O(H_*N)$ bits. Since $N=N_M/H_*+O(1)$, our
assumptions imply the growth conditions of
Theorem~\ref{thm:uniform-index}. Rounding $n$ up costs only a
bounded factor in $n^h$, since
\[
       n^h\le M^2(1+M^{-1/H_*})^{2H_*}=O(M^2)
\]
by $H_*/M^{1/H_*}=o(1)$.

Each index saves $\Omega(\delta N)=\Omega(N_M/(H_*^2L_*))$
in the logarithm of construction time and space, and each block
pair takes $O(M^{0.8/H_*})$ query time. Both $N_M/(H_*^2L_*)$
and $N_M/H_*$ dominate $\log N_M$. The first absorbs the
polylogarithmic number of indices. The second pays for all block
pairs and binary search steps within $O(M^{1/H_*})$ time.
\end{proof}

For example, let $H_*=\lfloor N_M^{1/6}\rfloor$. Then
$H_*^5 L_*^2=O(N_M^{5/6}\log^2 N_M)=o(N_M)$, so the corollary applies
to both operations. The bounds become
\[
 \begin{aligned}
 \text{construction time and space}&\quad
            M^2\,2^{-\Omega(N_M^{2/3}/\log N_M)},\\
 \text{time per query}&\quad 2^{O(N_M^{5/6})}.
 \end{aligned}
\]
The query time is subpolynomial in $M$. The saving we can
guarantee in construction exceeds every power of $\log M$.
Its exponent as a power of $M$ is only of order
$1/(N_M^{1/3}\log N_M)$, which tends to zero. The question of a
fixed exponent saving with polylogarithmic queries in
Section~\ref{sec:questions} remains open.

\section{Two consequences of earlier indexing algorithms}\label{app:prior}

The rows marked \emph{From} in Table~\ref{tab:index-prior} describe
uses of earlier algorithms. The two reductions below specify their
output guarantees and construction costs.

\paragraph{Weighted interval counts.}
Here is a consequence of Dinur et al.~\cite[Theorem~4.3]{dgyz}. The implicit domain consists of the $M^2$ pairs of positions. A pair returns its sum and two block numbers, with the product of the input weights. At space $S_{\rm mem}$ their query time is $\SO((M^2/S_{\rm mem})^3)$. Thus
\[
                S_{\rm mem}=M^{2-\tau/3}\quad\Longrightarrow\quad
                \text{query time } \SO(M^\tau).
\]
Build one index per pair of dyadic levels as in Section~\ref{sec:apps}. Split signed weights by sign and bit and add over the disjoint blocks of a query. This gives randomized $\SO(M^2)$ construction for either operation, with all answers correct with high probability. Unit weights give selection and delay by binary search. See also their Lemma~5.6 for unweighted boxes.

\paragraph{Fast construction at a fixed query exponent.}
Chan et al.~\cite[Corollary~2.4]{cimy} give randomized integer membership. See also Tomar~\cite[Proposition~4.4]{tomar}. A stronger fixed choice follows from Carmel~\cite[Algorithm~2, Lemma~5.2 and pp.~14--15]{carmel}. Build the input families and partial tables before seeing any target. A query generates only its own family and finishes its subset counts. The expected construction and single-target costs have exponents below $1.92080$ and $.92081$, respectively.

\paragraph{Why can the target be adaptive?}
First fix a target with a witness. Suppose a single run succeeds with
probability at least $c>0$. Stop construction if its cost reaches
$4/c$ times the expected upper bound, and impose the analogous
limit on that target's query. By Markov's inequality the two
stopping rules together lose at most $c/2$ in success probability.
A returned witness can be checked directly, so a negative instance
always receives the right answer.

There are only $M^{O(1)}$ different targets in range. With $r$
independent repetitions, the probability of missing a witness for
a given positive target is at most $(1-c/2)^r$. Taking
$r=O(\log M)$ with a sufficiently large constant and summing over
all targets gives simultaneous correctness with high probability.
The strict exponent gaps absorb this logarithmic overhead, giving
construction time $O(M^{1.921})$ and query time $O(M^{.921})$.

\end{document}